%% file: grids.tex
\documentclass[11pt]{article}
\newcommand{\PaperTitle}{Interpolation on nearly arithmetic grids for a random Euler product and zeta}
\newcommand{\TitleLines}{Interpolation on nearly arithmetic grids\\[2pt] for a random Euler product and zeta}
\newcommand{\ShortTitle}{Interpolation on nearly arithmetic grids}
\input{style.tex}

\usepackage{tikz}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\tr}{\mathsf T}
\newcommand{\veca}{\mathbf a}
\newcommand{\Ip}{\mathcal I}
\newcommand{\Rp}{\mathcal R}
\newcommand{\Pp}{\mathcal P}
\newcommand{\Lp}{\mathcal L}
\newcommand{\Tay}{\mathcal J}
\newcommand{\UV}{\mathcal V}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\La}{\mathcal L_{\vartheta}}
\newcommand{\Lz}{\mathcal L_{0}}
\newcommand{\Ea}{E_{A,J}}
\newcommand{\Es}{E_{A,J}^{\mathrm{sep}}}
\newcommand{\Fr}{F_\kappa}
\newcommand{\pr}{\operatorname{prop}}
\newcommand{\Ps}{\mathsf P}
\begin{document}
\frontmatterRMF
\begin{abstract}
Can one vertical translation make a random Euler product
close to two throughout a long arithmetic progression?
We give a range where almost surely no translation up
to $\e^n$ works, yet a quadratic perturbation changing
each step by a vanishing fraction permits the approximation.
More generally, we prescribe the logarithm and its first
$J$ derivatives at $\asymp n^v\log n$ points of the line
$\Re w=s$, $1/2<s<1$. For data of bounded variation,
the sharp power threshold is determined by counting
grid frequencies in an explicit interval. Arbitrary
data on all grids with a given minimum spacing have
a different sharp threshold. Below the thresholds we
obtain errors $o(n^{-b})$ for $0<b<s-v/2$ and
$0<v<\min(2(1-s),19/40)$. The results in measure hold
unconditionally for the Riemann zeta function and for
finite sums with completely multiplicative phases.
For a common value we estimate the negative logarithm
of the proportion of successful translations. Prescribing
the complex logarithm can increase this cost by a
diverging factor compared with prescribing the modulus.
In a range of parameters we determine the leading constants.
\end{abstract}
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\fontsize{10}{11.9}\selectfont
\tableofcontents
\endgroup
\input{opening.tex}
\input{statements.tex}
\input{frequency.tex}
\input{profiles.tex}
\input{context.tex}
\input{reduction.tex}
\input{averaging.tex}
\input{resonance.tex}
\input{annihilation.tex}
\input{ceiling.tex}
\input{plan.tex}
\input{moments.tex}
\input{small.tex}
\input{angular.tex}
\input{sampling.tex}
\input{bias.tex}
\input{transport.tex}
\input{quadrature.tex}
\input{kernel.tex}
\input{curve.tex}
\input{progression.tex}
\input{edge.tex}
\input{disks.tex}
\input{route.tex}
\input{localization.tex}
\input{trace.tex}
\input{dual.tex}
\input{measure.tex}
\input{optimal.tex}
\input{opposite.tex}
\input{questions.tex}
\input{credit.tex}
\phantomsection\addcontentsline{toc}{section}{References}\input{references.tex}
\end{document}

%% file: style.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

%% file: opening.tex
\section{A small change in the grid}\label{sec:open}

Give each prime $p$ an independent random variable
$X_p$, uniform on the unit circle. We use
\begin{equation}\label{eq:field}
   g(w)=\alpha\sum_p\sum_{m\ge1}\frac{X_p^m}{m p^{mw}},
       \qquad G(w)=\exp g(w),\qquad \Re w>1/2 ,
\end{equation}
with fixed $\alpha>0$. The series in order of the primes
converges almost surely locally uniformly. We include
the argument in Section~\ref{sec:reduce}. For $\alpha=1$,
on the half-plane of absolute convergence $G$ has Dirichlet
coefficients given by the completely multiplicative
extension of the $X_p$.

\subsection{The value two}

Use $\alpha=1$. We ask to see the value two to high
precision at many points of the line $\Re w=3/4$.
We may translate the whole set vertically by any
$|U|\le\e^n$, after seeing $G$. As the integer $n$
increases, the same realization is used throughout.
Put
\begin{equation}\label{eq:ex}
     q=\log n,\qquad Y=n^{2/5},\qquad
     N=\left\lfloor\frac{qY}{2A}\right\rfloor ,
\end{equation}
where $A$ is a sufficiently large fixed number.
Compare the two sets of ordinates
\begin{equation}\label{eq:exgrid}
       t_l^0=\frac{Al}{q},\qquad
       t_l^1=\frac{Al}{q}+\frac{l^2}{Yq^3},
                          \qquad 1\le l\le N .
\end{equation}
Both fit into $[0,Y]$. Their consecutive steps agree
to a relative error $O(1/q)$. The two answers differ.

Almost surely, for all sufficiently large $n$, on the
second grid there is a translation giving
\begin{equation}\label{eq:two}
        \max_{l\le N}
        |G(3/4+\ii U+\ii t_l^1)-2|\le n^{-1/3}.
\end{equation}
On the first grid, almost surely,
\begin{equation}\label{eq:no}
          \inf_{|U|\le\e^n}\max_{l\le N}
             |G(3/4+\ii U+\ii t_l^0)-2|\ge 1-o(1).
\end{equation}
Indeed fix a nonnegative smooth weight $W$ of integral
one supported in $(0,1)$. We shall see that
\[
       \frac1N\sum_{l=1}^N W(l/N)
               \log|G(3/4+\ii U+\ii t_l^0)|=o(1)
\]
uniformly in $U$. At some point of the grid the modulus
must be at most $1+o(1)$. This obstruction works whatever
the arguments at the different ordinates.

There is a transition between the two answers.
Multiply the quadratic term in \eqref{eq:exgrid} by
$n^{-\kappa}$, $0\le\kappa\le2/5$ fixed. A translation
as in \eqref{eq:two} exists precisely when the open
interval
\begin{equation}\label{eq:exampletest}
                        (4/5+2\kappa,\,6/5)
\end{equation}
contains a multiple of $2\pi/A$. Otherwise we have
\eqref{eq:no} for this grid. In particular if
$A=2\pi M$ for a sufficiently large multiple $M$
of ten, the condition for success is
\[
                    \kappa<1/5-1/(2M).
\]
The point $6/5$ itself, though on the lattice,
cannot be used. This is why the answer for a fixed
step can differ from its limit as $M$ grows.

When the interval contains a lattice point, we also
obtain \eqref{eq:two} for the Riemann zeta function,
with $U$ in $[\e^n,2\e^n]$, for a proportion at least
$\exp(-n^{1-\delta})$ of translations for some
$\delta>0$. Otherwise the proportion for zeta is
smaller than this for every fixed $\delta>0$.
Whether there can still be isolated successes for
zeta is open here.

For comparison, fix a positive step $h$, an integer
$\ell\ge1$ and a neighbourhood of two. By Lee,
Sourmelidis, Steuding and Suriajaya
\cite[Theorem~4]{LeeSSS}, infinitely many blocks
of $\ell$ consecutive values of $\zeta(3/4+\ii h k)$,
$k\in\mathbb N$, lie in that neighbourhood.
Even the starting point can thus be taken on the
progression. In \eqref{eq:exgrid} we ask how much
one can require by a given height. The block grows
while both the step and the neighbourhood shrink.

\subsection{A calculation with one frequency}

Consider how the same weight acts on a term $p^{-w}$
in the logarithm. Translation changes its phase.
On the progression the mean over the grid multiplies
it by
\[
                 \frac1N\sum_{l=1}^N W(l/N)
                              \e^{-\ii Al(\log p)/q}.
\]
This is close to one if $\log p$ is within $o(1/Y)$
of a multiple of $2\pi q/A$. By taking differences it
is small beyond a few multiples of $1/Y$ from this
lattice. Thus the possibility of a common value is
related to the number of primes in narrow intervals.

On the second grid an extra phase
$-l^2(\log p)/(Yq^3)$ enters. When $\log p\asymp q$
its first differences sweep an interval of length
comparable to $1/q$. A near coincidence of successive
phases is then possible over intervals of \emph{bounded}
length in $\log p$. On the other hand, summing the
quadratic phase now gives a factor $O(1/\sqrt Y)$ after
normalization. The gain in the number of available
primes outweighs this loss, even allowing for the
smaller primes to which one must turn if one is to
control many phases on the given horizon.

That calculation concerns only a mean. To obtain
\eqref{eq:two} we have to realize the values at
\emph{every} point with the same translation, including
the contribution from primes outside the chosen intervals.
We next give the general criteria and ask how often
this simultaneous approximation occurs.

%% file: statements.tex
\section{Statements for values and derivatives}\label{sec:main}

We first specify the interval from which the translation
is chosen. In each problem we use $n\to\infty$,
$q=\log n$, and the parameters
\begin{equation}\label{eq:params}
 \frac12<s<1,\qquad u=1-s,\qquad
 \omega=s-\tfrac12,\qquad 0<v<2u,\qquad Y=n^v .
\end{equation}

\subsection{The two translation problems}

The function to be interpolated is denoted by $f$.
We use either of the following settings, with $\Ip$
an interval of length $L$ and $\eta$ fixed.
\begin{enumerate}[label=(\roman*)]
\item In the random setting, $f=g$ of \eqref{eq:field},
$n$ is an integer, $0<\eta\le1$, and
\begin{equation}\label{eq:ranges}
                 \Ip\subset[-\e^n,\e^n],\qquad L\ge\e^{\eta n}.
\end{equation}
\item For zeta, $f=\alpha\log\zeta$, $T\to\infty$,
$n=\lfloor\log T\rfloor$, and
\begin{equation}\label{eq:zetarange}
    \nu_0=\tfrac{1273}{4053},\quad 2\nu_0 u<\eta\le1,\qquad
              \Ip\subset[T,3T],\qquad L\ge T^\eta .
\end{equation}
At all translations we produce, $\zeta$ is free of
zeros on a rectangle
\begin{equation}\label{eq:zerofree}
      s-c_0\le\Re w\le2,\qquad
        U-1\le\Im w\le U+Y+1
\end{equation}
for a fixed $c_0>0$. Use the logarithm continued
horizontally from its series at $2$. No hypothesis
on zeros is made. The exponent $\nu_0$ comes from
Bourgain and Watt \cite[Theorem~3]{BouWatt}.
Under the Lindel\"of hypothesis one may take any
fixed $0<\eta\le1$.
\end{enumerate}
A version for finite sums with deterministic
multiplicative coefficients is stated at the
end of this section. All logarithms are natural.

Let $t_1<\cdots<t_N$ lie in $[0,Y]$, with $N\asymp qY$.
We want to interpolate an array of complex numbers
$a_{lj}$ by one list of normalized derivatives
\begin{equation}\label{eq:jet}
             \Tay_{lj}(f,U)=q^{-j} f^{(j)}(s+\ii U+\ii t_l),
                 \qquad 1\le l\le N,\quad 0\le j\le J .
\end{equation}
Here $J\ge0$ is any fixed integer. The normalization
allows for frequencies of order $q$.

\begin{defn}\label{def:achieve}
An array is attained at precision $b$ if for some
$\delta,c>0$ there is a set of $U\in\Ip$ of measure
at least
\begin{equation}\label{eq:mass}
                             L\exp(-n^{1-\delta})
\end{equation}
on which
\begin{equation}\label{eq:attained}
      \max_{l,j}|\Tay_{lj}(f,U)-a_{lj}|\le n^{-b-c}.
\end{equation}
For zeta we require \eqref{eq:zerofree} as well.
Write $\pr$ for Lebesgue measure of a set of translations
divided by $L$.
\end{defn}

For interpolation we use
\begin{align}
                      0<b&<s-v/2,                 \label{eq:prec}\\
                          v&<19/40.                 \label{eq:primeshort}
\end{align}
The first condition allows a gain in precision over
a direct estimate of the fluctuations of a prime
sum. The second comes from a lower bound on the
number of primes in short intervals. Decreasing $c$
in \eqref{eq:attained} allows us to absorb the
factors $q^j$ when returning to unnormalized
derivatives.

\subsection{The threshold}

Take the grid
\begin{align}
        N&=\lfloor qY/(2A)\rfloor,\qquad
        t_l=\frac{Al}{q}+\chi\frac{l^2}{Y q^3},
                                                   \label{eq:grid}\\
  \chi&=n^{-\kappa},\qquad 0\le\kappa\le v .        \label{eq:curv}
\end{align}
We also admit $\chi=0$, with $\kappa=v$ in all formulas.
Write
\begin{align}
     d_0&=2\pi/A,\qquad
     \Fr(x)=\min\{u x-(v+\kappa)/2,\ (1-v)/2-\omega x\},
                                                        \label{eq:score}\\
     \UV(a)&=\max_l |a_l|+\sum_{l<N}|a_{l+1}-a_l|.
                                                        \label{eq:var}
\end{align}
For $J\ge0$ let $\Ea(\kappa)$ denote the
$(J+1)$-st largest of
\begin{equation}\label{eq:resfreq}
                        \Fr(m d_0),\qquad m=1,2,\ldots ,
\end{equation}
counting ties with multiplicity. The list tends
to $-\infty$. In particular $\Ea(\kappa)>\vartheta$
if and only if there are at least $J+1$ lattice
points $m d_0$ in
\begin{equation}\label{eq:window}
      \left(\La,\mathcal R_\vartheta\right),\qquad
   \La=\frac{\vartheta+(v+\kappa)/2}{u},\qquad
   \mathcal R_\vartheta=\frac{(1-v)/2-\vartheta}{\omega},
\end{equation}
where we take $\vartheta\ge0$ throughout. The first
bound in \eqref{eq:score} measures how much we can
get out of the primes near $n^x$ with their phases
chosen freely. The second measures what can be
achieved by searching over translations of the given
length.

\begin{thm}[Nearly arithmetic grids]\label{thm:main}
In either translation problem assume
\eqref{eq:prec} and \eqref{eq:primeshort}.
Fix $A$ sufficiently large in terms of $s,v,b,J$.
On the grid \eqref{eq:grid}--\eqref{eq:curv},
if
\begin{equation}\label{eq:theta}
                       0\le\vartheta<\Ea(\kappa),
\end{equation}
every array with $\UV((a_{lj})_{l=1}^N)\ll n^\vartheta$
for $0\le j\le J$ is attained at precision $b$.
One may add any array of modulus $O(n^{-\omega})$
entry by entry. In the random setting the conclusion
holds almost surely.
\end{thm}

Fix $s,\alpha,v,\kappa,\eta,b,\vartheta,J,A$ and the
constants in the data bounds. The assertions hold
for all sufficiently large $n$ or $T$, simultaneously
for all intervals $\Ip$ and arrays, with $\delta,c$
depending only on the fixed parameters and bounds.
The threshold for $n$ in the random case can depend
on the realization. The data may be chosen after
seeing the phases, before selecting $U$.

For general separated grids the allowable exponent
is different. We can also dispense with the
variation condition. Put
\begin{equation}\label{eq:sep}
              \Es=u-sv-2u\omega(J+1)d_0 .
\end{equation}

\begin{thm}[Arbitrary separated grids]\label{prop:separated}
In either translation problem assume
\eqref{eq:prec} and \eqref{eq:primeshort}.
Take all grids of
$N\asymp qY$ points in $[0,Y]$ separated by at
least $A/q$. For $A$ sufficiently large in terms
of $s,v,b,J$ and
\[
                           0\le\vartheta<\Es ,
\]
every array of modulus $O(n^\vartheta)$ is attained.
The assertion is uniform in these grids with fixed
bounds on $N/(qY)$, almost surely in the random case.
\end{thm}

\subsection{The converse, including equality}

Both ranges are sharp for the respective classes
of data. We give the obstructions without assuming
\eqref{eq:primeshort}. The size of the exception
will depend on equality versus strict inequality.
For $c>0$ write
\begin{equation}\label{eq:rare}
   \mathcal B_n(\vartheta,E;c)=
      \begin{cases}
         \exp(-c n),&\vartheta>E,\\
         \exp(-c n\log q/q),&\vartheta=E.
      \end{cases}
\end{equation}

\begin{thm}[Obstructions]\label{thm:upper}
Assume \eqref{eq:params}. In the first case below
take any $A>0$, in the second $A$ sufficiently large.
In each case use \eqref{eq:grid} with
\begin{equation}\label{eq:witness}
      a_{l0}=C n^\vartheta \e^{-\ii h q t_l},
       \qquad a_{lj}=0\quad(1\le j\le J),\qquad C\in\C\setminus\{0\}.
\end{equation}
\begin{enumerate}[label=(\roman*)]
  \item Use any of the curvatures in Theorem~\ref{thm:main},
         with $h=0$ and $E=\Ea(\kappa)$.
  \item Use $\chi=0$, $E=\Es$ and the unique
         $0\le h<d_0$ congruent to $(E+v)/u$
         modulo $d_0$.
\end{enumerate}
If $\vartheta\ge0$ and $\vartheta\ge E$, there is
a constant $\epsilon_0>0$ such that, almost surely,
for all large $n$ no translation $|U|\le\e^n$ of
the random product logarithm has
\[
          \max_{l,j}|\Tay_{lj}(f,U)-a_{lj}|
                                     \le\epsilon_0 n^\vartheta .
\]
For zeta the proportion giving this approximation is
at most $O(\mathcal B_n(\vartheta,E;c))$ for some
$c>0$. In (i) for $J=0$ and $C>0$ the same
assertions hold if one requires only approximation
of the real parts, using $\alpha\log|\zeta|$ also
outside zero-free rectangles wherever defined.
\end{thm}

The limiting exponent in Theorem~\ref{thm:main}
is easily read from \eqref{eq:score}. The two lines
meet at $1+\kappa$, whence
\begin{equation}\label{eq:E}
       E(\kappa)=\max_{x>0}\Fr(x)=u-v/2-\omega\kappa,
       \qquad \Ea(\kappa)=E(\kappa)+O_{s,J}(1/A)
\end{equation}
as $A\to\infty$. For the last estimate use $J+1$
lattice points within $(J+1)d_0$ of $1+\kappa$.
Also $E(v)=u-sv$, the limit in \eqref{eq:sep}.
At given $A$ a constant and an oscillating array
can have different thresholds even on the exact
progression.

For the example \eqref{eq:ex} take $J=0$ and
$\vartheta=0$. Equation~\eqref{eq:window} is precisely
\eqref{eq:exampletest}. When it contains a lattice
point use $a_{l0}=\log2$ and $b=1/3$ in
Theorem~\ref{thm:main}. Exponentiating gives
\eqref{eq:two}. When it does not, we will show
that the weighted mean in Section~\ref{sec:open}
is $o(1)$, with the stated exception for zeta.
This gives \eqref{eq:no} and its measure version.

We will also prove for a fixed sequence of grids with
$N\asymp qY$, separation $\gg 1/q$ and no curvature
assumption, almost surely,
\begin{equation}\label{eq:energy}
 \sup_{|U|\le\e^n}\left(\frac1N\sum_l |g(s+\ii U+\ii t_l)|^2
                         \right)^{1/2}
                               \ll n^{u-v/2}q^{-s}.
\end{equation}
This rules out a size comparable to $n^{u-v/2}$ on
even a fixed positive proportion of the grid. It
requires only \eqref{eq:params}.

\subsection{The logarithmic factor at the threshold}

When the critical exponent is positive, we can
decide whether losing a logarithm at that exponent
is enough. This question concerns attainment in
Definition~\ref{def:achieve}, including its requirement
on the proportion. For a positive size $M_n$ and
a shift $h_n$ write
\begin{equation}\label{eq:edgearray}
      a_{l0}=M_n\e^{-\ii h_n q t_l},\qquad
                    a_{lj}=0\quad(1\le j\le J).
\end{equation}

\begin{thm}[At the critical power]\label{thm:end}
In either translation problem assume
\eqref{eq:prec} and \eqref{eq:primeshort}.
Use \eqref{eq:grid}--\eqref{eq:curv} with $A$
sufficiently large. Let $E=\Ea(\kappa)>0$.
Count the positive
lattice points $m d_0$ in
\begin{equation}\label{eq:halfopen}
                         [\mathcal L_E,\mathcal R_E).
\end{equation}
There are at most $J+1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If there are $J+1$, every list with
$\UV((a_{lj})_{l=1}^N)\le c_* n^E/q$ at each order
is attained at precision $b$ for a sufficiently
small fixed $c_*>0$. The list \eqref{eq:edgearray}
with $h_n=0$ and $M_n=C_* n^E/q$ is not attained
for $C_*$ sufficiently large.
\item If there are at most $J$, the list
\eqref{eq:edgearray} with $h_n=0$ is not attained
for any $M_n=n^{E+o(1)}$.
\end{enumerate}
For the class of Theorem~\ref{prop:separated},
let instead $E=\Es>0$. For every $M_n=n^{E+o(1)}$
there are shifts $0\le h_n<d_0$ for which
\eqref{eq:edgearray} on the exact progression is
not attained. The random assertions hold almost
surely.
\end{thm}

The distinction between the two ends of
\eqref{eq:halfopen} is that a factor $1/q$ suffices
to respect the maximum allowed bias at the left.
At the right we need a fixed power saving in the
sum of squared biases to meet the proportion in
\eqref{eq:mass}. The converse uses a moment estimate
over translations, so the same distinction occurs
for both functions.

\subsection{Finite multiplicative sums}

There is a deterministic version of the results
in measure. Take any completely multiplicative
$Z$ with $|Z(l)|=1$. For $\alpha>0$ let $d_\alpha$
be the Dirichlet coefficients of $\zeta^\alpha$
in $\Re w>1$, using the series for the logarithm.
Write
\begin{equation}\label{eq:finiteX}
      F_X(w)=\sum_{l\le X} d_\alpha(l)Z(l) l^{-w},\qquad
         n=\lfloor\log X\rfloor,\qquad X\to\infty .
\end{equation}
For $\alpha=1$ this includes the partial sums of
any realization of a Steinhaus multiplicative
function, as well as the ordinary sections of zeta.

\begin{cor}\label{cor:finite}
All conclusions stated for zeta in this section
and Sections~\ref{sec:frequency} and \ref{sec:profiles}
hold with $f=\log F_X$, replacing $\zeta$ by $F_X$
in the zero-free rectangle and $\alpha\log|\zeta|$
by $\log|F_X|$. Use \eqref{eq:finiteX} and any
interval $\Ip$ of length $L\ge X^\eta$,
$2u<\eta\le1$, with no restriction on its origin.
The assertions are uniform in $Z$. At real part
two use the logarithm agreeing up to $o(1)$ with
$\alpha\sum_{p,m}Z(p)^m/(m p^{mw})$ and continue
horizontally.
\end{cor}

We give the analytic reduction for the corollary
in Section~\ref{sec:reduce}. All the arguments with
finite prime sums work for arbitrary initial phases.

%% file: frequency.tex
\section{How often is the same value attained?}\label{sec:frequency}

We now look more closely at the translations in the
range of existence. Prescribing the modulus can be
much less expensive than prescribing the complex
logarithm, even when the target is positive real.
Here the cost means minus the logarithm of the
proportion of successful translations.

\subsection{A first usable frequency}

Use either setting, \eqref{eq:params} and
\eqref{eq:grid}--\eqref{eq:curv}. For this section
$A>0$ is arbitrary and fixed. Take a real target
$c_n$ with
\begin{equation}\label{eq:cn}
        c_\circ n^\vartheta\le c_n\le n^{\vartheta+o(1)},
           \qquad c_\circ>0,\qquad \vartheta\ge0,\qquad
                a_n=c_n/\alpha .
\end{equation}
The constant $c_\circ$ in this display is just a lower
bound on the target after scaling. Write $f_l$
for $f(s+\ii U+\ii t_l)$ and take $b>0$. Define
\begin{align}
  \Ps_{\R}&=\pr\{\max_l|\Re f_l-c_n|\le n^{-b}\},    \label{eq:Pre}\\
  \Ps_{\C}&=\pr\{\max_l|f_l-c_n|\le n^{-b}\}.         \label{eq:Pco}
\end{align}
Use the rectangle and branch of Section~\ref{sec:main}
for zeta. The conclusions for \eqref{eq:Pre} also
hold using $\alpha\log|\zeta|$ wherever defined.
In particular at $c_n=\log2$, \eqref{eq:Pre} concerns
the modulus of $\exp f_l$. The condition in
\eqref{eq:Pco} is more specific than requiring
$\exp f_l$ to be close to two, since exponentiation
ignores multiples of $2\pi\ii$.

Let $r$ be the first positive lattice point strictly
above the left endpoint in \eqref{eq:window}. Put
\begin{equation}\label{eq:rho}
     r=d_0(\lfloor\La/d_0\rfloor+1),\qquad
     \rho=v+2\vartheta+2\omega r,\qquad
     \Lambda_n=\begin{cases}
        \log q,&\La\notin d_0\Z,\\
        \log\log q,&\La\in d_0\Z .
     \end{cases}
\end{equation}
Throughout the section assume $\rho<1$. This is
exactly $\vartheta<E_{A,0}(\kappa)$, since
$\rho<1$ means $r<\mathcal R_\vartheta$.
Except for logarithmic factors, $n^\rho$ will be the
cost. The first available lattice point is the one
with the smallest cost, which need not be the one
maximizing $\Fr$.

We state the ranges for the two costs individually.
For the real part put $a_{\R}=r$. For the complex
logarithm put
\begin{equation}\label{eq:ac}
     a_{\C}=
       \begin{cases}
          r-d_0,&\vartheta=0\ \text{and}\ \Lz\in d_0\Z,\\
          r,&\text{otherwise}.
       \end{cases}
\end{equation}
In the exceptional case $r-d_0=\Lz>0$.
These numbers describe how low in $\log p/q$ our
construction has to go.

\begin{thm}[Frequency of a common value]\label{thm:cost}
With the assumptions above, for $\mathbb K=\R$ or
$\C$ suppose
\begin{equation}\label{eq:weakrange}
           v<(19/40)a_{\mathbb K},\qquad
                 0<b<\omega\min(\rho,a_{\mathbb K}).
\end{equation}
Uniformly in the intervals of translations,
almost surely in the random setting, we have
the corresponding estimate below.
\begin{align}
     -\log\Ps_{\R}&\asymp q n^{v+2\omega r}a_n^2,
                                                      \label{eq:orderreal}\\
     -\log\Ps_{\C}&\asymp q n^{v+2\omega r}(a_n^2+\Lambda_n).
                                                      \label{eq:ordercomp}
\end{align}
The lower bounds for the two costs hold for all
$b>0$ without \eqref{eq:weakrange}, with
$-\log0=+\infty$.
\end{thm}

\subsection{The constants and the effect of curvature}

Put $\chi_\infty=\lim_{n\to\infty}\chi$. Thus
$\chi_\infty=1$ for $\kappa=0$ and is zero otherwise.
Define
\begin{align}
      w(z)&=\exp(-2\omega r\chi_\infty z/A^2),
     & I_r&=\int_0^1 w(z)\dd z,\qquad
      D_n=\frac{r I_r}{4\pi}\,q n^{v+2\omega r},       \label{eq:Dn}\\
     R_s&=\sum_{p}\sum_{j\ge1}
          \frac{p^{-2js}}{j^2(p^{2j\omega}+p^{-2j\omega})}.
       &&                                                  \label{eq:Rs}
\end{align}
The series converges since $2s+2\omega>1$.

For the leading constants let
$a'_{\C}=a_{\C}$ and
\begin{equation}\label{eq:ar}
      a'_{\R}=\begin{cases}
                 r-\min(d_0/2,b/\omega),&\vartheta=0,\\
                 r,&\vartheta>0.
               \end{cases}
\end{equation}
The half-step comes from choosing between two
opposite frequency shifts in the real problem.

\begin{thm}[Leading constants]\label{thm:constants}
Under the assumptions through \eqref{eq:rho}, with
$\rho<1$, for $\mathbb K=\R$ or $\C$ suppose
\begin{equation}\label{eq:strongrange}
       v<\min\{(13/30)r,(19/40)a'_{\mathbb K}\},\qquad
             0<b<\omega\min(\rho,a'_{\mathbb K}).
\end{equation}
Then with the uniformity of Theorem~\ref{thm:cost}
we have the corresponding equivalent below.
\begin{align}
       -\log\Ps_{\R}&\sim D_n(a_n^2+R_s),               \label{eq:realrate}\\
       -\log\Ps_{\C}&\sim D_n(a_n^2+\Lambda_n).          \label{eq:complexrate}
\end{align}
Here $\sim$ means that the ratio tends to one.
\end{thm}

The conclusions are unchanged on replacing either
tolerance $n^{-b}$ by $C_0 n^{-b}$ for any fixed
$C_0>0$. In the proof the lower bounds for the costs
absorb the factor in an error term, and the construction
uses a strictly better exponent for the fluctuations.
For fixed $c_n=c$ this gives the real-part formulas
also for $|\exp(\Re f_l)-\exp c|\le n^{-b}$ at all
locations, by comparison with two constant multiples
of the tolerance for $\Re f_l$.

The formulas give the leading term of the total cost.
In particular they make no assertion on a second term
when $a_n^2$ dominates both corrections. For a fixed
target the cost of prescribing the complex logarithm
has leading term $D_n\Lambda_n$, independent of the
target and of $\alpha$. Suppose both equivalents apply. The two
costs are asymptotically equal if $a_n^2/\Lambda_n\to\infty$. At
$a_n^2/\Lambda_n\to C\in(0,\infty)$ their ratio
$(-\log\Ps_{\C})/(-\log\Ps_{\R})$ tends to $1+1/C$.

To see why small primes enter, try averaging the
prescription after multiplication by
$\e^{\ii t_l\log p}$. A common value disappears,
but the term with frequency $\log p$ in the Euler
product logarithm survives. Other frequencies must
cancel this term. For a complex prescription, the
cost of doing this for the prime $p$ will contain
the factor $p^{2\omega}p^{-2s}=1/p$. The extra cost
can be detected by making many such tests together.
For the real part we can use both signs of the shift
$\log p$. Sharing the correction between them will
produce \eqref{eq:Rs}. The different ranges in
\eqref{eq:weakrange} and \eqref{eq:strongrange}
reflect the difference between a lower bound and
an asymptotic formula for the prime counts that
implement these corrections.

\subsection{An example of the two transitions}

Return to $s=3/4$, $v=2/5$, $A=2\pi M$ for a
sufficiently large multiple of ten, and $c_n=\log2$.
Here
\begin{align}
    E_{A,0}(\kappa)
     &=\tfrac1{20}-\tfrac\kappa4
                       -\tfrac14\dist(1+\kappa,M^{-1}\Z),\label{eq:distA}\\
    4M E_{A,0}(\kappa)&=\tau-\dist(\tau,\Z),\qquad
               \tau=M(1/5-\kappa),                       \label{eq:tau}\\
    2M(1-\rho)&=\lceil 2\tau\rceil-1.                   \label{eq:stair}
\end{align}
Indeed the two slopes of \eqref{eq:score} are $1/4$
and $-1/4$ and $\Lz=6/5-2\tau/M$. This proves the
test in Section~\ref{sec:open} directly. The two
functions in Figure~\ref{fig:steps} record different
information. The first gives the threshold for the
size of the target. The second shows the jumps in
the cost at a fixed target.
\input{steps.tex}

For instance take $b=1/5$ and $\kappa=3/20$.
Then $\Lz=11/10$, $r=11/10+1/M$ and
$\rho=19/20+1/(2M)$. The hypotheses of
Theorem~\ref{thm:constants} hold for $M$ sufficiently
large and $\Lambda_n=\log\log q$. With
$\kappa=3/20-1/(4M)$ instead, $r=11/10$ and
$\rho=19/20$, while $\Lambda_n=\log q$.
The decrease in the power of $n$ outweighs the
increase of the logarithmic factor.

%% file: steps.tex
\begin{figure}[htbp]
\centering
\definecolor{stepcolor}{HTML}{116661}
\definecolor{limitcolor}{HTML}{A44826}
\begin{tikzpicture}[x=2.15cm,y=1.11cm,font=\small]
  \begin{scope}
   \draw[gray!24,fill=gray!9] (0,0) rectangle (.5,2.65);
   \foreach \x in {0.5,1,1.5,2,2.5}{
     \draw[gray!27] (\x,0)--(\x,2.65);
     \node[below] at (\x,-.02) {\footnotesize $\x$};
   }
   \foreach \y in {1,2}{
      \draw[gray!27] (0,\y)--(2.61,\y);
      \node[left] at (0,\y) {\footnotesize $\y$};
   }
   \draw[->,ink] (0,-.1)--(0,2.83);
   \draw[->,ink] (0,0)--(2.8,0) node[right] {$\tau$};
   \node[below left] at (0,0) {\footnotesize $0$};
   \draw[limitcolor,dashed,line width=.75pt] (0,0)--(2.57,2.57);
   \draw[stepcolor,line width=1.3pt]
      (0,0)--(.5,0)--(1,1)--(1.5,1)--(2,2)--(2.5,2)--(2.61,2.22);
   \node[above,ink] at (1.31,2.78) {$4M E_{A,0}(\kappa)$};
  \end{scope}
  \begin{scope}[shift={(3.53,0)},y=.57cm]
   \draw[gray!24,fill=gray!9] (0,0) rectangle (.5,5.15);
   \foreach \x in {0.5,1,1.5,2,2.5}{
      \draw[gray!27] (\x,0)--(\x,5.15);
      \node[below] at (\x,-.04) {\footnotesize $\x$};
   }
   \foreach \y in {1,...,5}{
      \draw[gray!27] (0,\y)--(2.61,\y);
      \node[left] at (0,\y) {\footnotesize $\y$};
   }
   \draw[->,ink] (0,-.19)--(0,5.53);
   \draw[->,ink] (0,0)--(2.8,0) node[right] {$\tau$};
   \node[below left] at (0,0) {\footnotesize $0$};
   \foreach \j in {1,...,4}{
      \draw[stepcolor,line width=1.3pt] (.5*\j,\j)--({.5*(\j+1)},\j);
      \draw[stepcolor,fill=white,thick] (.5*\j,\j) circle[radius=1.8pt];
      \fill[stepcolor] ({.5*(\j+1)},\j) circle[radius=1.8pt];
   }
   \draw[stepcolor,line width=1.3pt] (2.5,5)--(2.61,5);
   \draw[stepcolor,fill=white,thick] (2.5,5) circle[radius=1.8pt];
   \node[above,ink] at (1.31,5.42) {$2M(1-\rho)$};
  \end{scope}
\end{tikzpicture}
\caption{The step is $2\pi M/q$. On the left the
dashed line is the limiting exponent $E(\kappa)$
on the same scale. The shaded region includes
$\tau=1/2$ and has no success in the sense of
\eqref{eq:mass}. On the right we show the cost
exponent only for $\tau>1/2$. At each jump the
filled point is the value there.}
\label{fig:steps}
\end{figure}

%% file: profiles.tex
\section{Prescribing a pattern of simple points}\label{sec:profiles}

Instead of fixing values of several derivatives, one
can use them to place roots in small disks. The next
statement allows the same shape in every disk, or
shapes that vary along the grid.

Take $\xi\in\C$, $|\xi|\le C_0 n^\iota$,
$\iota\ge0$. Fix an integer $k\ge1$ and take $h=n^{-a}$
with $a>0$. Write
\begin{equation}\label{eq:polys}
                 F_l(z)=\sum_{j=0}^k c_{lj}z^j,\qquad
                            \max_{l,j}|c_{lj}|\le C_0 .
\end{equation}
Here and below the bound $C_0>0$ is fixed.

\begin{thm}[Local profiles]\label{thm:profiles}
Take either translation problem and the grid
\eqref{eq:grid}--\eqref{eq:curv}. Assume
\eqref{eq:primeshort} and \eqref{eq:prec}, and suppose
\begin{equation}\label{eq:profilecond}
                      \max(\iota,ka-b)<E(\kappa).
\end{equation}
For each $j$ require $\UV((c_{lj})_l)\le C_0$.
This condition is unnecessary at every order $j$
satisfying $ja\le b-\omega$.
If $\max(\iota,ka-b)<u-sv$, all the conditions
on variation may be dropped and one may use any
of the grids of Theorem~\ref{prop:separated}.
For $A$ sufficiently large and fixed, there are
translations $U\in\Ip$ of measure at least
\eqref{eq:mass} giving, with $w_l=s+\ii U+\ii t_l$,
\begin{equation}\label{eq:profile}
       n^b\big(f(w_l+h z)-\xi\big)=F_l(z)+o(1)
                    \qquad (|z|\le C_0).
\end{equation}
This holds on the whole grid with the same uniformities
as in Theorems~\ref{thm:main} and \ref{prop:separated}. It holds almost surely
in the random setting. In the same formula one may
replace $f-\xi$ by $\exp(f-\xi)-1$.
\end{thm}

On the most curved grid, $\kappa=0$, with a fixed target,
one can choose $b$ in \eqref{eq:prec} as soon as
$ka<1-v$. Indeed $u-v/2+s-v/2=1-v$.
This is a sufficient condition. For a fixed pattern
and precision, the strict inequality in
\eqref{eq:profilecond} allows us to take $A$ large
enough after choosing the number of derivatives.

To obtain \eqref{eq:profile} the requested list for
\eqref{eq:jet} starts with
\[
       a_{lj}=q^{-j}\big(\xi\,\one_{j=0}
                          +n^{-b} h^{-j} F_l^{(j)}(0)\big).
\]
One needs also to bound the rest of the Taylor series
on each of the disks. We will choose the approximating
polynomial in primes before fixing the number of
derivatives, and control its tail in
Section~\ref{sec:disks}. Merely applying interpolation
through degree $k$ would leave this issue open.

\subsection{A pair with both positions prescribed}

Return to $s=3/4$, $v=2/5$, $\chi=1$ and $\alpha=1$.
At each index choose $\lambda_l,\mu_l\in\C$ with
\[
        |\lambda_l|,|\mu_l|\le 1/4,\qquad
                            |\lambda_l-\mu_l|\ge1/8 .
\]
Use
\begin{equation}\label{eq:pairs}
       \xi=\log 2,\quad F_l(z)=(z-\lambda_l)(z-\mu_l),\quad
       h=n^{-1/4},\quad b=1/2 .
\end{equation}
Here $2a-b=0<E(0)=1/20$, $b-\omega=1/4$ and
$b<11/20=s-v/2$. The two lower coefficients may
therefore vary arbitrarily. For $\mathcal G=G$ or
$\zeta$ we have
\[
       n^{1/2}\left(\frac{\mathcal G(w_l+h z)}2-1\right)
                              = F_l(z)+o(1)
                        \qquad (|z|\le2).
\]
By Rouch\'e on $|z|=1$ and on small circles around
the roots, each disk $|w-w_l|\le h$ contains
exactly two points taking the value two, both simple,
at
\[
              w_l+h\lambda_l+o(h),\qquad w_l+h\mu_l+o(h).
\]
The errors are uniform by the separation of the roots.
By Cauchy the derivative in $z$ of the normalized
expression is $2z-\lambda_l-\mu_l+o(1)$ on $|z|\le1$.
By Rouch\'e there is exactly one critical point in
each disk. It is simple and is at
$w_l+h(\lambda_l+\mu_l)/2+o(h)$. At that point the
normalized expression is $-(\lambda_l-\mu_l)^2/4+o(1)$.
The disks are disjoint and their number is asymptotic
to $qY/(2A)$.

A fixed pattern of higher degree works in exactly the
same way. If $F_l$ is monic of degree $k$ with its
roots in $|z|\le1/4$ at pairwise distances at least
$\epsilon_0>0$, the same argument gives $k$ simple
solutions with displacements given by those roots to
within $o(1)$ after scaling, whenever the hypotheses
of Theorem~\ref{thm:profiles} hold. In each disk the
oscillation of $f-\xi$ is $o(1)$, so all these solutions
of $\exp f=\exp\xi$ use the same logarithm $\xi$.

%% file: context.tex
\section{Relation to universality and discrete means}\label{sec:context}

\subsection{The scale of the prescription}

In Voronin's universality theorem \cite{Voronin} one
approximates a nonvanishing function on a fixed disk
by translating the Riemann zeta function.
Voronin's earlier density results cover the values
of zeta at finitely many fixed distinct points in the
strip and, separately, a finite list of derivatives
at one point. See Garunk\v{s}tis et al.\ \cite[Theorems~1--3]{GarLMS} for these results and
a quantitative theorem of Voronin for the list at
one point. Two quantitative questions arise here. How much can
the set of interpolation points grow? At the same time,
how accurately can one prescribe a value and several
derivatives at each point?

For a fixed number of derivatives of $\log\zeta$,
Rungtanapirom, Steuding and Wananiyakul
\cite[Theorem~1]{RSW} give a sufficient lower bound
on the height for a prescribed accuracy, allowing
intervals of translations as short as $T^{27/82}$.
Their bound for $T$ is a double exponential in a
power of the size of the data plus the reciprocal
accuracy. In \eqref{eq:zetarange} the interval condition
depends on $s$. For the data in Theorem~\ref{thm:main}
the errors are negative powers of $\log T$, with
$\asymp(\log T)^v\log\log T$ centres for one
translation.

Other forms of quantitative universality give
information on the measure of suitable translations.
Lamzouri, Lester and Radziwi\l\l{}
\cite[Theorem~1.1]{LamEff} compare smooth functions of
the uniform error on a disk centred at $3/4$ with
the corresponding random Euler product statistic.
They also compare the joint laws of a growing number
of logarithms. For $N$ shifts on the line of real part
$s$ with imaginary parts of modulus below
$T^{(s-1/2)/4}$, \cite[Theorem~2.2]{LamEff} compares
the characteristic functions on $[T,2T]$ and in the
random model with error $O(\exp(-c_s\log T/\log\log T))$
for $N\le(\log T)^s$ and frequencies bounded in
each coordinate by $c'_s(\log T)^s/N$.
See also \cite[Theorem~2.1]{LamEff} for joint moments
outside an exceptional set. For products of rectangles
and $N\le(\log T)^{s/2}$, the discrepancy bound in
\cite[Theorem~2.3]{LamEff} is $O_s(N^2/(\log T)^s)$.
Even where the ranges overlap, this additive bound
is larger than the proportions in
Section~\ref{sec:frequency}.

Nakai \cite[Theorem~1.6]{NakaiEff} gives quantitative
hybrid joint approximation for logarithms of Dirichlet
$L$-functions, together with a constraint at a prime.
Our bound \eqref{eq:mass} for general lists comes from
a nonnegative weight on translations. We design the
means at the primes and then move the angles to
control the errors simultaneously. The proportion
can tend to zero. For a common value,
Section~\ref{sec:frequency} determines its decay on a
logarithmic scale under the additional assumptions
given there.

In Pa\'nkowski's joint universality theorem
\cite[Theorem~1.1]{PanJoint} with shifts $d_j\tau$,
the parameters
$d_j$ are fixed, nonzero and of distinct absolute
values. For discrete shifts in short intervals,
Chakraborty, Kanemitsu and Laurin\v{c}ikas
\cite[Theorem~1]{ChakKL} use $2\pi a_j k$ with
fixed real algebraic $a_j$ linearly independent over
$\mathbb Q$. Our points all move at the same speed.
The additive offsets and the number of points
change with the large parameter.

Nagoshi \cite[Theorem~9]{Nagoshi} obtains at least
a prescribed number of simple $a$-points in each
of finitely many disks of fixed radius, simultaneously
for several derivatives and values, with $a\ne0$
for zeta itself. The translating integers along a
progression of fixed step have positive lower
density. In
Theorem~\ref{thm:profiles} we place the points at
specified relative positions at a shrinking scale.

\subsection{Sampling a vertical line}

For exact values, \"Ozbek and Steuding use the first
discrete moment to rule out an infinite vertical
arithmetic progression of $a$-points, according to
the summary in \cite{OSProg}. On the critical line,
Li and Radziwi\l\l{} \cite[Theorem~2]{LiRad} exhibit dependence
on the arithmetic of the step and origin of a fixed
progression. Their observable is a second moment of
zeta. We consider a mean of the logarithm, on a
progression whose step tends to zero, and optimize
over the origin. The frequency resolution of that mean
changes with the quadratic term. Theorem~\ref{thm:upper}
detects the change even when the two grids have
asymptotically equal steps.

One distinction about short intervals is important.
The interval of length $L$ in \eqref{eq:zetarange}
is where one looks for a translation. The interval
of length $Y$ contains the chosen points relative
to their common origin. For fixed compact sets
Andersson et al.\ \cite[Theorems~1--3]{AnderssonShort}
prove universality in intervals of length $T^{\nu_0}$,
give shorter ranges on restricted strips and reach
$T^\epsilon$ for every fixed $0<\epsilon<1$ under
the Lindel\"of hypothesis. Very short ranges for the
translation itself occur, for example, in Lee and
Pa\'nkowski \cite[Theorem~1.1]{LeePan} under the
Riemann hypothesis. We take $L$ at least a fixed power of $T$.
The unconditional range in \eqref{eq:zetarange}
uses the short interval argument in
\cite[Sections~36 and 37]{PoulyMax} with the critical
line estimate of Bourgain and Watt
\cite[Theorem~3]{BouWatt}. We include the argument
for the growing rectangle, and a direct proof for
$\eta>2u$. In Corollary~\ref{cor:finite} the length
of the multiplicative sum itself sets the scale.

\subsection{From one point to many}

For a single point, Lamzouri \cite[Theorem~1.1]{Lam}
estimates the logarithm of the proportion in the
large upper tail of $\log|\zeta(s+\ii t)|$, using
the same constant as for a random Euler product.
Lamzouri, Lester and Radziwi\l\l{}
\cite[Theorems~1.1 and 1.2]{LamLR} give a discrepancy
bound for the complex logarithm and a comparison of
the tail probabilities with a relative error.
In \eqref{eq:Pre} and \eqref{eq:Pco} even a fixed
positive target gives a cost growing as a power
of $n$ up to logarithmic factors. The placement of
the points affects both that power and the contribution
from the small primes.

Several related problems for the same functions
or phases are studied in \cite{PoulyPoints,PoulyExtreme,
PoulyBranch,PoulyCommon}. The first three concern
counts of close $a$-points or of zeros of higher
derivatives with a constraint on the value.
The pair in \eqref{eq:pairs} gives prescribed
positions, in a growing number of disks, using one
translation. It uses a single logarithm throughout.
In \cite{PoulyCommon} a fixed number of random Fourier
sums sharing the same phases have to be large at a
common time. Here the number of values grows, and
the task includes the correction of errors down to
a prescribed radius. We give the arguments for these
statements independently of those papers.

\subsection{Routes through the proof}

Sections~\ref{sec:reduce} and \ref{sec:averaging}
reduce both problems to a sum over prime powers,
with a choice of logarithm and an exceptional set
small enough for the measure estimates.
Sections~\ref{sec:resonance}--\ref{sec:ceiling}
identify the relevant frequencies and give the
obstructions.

For the interpolation, Section~\ref{sec:plan} states
a finite problem about means. The next sections
through Section~\ref{sec:transport} explain how to
move a set of phases, pass from the sum of squared
errors to individual errors, and realize the required
precision by translations. Sections~\ref{sec:quadrature}
through \ref{sec:progression} construct the means.
In Section~\ref{sec:curve} the equations for the
derivatives are solved in the reverse order to the
equations for removing frequencies in
Section~\ref{sec:remove}. Section~\ref{sec:edge}
handles the two endpoints. Section~\ref{sec:disks}
applies interpolation to the local profiles.

For the frequency estimates one can go directly from
Section~\ref{sec:resonance} to Sections~\ref{sec:route}
through \ref{sec:dual} for the lower bounds on the costs,
using also the prime count \eqref{eq:pnt}.
Sections~\ref{sec:measure} through \ref{sec:opposite}
give the reverse inequalities. They use the
one-coordinate bound \eqref{eq:gen}, the character
estimate \eqref{eq:averages}, Lemma~\ref{lem:quad}
and the Fourier estimates of Section~\ref{sec:curve}.
The high precision argument for derivatives is
unnecessary for these estimates.

%% file: reduction.tex
\section{Reducing both functions to finite sums}\label{sec:reduce}

To compare the two translation problems we need an
approximation valid off a set of very small measure.
In particular its exceptional set will be smaller
than both proportions in Section~\ref{sec:frequency}
in the ranges where we give lower bounds for them.
This section reduces the problem to a polynomial
of length exponential in $n$. Section~\ref{sec:averaging}
shortens it to a power of $n$.

Fix $s_0$ slightly below $s$ and above $1/2$,
taking $2\nu_0(1-s_0)<\eta$ for the unconditional
zeta result, and $2(1-s_0)<\eta$ in
Corollary~\ref{cor:finite}.
Throughout, on substituting a translation put
\begin{equation}\label{eq:zp}
      z_p=z_p(U)=Z_p p^{-\ii U},\qquad
      Z_p=\begin{cases} X_p &\text{for }g,\\
                         1 &\text{for zeta},\\
                         Z(p)&\text{in Corollary~\ref{cor:finite}}.
           \end{cases}
\end{equation}
Fix $0<\nu<\eta/20$ and put $R=\lfloor\e^{\nu n}\rfloor$.
On a rectangle
\begin{equation}\label{eq:tube}
                 s_1\le\Re w\le2,\qquad -2\le\Im w\le Y+2 ,
\end{equation}
with $s_0<s_1<s$, we will have
\begin{equation}\label{eq:long}
 f(w+\ii U)=\alpha\sum_{p^m\le R}
             \frac{z_p^m}{m p^{mw}}+O(\e^{-c n})
\end{equation}
for some $c>0$. In the random setting it holds almost
surely for all sufficiently large $n$ and all $U$ in
\eqref{eq:ranges}. For zeta a proportion
$O(\e^{-c n})$ of $U$ in any $\Ip$ as in
\eqref{eq:zetarange} is allowed as an exception.
The same exceptional proportion applies to
Corollary~\ref{cor:finite} with its interval
condition. In particular \eqref{eq:zerofree}
or its analogue will hold on the remaining set
with $c_0=s-s_1$.

\subsection{One realization of the Euler product}

For any fixed integer $k\ge1$, the expectation of
the $2k$-th power of a finite sum's modulus satisfies
\begin{equation}\label{eq:phasehigh}
      \EE\left|\sum a_p X_p\right|^{2k}
                         \le k!\left(\sum|a_p|^2\right)^k .
\end{equation}
Each surviving tuple on one side of the expansion
must match a permutation on the other. On a fixed
compact rectangle to the right of $s_0$ the expected
$2k$-th power of the supremum of a block
$\sum_{P<p\le2P}X_p p^{-w}$ is thus $O_k(P^{-2k(s_0-1/2)})$
by the sub-mean inequality on a fixed enlargement.
The same estimate holds for the maximum over partial
blocks. Indeed at each point use the $L^{2k}$ maximal
inequality for partial sums of independent centred
variables before integrating the sub-mean bound.
One can also bound each of the $O(P)$ partial blocks
separately, losing this factor and then taking $k$
large. The norms of the block maxima are summable
over dyadic blocks. Taking a countable exhaustion
gives almost sure locally uniform convergence.
Higher powers converge absolutely there.

For the linear tail $p>R$, sub-mean and
\eqref{eq:phasehigh}, followed by Fatou, give the bound
$O_k(R^{-2k(s_0-1/2)})$ for the expected $2k$-th power
of its supremum on any unit piece of \eqref{eq:tube},
also after vertical translation. Take
$c<\nu(s_0-1/2)$, then $k$ large enough to cover
$O(\e^n)$ such pieces with failure probabilities
summable in $n$ at threshold $\e^{-cn}$. The powers
with $m\ge2$ beyond any $D\ge2$ cost
\begin{equation}\label{eq:powers}
              \sum_{\substack{p^m>D\\m\ge2}}p^{-m s_0}
                         \ll D^{1/2-s_0}\log(2D)
\end{equation}
by summing dyadically and counting $O(\sqrt x\log(2x))$
perfect powers up to $x$ with repetitions. This proves
\eqref{eq:long} for $g$.

\subsection{A mean square estimate for zeta}

Write $P_R^*(w)=\sum_{j\le R}j^{-w}$. Our aim is
to replace zeta by $P_R^*$ before recovering the
logarithm. We need the replacement simultaneously
at all points of \eqref{eq:tube}.

For a Dirichlet polynomial on $B<l\le2B$, one has
\begin{equation}\label{eq:MS}
 \frac1L\int_\Ip\left|\sum_l a_l l^{-\ii U}\right|^2\dd U
                     \ll (1+B/L)\sum_l |a_l|^2.
\end{equation}
Majorize the indicator by a fixed multiple of
$\sinc^2((U-U_0)/L)$ for midpoint $U_0$, with
$\sinc x=\sin(x)/x$ and value one at zero.
The Fourier transform has support of width $O(1/L)$
by convolution of two interval indicators.
Thus each $l$ has $O(1+B/L)$ possible partners,
and $2|a_l a_{l'}|\le |a_l|^2+|a_{l'}|^2$ suffices.

Write $\|\cdot\|_{j,*}$ for the $L^j$ norm over
$\dd U/L$ on $\Ip$ of the supremum on
\eqref{eq:tube} after shifting the argument by $\ii U$.
For some $c_2>0$,
\begin{equation}\label{eq:zetapoly}
     \|\zeta-P_R^*\|_{2,*}+
         \|\zeta'-(P_R^*)'\|_{2,*}\ll T^{-c_2}.
\end{equation}
We give first the argument for \eqref{eq:zetarange},
following \cite[Sections~36 and 37]{PoulyMax}.
Let $Q=T^a$ with
\begin{equation}\label{eq:height}
             \nu_0<a<1,\qquad 2a(1-s_0)<\eta .
\end{equation}
By \cite[Theorem~3]{BouWatt} the mean square of
$\zeta(1/2+\ii t)$ on the interval of centre $t_0$
and radius $t_0^{\nu_0+\epsilon_1}$ is $O(\log t_0)$
for fixed $0<\epsilon_1<a-\nu_0$. Covering an interval
$I$ of length $L$ in $[T/2,4T]$ by such intervals
therefore gives
\begin{equation}\label{eq:bw}
        \frac1L\int_I|\zeta(1/2+\ii t)|^2\dd t
                                \ll(1+Q/L)\log T .
\end{equation}

Take a smooth function $\psi_0$ on $[0,\infty)$,
one up to 1 and zero from 2 onwards. For $z=w+\ii U$,
$w$ in a fixed enlargement of \eqref{eq:tube} within
$s_0\le\Re w\le3$, use Mellin inversion,
\[
       \sum_{l\ge1} \psi_0(l/Q)l^{-z}
          =\frac{1}{2\pi\ii}\int_{\Re h=2}
               \widetilde\psi_0(h) Q^h\zeta(z+h)\dd h.
\]
The Mellin transform of $\psi_0$ has a simple pole
at zero of residue one and rapid decay at large
heights in fixed strips, by integration by parts.
Write $\sigma=\Re w$ and shift to $\Re h=1/2-\sigma$
up to height $T/4$ in absolute value. We cross
only the pole at zero, since $|\Im z|\ge T-3$ for
a sufficiently small enlargement. The discarded
tails on the first line and the horizontal integrals
are $O_B(T^{-B})$ for each fixed $B$ by polynomial
growth of zeta on fixed strips, which also follows
by Euler--Maclaurin. In the new integral the
translations in $U$ are on the critical line at
heights between $T/2$ and $4T$.
By the integral triangle inequality in $L^2$
and \eqref{eq:bw} the normalized mean square
of the error in this smoothed approximation is
\[
               \ll Q^{1-2s_0}(1+Q/L)\log T+T^{-10}.
\]
This saves a power of $T$ by \eqref{eq:height}.
Under Lindel\"of with any fixed $\eta>0$ use
$a=\eta/2$ instead, replacing \eqref{eq:bw}
by $O_\epsilon(T^\epsilon)$ for sufficiently
small $\epsilon>0$.

To go from the smoothed sum to $P_R^*$, note that
$R<Q$ in both cases. From $R$ to $2Q$, each dyadic
block of size $B$ costs in normalized mean square
\[
                     O\big((1+B/L)B^{1-2s_0}\big)
\]
by \eqref{eq:MS}. The first term decreases from a
negative power of $T$ and the second increases
to a negative power by the inequality
$2a(1-s_0)<\eta$. There are $O(\log T)$ blocks.
For the supremum on the smaller rectangle and the
first derivative, apply sub-mean and Cauchy's formula
with a fixed margin. In the squared estimate this
costs $O(1+Y)$ by integrating over the enlargement.
These losses are powers of $\log T$. This proves
\eqref{eq:zetapoly}.

For $\eta>2u$ there is a direct alternative.
Take $s_0$ close enough to $s$ and $a>1$ close
enough to one that $2a(1-s_0)<\eta$. For
$M=\lceil T^a\rceil$, Euler--Maclaurin gives
$\zeta(z)=P_M^*(z)+O(T^{-c_1})$ for some $c_1>0$
on the enlargement. Indeed the integral term
is $O(M^{1-s_0}/T)$, the endpoint terms are
$O_j(M^{-s_0}(T/M)^j)$ and the remainder at
sufficiently high even order $j$ is
$O_j(M^{1-s_0}(T/M)^j)$ by boundedness of the periodic
Bernoulli polynomial. Reduce from $M$ to $R$ by
the same block estimate and again use sub-mean
and Cauchy's formula.

\subsection{Recovering the logarithm}

Use the short sums
\[
    I_R(w)=\sum_{l\le R}\mu(l) l^{-w},\qquad
    D_R(w)=\sum_{l\le R}\Lambda(l)l^{-w}
\]
with the M\"obius and von Mangoldt functions.
Their norms $\|\cdot\|_{2,*}$ are at most powers
of $\log T$ by the same calculation.
Both
\[
             P_R^* I_R-1,\qquad (P_R^*)' I_R+D_R
\]
have coefficients zero through $R$, by M\"obius
inversion and $\mu*\log=\Lambda$. Up to $R^2$
the coefficients are $O_\epsilon(l^\epsilon)$ by
the elementary divisor bound. Use \eqref{eq:MS}
again with small fixed $\epsilon$, since $R^2<L$.
The two norms $\|\cdot\|_{2,*}$ are $O(T^{-c_3})$
for some $c_3>0$. By Cauchy--Schwarz and
\eqref{eq:zetapoly} this gives
\begin{equation}\label{eq:cancel}
   \|\zeta I_R-1\|_{1,*}+
      \|\zeta' I_R+D_R\|_{1,*}\ll T^{-c_4}
\end{equation}
for some $c_4>0$.

Off a proportion $O(T^{-c_5})$ of translations,
for some $c_5>0$, the two suprema in
\eqref{eq:cancel} are $\le T^{-c_4/2}$ and that
of $D_R$ is $\le T^{c_4/4}$ by Markov's inequality.
The translated rectangle therefore has no zero of
$\zeta$ and on it
\[
                \zeta'/\zeta+D_R=O(T^{-c_4/4}).
\]
Integrate horizontally from $2$, where the remainder
of the series for $\log\zeta$ after $R$ is $O(1/R)$.
This proves \eqref{eq:long}, with the asserted
determination of the logarithm.

\subsection{The same reduction for finite multiplicative sums}

For Corollary~\ref{cor:finite} use $F_X$ of
\eqref{eq:finiteX}, and replace $P_R^*$ in
\eqref{eq:zetapoly} by $F_R$. For any $\epsilon>0$
we have $|d_{\pm\alpha}(l)|\ll_{\alpha,\epsilon}l^\epsilon$.
Indeed on prime powers the binomial series gives a
bound by $d_k$ for any integer $k\ge\alpha$, and
one can use the elementary divisor bound. At real
part two the full series with the phases $Z(l)$
is absolutely convergent and has modulus bounded
below by a positive constant, by its Euler product.
The tail is $O_\epsilon(X^{-1+\epsilon})$ for small
$\epsilon$, so the logarithm of the quotient of
$F_X$ by this product is uniquely fixed by taking
it near zero. Adding the logarithm of the product
specified in the corollary gives the initial branch.

Take the same norms over $\Ip$ as above. On the
enlarged rectangle, the dyadic blocks in $F_X-F_R$
have normalized mean square
\[
              \ll_\epsilon (1+B/L)B^{1-2s_0+2\epsilon}
                         \qquad(R/2\le B\le X).
\]
Choose $2(1-s_0+\epsilon)<\eta$ and
$\epsilon<s_0-1/2$. This gives \eqref{eq:zetapoly}
for $F_X$ and $F_R$ with $T$ replaced by $X$.
Use now
\[
   I_R(w)=\sum_{l\le R}d_{-\alpha}(l) Z(l)l^{-w},
            \qquad
   D_R(w)=\alpha\sum_{l\le R}\Lambda(l) Z(l)l^{-w}.
\]
The coefficients through $R$ of $F_R I_R-1$
and $F_R'I_R+D_R$ vanish by multiplying the
absolutely convergent Euler products and taking
the logarithmic derivative. Complete multiplicativity
ensures the common factor $Z(l)$ in every convolution.
Beyond $R$ the coefficients are
$O_{\alpha,\epsilon}(l^\epsilon)$ for every
$\epsilon>0$. The proof of \eqref{eq:cancel}
and the horizontal integration apply unchanged,
with the initial error at real part two now
$O_\epsilon(X^{-1+\epsilon}+R^{-1})$.
This proves \eqref{eq:long} with the required
exception for $\log F_X$. From here on the arguments
for zeta use only this conclusion, $|Z_p|=1$
and $L\ge\e^{\eta n}$, giving the corollary in
all the stated cases.

%% file: averaging.tex
\section{Moments and the length of the approximation}\label{sec:averaging}

\subsection{Projection estimates}

Use $\av{H}=L^{-1}\int_\Ip H(U)\dd U$.
For complex coefficients supported on the primes
through $P_*$, and an integer $k\ge1$ with
$k\log P_*\le\eta n/2$, we have
\begin{equation}\label{eq:timehigh}
      \av{\left|\sum_p b_p p^{-\ii U}\right|^{2k}}
                   \ll k!\left(\sum_p |b_p|^2\right)^k .
\end{equation}
The implied constant is absolute, outside the
factorial. Raise the polynomial to the $k$-th
power. Its length is $\le\e^{\eta n/2}$, so the
majorant in the proof of \eqref{eq:MS} leaves
only identical integers for all large $n$.
By unique factorization the diagonal contribution
is bounded as in \eqref{eq:phasehigh}.

Suppose now that $b_p\in\C^d$ and
\[
          \sup_{\|a\|=1}\sum_p |\langle b_p,a\rangle|^2
                                         \le V^2
\]
for the Euclidean inner product. If $k\ge d$ and
the same length condition holds, then
\begin{equation}\label{eq:vectorhigh}
        \av{\left\|\sum_p b_p p^{-\ii U}\right\|^{2k}}^{1/(2k)}
                                     \ll \sqrt k\,V .
\end{equation}
Use \eqref{eq:timehigh} on a $1/2$-net in the unit
sphere of cardinality at most $5^{2d}$, obtained
by packing disjoint balls of radius $1/4$.
For each sum there is a direction of the net giving
a projection of modulus at least half its length.

\subsection{A polynomial of length a power of \texorpdfstring{$n$}{n}}

For an array of unit phases $z$ let
\begin{equation}\label{eq:short}
      P(w;z)=\alpha\sum_{p^m\le n^{C_1}}\frac{z_p^m}{m p^{mw}} .
\end{equation}
For any fixed $B>0$ choose $C_1>3$ sufficiently
large in terms of $B,s_0$, before choosing how many
derivatives to approximate. We claim that in
either setting
\begin{equation}\label{eq:remainder}
     f(w+\ii U)=P(w;z(U))+O(n^{-B})
\end{equation}
on a fixed neighbourhood of the vertical segment
$[s,s+\ii Y]$, except for a proportion $O(\e^{-cn})$
of the translations for some $c>0$. We include
failures of \eqref{eq:zerofree} in this exception.
In the random setting the assertion holds almost
surely, uniformly in $\Ip$.

By \eqref{eq:long} and \eqref{eq:powers}, only
the terms of order one between $n^{C_1}$ and $R$
remain to be treated. Take the successive blocks
$P_0<p\le 2P_0$, truncated at $R$ as needed, and put
$k=\lfloor\eta n/(2\log(2P_0))\rfloor$. This is at
least one and $k\gg_\eta n/\log P_0$. On
\eqref{eq:tube}, \eqref{eq:timehigh} bounds the
$2k$-norm of the block by
\[
                    O(\sqrt n\,P_0^{-(s_0-1/2)})
                              \le P_0^{-3(s_0-1/2)/4}
\]
for $C_1$ large. Apply sub-mean on disks of a
fixed radius to the $2k$-th power of the modulus.
The corresponding bound for the moment of the
supremum on the smaller neighbourhood costs a
factor $O(1+Y)$, integrating over \eqref{eq:tube}.
Thus the proportion on which that supremum exceeds
$P_0^{-(s_0-1/2)/2}$ is $O(\e^{-cn})$ by Markov.
There are $O(n)$ blocks, and for the sum we can take
\begin{equation}\label{eq:truncchoose}
                     C_1(s_0-1/2)>2B+10.
\end{equation}
Indeed this ensures the displayed bound on each
$2k$-norm as well. This proves \eqref{eq:remainder}.
Cauchy's formula allows the same error, with a
different constant, for each fixed derivative on
a slightly smaller neighbourhood.

All the estimates for the polynomial allow arbitrary
unit $Z_p$ in \eqref{eq:zp}. They do not involve
selecting a grid. For $g$ the only probabilistic
exception in the reduction was taken for the long
sum in Section~\ref{sec:reduce}, on the whole
range of translations.

%% file: resonance.tex
\section{Which frequencies survive the grid average?}\label{sec:resonance}

On the grid \eqref{eq:grid}, with $A>0$ fixed, put
\begin{equation}\label{eq:tgrid}
     t(z)=\frac{AN}q z+\frac{\chi N^2}{Yq^3}z^2,
                  \qquad t_l=t(l/N).
\end{equation}
We shall also use the inverse function $z(t)$,
writing
\begin{equation}\label{eq:ell}
     \ell(t)=N z(t),\qquad a(t)=2\pi\ell'(t)/q .
\end{equation}
On $-1\le z\le3$, $t'(z)=(1+O(1/q))Y/2$, so
the inverse is smooth on the corresponding interval.
There
\begin{equation}\label{eq:scaledell}
      a(t)=d_0+O(\chi/q),\qquad
                \ell^{(j)}(t)\ll_j \chi Y^{1-j}\quad(j\ge2).
\end{equation}
Indeed $t(z)/Y$ is linear with a quadratic term of
size $O(\chi/q)$ in all fixed derivative norms.
Differentiate its inverse in $t/Y$, using the lower
bound on the slope. This also gives the bound on
$a-d_0$ in every fixed derivative in $t/Y$. For
$\chi>0$,
$-\ell''(t)=N t''(z)/t'(z)^3\asymp\chi/Y$.

\subsection{One term of the Poisson formula}

Fix $W$ smooth of compact support in $(0,1)$. Write
\begin{align}
       S(x)&=\frac1N\sum_l W(l/N)\e^{-\ii t_l x}
                    =\sum_{m\in\Z} S_m(x),             \label{eq:S}\\
     S_m(x)&=\int W(z)\e^{-\ii t(z)x+2\pi\ii mNz}\dd z .
                                                        \label{eq:Sm}
\end{align}
The second equality in \eqref{eq:S} is Poisson
summation with mesh $1/N$. For $x$ near $m d_0 q$,
the linear term of the phase of \eqref{eq:Sm} is
small. Write
\begin{equation}\label{eq:H}
          \Delta=n^{-\kappa},\qquad H=Y\Delta,\qquad
                            D_m(x)=|x-m d_0 q|.
\end{equation}
For $\chi=0$ use $\Delta=1/Y$ and $H=1$.

On $c_1q\le |x|\le C_1 q$ with $0<c_1<C_1$ fixed,
for every fixed integer $j\ge2$,
\begin{equation}\label{eq:decay}
     |S_m(x)|\ll_j H^{-1/2}(1+D_m(x)/\Delta)^{-j}.
\end{equation}
When $\chi>0$ the second derivative of the phase has
modulus comparable to $H$. Remove the interval where
its first derivative has modulus at most $\sqrt H$.
The length removed is $O(1/\sqrt H)$. On each remaining
interval integration by parts gives the same bound,
since the reciprocal of the derivative has that size
and is monotone. For $H=1$ a trivial bound suffices.
If $D_m(x)\ge C_2\Delta$ with $C_2$ sufficiently large,
the linear coefficient dominates the derivative of
the quadratic term by a factor at least two.
Integrating by parts $j$ times then gives
\begin{equation}\label{eq:nonstat}
                   |S_m(x)|\ll_j (Y D_m(x))^{-j}.
\end{equation}
In fact the derivative has size comparable to $Y D_m(x)$,
the second derivative is bounded by a constant times
that size and all higher derivatives vanish. Since
$H\ge1$, this proves \eqref{eq:decay}.

For $0<|x|<c_1 q$ with $c_1$ small in terms of $A$,
\eqref{eq:nonstat} holds for all $m$, including
zero, as the derivative of the quadratic term is
$O(Y|x|/q)$. In particular
\begin{equation}\label{eq:lowx}
                           S(x)\ll_j(Y|x|)^{-j}.
\end{equation}
For the exact progression \eqref{eq:decay} holds for
all $x$, since the first bound is trivial and there
is no quadratic term.

In a range $|x|\le C_1 q$ we may thus keep only
boundedly many indices $m$ and restrict each to
$D_m(x)\le C_3$ for a sufficiently large fixed $C_3$.
The error is $O_B(n^{-B})$ for any fixed $B$, also if
the integrals are multiplied by a fixed polynomial in
$m$. Choose $j$ large in \eqref{eq:nonstat} before
summing the tails. We may use a smooth cutoff
$\psi(x-m d_0q)$, equal to one on $[-C_3,C_3]$,
supported in $[-2C_3,2C_3]$ and between zero and one.
All such truncations will be made with $B$ sufficiently
large to absorb any fixed polynomial number or size of
terms in the application.

\subsection{From a resonance to a sum over primes}

Suppose $x=\log p-y$ with $|x|\asymp q$, or use
the progression where the size restriction can be
omitted. For one $m$, in the region
$D_m(x)\le 2C_3$, write $P=\exp(y+m d_0 q)$.
Thus $p\asymp P$. For $a=1,2$ we have
\begin{align}
   \sum_p |S_m(\log p-y)|^a&\ll H^{-a/2}(1+P\Delta),
                                                  \label{eq:weightsone}\\
   \sum_p |S_m(\log p-y)|^a&\ll_{\epsilon_0}
             H^{-a/2}\frac{P\Delta}{\log P}
                \qquad(P\ge Y^{1+\epsilon_0}).       \label{eq:weightstwo}
\end{align}
Use cells of logarithmic length $\Delta$. Summing
the maxima of the decaying factor in \eqref{eq:decay}
over these cells costs $O(1)$. The number of integers
in a cell is $O(1+P\Delta)$. In \eqref{eq:weightstwo}
the cell length in the original variable is comparable
to $P\Delta\ge P/Y$, with
$\log(P/Y)\gg_{\epsilon_0}\log P$. Use the
Brun--Titchmarsh bound at modulus one \cite{MV},
also stated in \cite[p.~1, (1)]{Yam}, enlarging
end cells as needed.

When $P=n^\sigma$ for a fixed $\sigma>v$ we get,
in particular,
\begin{align}
    \sum_p p^{-s}|S_m(\log p-y)|
                   &\ll n^{u\sigma-(v+\kappa)/2}/q,   \label{eq:Lone}\\
    \sum_p p^{-2s}|S_m(\log p-y)|^2
                   &\ll n^{-2\omega\sigma-v}/q.       \label{eq:Ltwo}
\end{align}
The first bound is deterministic. The square root of
the second, multiplied by $\sqrt n$, will give the
other line of \eqref{eq:score}.

%% file: annihilation.tex
\section{Removing whole resonances by differentiation}\label{sec:remove}

In order to use the last two estimates together, we
want an average that does not see the $J$ most
useful groups of primes. A polynomial vanishing at
their central frequencies can still leave a large
error. We construct weights on the derivatives that
cancel the entire corresponding Poisson integrals.

Take $0\le h<d_0$, using $h=0$ except on the exact
progression. The shift of frequency by $h q$ in a test
of \eqref{eq:witness} moves the relevant exponents to
\[
                     r_m=h+m d_0,\qquad r_m>0 .
\]
Let $\mathcal S$ be the indices of $J$ largest values
of $\Fr(r_m)$, breaking ties arbitrarily, and let
$E_*$ be the largest remaining value. The polynomial
\begin{equation}\label{eq:kill}
                  P_*(m)=\prod_{k\in\mathcal S}\frac{r_k-r_m}{r_k}
\end{equation}
has the normalization $P_*(-h/d_0)=1$.

\begin{lem}\label{lem:kill}
For the weight $W$ in \eqref{eq:S} there exist
smooth $W_j$ of compact support in $(0,1)$ with
all fixed derivatives uniformly bounded in $n$ and
$W_0=W+o(1)$ such that
\begin{equation}\label{eq:adjoint}
  \frac1N\sum_l\e^{-\ii t_l(x-hq)}\sum_{j=0}^J W_j(l/N)(-x/q)^j
                     =\sum_m P_*(m) S_m(x-hq).
\end{equation}
For $J=0$ one can take $W_0=W$.
\end{lem}

\begin{proof}
Write $D=(\ii q)^{-1}\partial_t$, so that
$D\e^{-\ii tx}=(-x/q)\e^{-\ii tx}$. Put
$w_*(t)=W(z(t))z'(t)$ and
$w_j(t)=W_j(z(t))z'(t)$. After applying Poisson
summation on the left and changing variables to
$t$, the integrals have the extra phase
$\e^{\ii h q t+2\pi\ii m\ell(t)}$ besides
$\e^{-\ii tx}$. Integrating by parts to move $D$
off the latter shows that it suffices to solve
\begin{equation}\label{eq:dualsys}
         \sum_{j=0}^J(-D-h-m a(t))^j w_j(t)
                                      = P_*(m) w_*(t).
\end{equation}
Here $a(t)$ is from \eqref{eq:ell}. Powers denote
composition, so derivatives act also on intervening
factors $a(t)$.

The coefficient of $m^j$ in the operator of order
$j$ is multiplication by $(-a(t))^j$. Matching
powers of $m$ from $J$ down to zero gives the $w_j$
by differentiation, subtraction and division by
these coefficients. Their supports stay within
that of $w_*$. In the variable $t/Y$, the functions
$Yw_*$, $a$ and $1/a$ have all derivatives bounded
by \eqref{eq:scaledell}, and $D$ carries a factor
$1/(Yq)$. Thus $Yw_j$ have the same bounds. This
gives the claimed derivative estimates in $z$.
Up to $o(1)$ in the system for $Yw_j$ we may drop
$D$ and replace $a$ by $d_0$. Evaluate the polynomial
identity at $m=-h/d_0$ to obtain $W_0=W+o(1)$.
\end{proof}

When $h=0$ we have $E_*=\Ea(\kappa)$. To see how to
get $E_*=\Es$ in Theorem~\ref{thm:upper}(ii), set
$\kappa=v$ and for a real $x$ use the open superlevel
interval of $\Fr$ at $x$. Its endpoints are given by
\eqref{eq:window} with $x$ in place of $\vartheta$
and its length, if positive, is
\begin{equation}\label{eq:width}
                   \frac{u-sv-x}{2u\omega}.
\end{equation}
For $x=\Es$ the length is $(J+1)d_0$. The endpoints
are positive for large $A$, since they approach
$1+v$, and the choice of $h$ places both on the
shifted lattice. There are exactly $J$ interior
lattice points. Removing them leaves $E_*=\Es$.

%% file: ceiling.tex
\section{Proof of the obstructions}\label{sec:ceiling}

First we give a probabilistic estimate that is uniform
up to height $\e^n$ for one realization. We use it in
proving Theorem~\ref{thm:upper}, with a moment bound
in its place for zeta. At the end of the section we
apply it once more to prove \eqref{eq:energy}.

\subsection{Taking a maximum over translations}

For deterministic vectors $b_p\in\C^d$ on $P<p\le2P$
suppose that
\[
              \sup_{\|a\|=1}\sum_p|\langle b_p,a\rangle|^2
                       \le V^2 ,
\]
with the usual Euclidean norm. Suppose $d=O(n)$.
For any one such system per block and $n$, almost
surely for all large $n$ simultaneously on the
dyadic blocks,
\begin{equation}\label{eq:randomblock}
       \sup_{|U|\le\e^n}
         \left\|\sum_p b_p X_p p^{-\ii U}\right\|
                   \ll V\sqrt{n+\log P} .
\end{equation}
The blocks can also be cut at a deterministic endpoint
on either side. To see this, a projection of the sum
on a fixed real unit direction has exponential moment
at most $\exp(\lambda^2 V^2/4)$ at real $\lambda$.
Indeed for a unit phase the moment for a real projection
of length $a$ is
$\sum_{j\ge0}(\lambda a/2)^{2j}/(j!)^2$ by expansion.
Apply the resulting tail bound on a $1/2$-net of the
real unit sphere of cardinal at most $5^{2d}$, obtained
by packing disjoint balls. This suffices up to a factor
two by taking a direction near that of the sum.
Use also a mesh of step at most $P^{-5}n^{-2}$ for
the translation. Its logarithmic cardinal is
$O(n+\log P)$. Since $\|b_p\|\le V$, the loss from
moving to the mesh is $O(V)$. A union bound with a
large constant in \eqref{eq:randomblock} costs
$O(\e^{-2n}P^{-2})$. Use Borel--Cantelli.

\subsection{A test of the prescribed list}

Take $W\ge0$ in Lemma~\ref{lem:kill} with integral
one. With the weights of that lemma put
\[
       \mathcal M(U)=
           \frac1N\sum_l\e^{\ii hq t_l}
                        \sum_{j=0}^J W_j(l/N)\Tay_{lj}(f,U).
\]
On the data \eqref{eq:witness} this test has value
$(1+o(1))C n^\vartheta$ by the formula for $W_0$.
An error at most $\epsilon_0 n^\vartheta$ in each
entry changes the test by $O(\epsilon_0 n^\vartheta)$.

In the random problem we claim that almost surely
\begin{equation}\label{eq:upper}
         \sup_{|U|\le\e^n}|\mathcal M(U)|
                       \ll n^{E_*}/\sqrt q+o(1).
\end{equation}
Use the series for $g$. For zeta, use
\eqref{eq:remainder}, with $B$ and $C_1$ sufficiently
large, losing a proportion $O(\e^{-cn})$ of
translations. Each term of logarithmic frequency $x$
acquires the factor \eqref{eq:adjoint}. This factor
tends to zero for each fixed $x>0$, by
\eqref{eq:lowx} and its proof for $h=0$, and by
\eqref{eq:nonstat} for the progression with $h>0$.
It is bounded by $O((1+x)^J)$ directly from the
weights. Consequently the total contribution from
powers of order at least two is $o(1)$ by absolute
convergence and dominated convergence.

In the random case the linear terms beyond $n^{C_1}$
give $o(1)$ almost surely in the supremum. Indeed
use \eqref{eq:randomblock} with
$V\ll P^{-\omega}(1+\log P)^J$ and sum, increasing
$C_1$ so that $C_1\omega>1$. For the linear terms
remaining in both settings restrict the sums in
\eqref{eq:adjoint} to
\[
                         |\log p-r_m q|\le 2C_3
\]
as in Section~\ref{sec:resonance}. For $h=0$ we
may first discard all $\log p<c_1q$ at cost $o(1)$
by \eqref{eq:lowx} and its proof with $P_*(m)$,
taking $j$ large. For $h>0$ choose $c_1$ smaller
than half the distance from $h$ to $d_0\Z$ and use
\eqref{eq:nonstat} for the progression. We are left
with finitely many fixed positive $r_m$, outside
$\mathcal S$.

If $r_m\le v$, the bound in \eqref{eq:weightsone}
after multiplication by $O(P^{-s})$, $P=n^{r_m}$,
is $o(1)$. Indeed the two terms are bounded by a
constant times
\begin{equation}\label{eq:rough}
                     P^{-s} H^{-1/2}+P^u n^{-(v+\kappa)/2},
\end{equation}
and $u<1/2$. For $r_m>v$ we have \eqref{eq:Lone}
and \eqref{eq:Ltwo} with $\sigma=r_m$ and $y=hq$.
In the random problem use the first in absolute
value and the second in \eqref{eq:randomblock}
on the bounded number of dyadic blocks meeting
the resonance. Thus the contribution is
\[
          \ll\min\{n^{ur_m-(v+\kappa)/2}/q,\
                         n^{(1-v)/2-\omega r_m}/\sqrt q\}
                    \le n^{E_*}/\sqrt q .
\]
This proves \eqref{eq:upper}.

For zeta we use the same absolute estimate whenever
the first line in the minimum defining $\Fr(r_m)$
is the smaller one, including equality. For each
remaining resonance use \eqref{eq:timehigh} with
$k=\lfloor\eta n/(3C_1 q)\rfloor$. By \eqref{eq:Ltwo}
the $2k$-norm is
\[
                    \ll n^{(1-v)/2-\omega r_m}/q
                    \le n^{E_*}/q .
\]
If $\vartheta\ge E_*$ and $\vartheta\ge0$, the
proportion on which the contribution exceeds any
fixed positive multiple of $n^\vartheta$ is at most
$(C' n^{E_*-\vartheta}/q)^{2k}$ for a fixed $C'$.
This is at most \eqref{eq:rare} with $E=E_*$ and
some $c>0$. Thus the test cannot take the required
size, with the respective exceptions of
Theorem~\ref{thm:upper}, once $\epsilon_0$ is small.
For $J=h=0$ take the real part. In particular at
$E_*\le0$ the random upper bound is $o(1)$, and
for zeta one may use a threshold $o(1)$ as well,
for example $q^{-1/2}$ on each of the last
resonances when $E_*=0$, or $n^{E_*/2}$ when
$E_*<0$. This proves the theorem and the assertions
about two in Section~\ref{sec:open}.

\subsection{A quadratic mean on any separated grid}

For $\sum_l|a_l|^2=1$ we need
\begin{align}
     \sum_{P<p\le2P}\left|\sum_l a_l p^{-\ii t_l}\right|^2
          &\ll q(P+Y),                                      \notag\\
     \sum_{P<p\le2P}\left|\sum_l a_l p^{-\ii t_l}\right|^2
          &\ll_{\epsilon_0} qP/\log P
                      \qquad(P\ge Y^{1+\epsilon_0}).  \label{eq:sampleblock}
\end{align}
For a proof put $F(x)=\sum_l a_l\e^{-\ii t_l x}$.
On any interval of length $O(q)$ its integrated square
is $O(q)$. Indeed use a smooth majorant obtained by
scaling a fixed cutoff by $q$. The resulting matrix
has entries $\ll q(1+q|t_l-t_m|)^{-2}$, with row sums
of moduli $O(q)$ by separation. The derivative has
integrated square $O(qY^2)$ by the same proof.
For any interval $I$ of length $\delta$ we have
\begin{equation}\label{eq:sob}
   \sup_I|F|^2\le 2\delta^{-1}\int_I |F|^2+
                                      2\delta\int_I|F'|^2
\end{equation}
by integration from a point of at most average square.
Use disjoint cells of length $1/(P+Y)$ around the
logarithms, reducing the length by an absolute factor
if necessary. This proves the first bound, even with
integers. For the second use cells of length $1/Y$
with $O_{\epsilon_0}(P/(Y\log P))$ primes each,
as in \eqref{eq:weightstwo}.

By duality the first bound gives a contribution
$O((1+P/Y)^{1/2}P^{1/2-s})$ to the root mean square
in \eqref{eq:energy}. Thus through $Y^{1+\epsilon_0}$
the total, for $\epsilon_0>0$ so small that
$u(1+\epsilon_0)<1/2$, is $O(1)$. From there to $Z=nq$ the second
bound gives $O(P^u/(\sqrt Y\log P))$ per block using
$\#\{P<p\le2P\}\ll P/\log P$. For $P>Z$ use
\eqref{eq:randomblock} with
$d=N=o(n)$ and $b_p=(p^{-s-\ii t_l})_l$, so
$V^2\ll qP^{1-2s}/\log P$ by \eqref{eq:sampleblock}.
After division by $\sqrt N$ these bounds sum to
\[
        O\left(\frac{Z^u}{\sqrt Y\log Z}+
           \left(\frac{n Z^{1-2s}}{Y\log Z}\right)^{1/2}\right)
             =O(n^{u-v/2} q^{-s}).
\]
Higher powers are bounded absolutely and $u-v/2>0$.
This proves \eqref{eq:energy}.

%% file: plan.tex
\section{A finite interpolation problem}\label{sec:plan}

We turn to the existence assertions of
Theorems~\ref{thm:main} and \ref{prop:separated}.
We will change the distributions of finitely many
prime phases so that the expected values and
derivatives have the prescribed sizes. Two issues
arise. How many phases can one bias when there is
only one time parameter? And how accurately can one
realize the means when even a typical fluctuation in
one coordinate can be larger than the allowed error?
We state the finite problem first.

\subsection{The means we will prescribe}

Except when stated otherwise suppose
\eqref{eq:params}, \eqref{eq:primeshort} and
\eqref{eq:prec}. Take $J$ fixed, and for a deterministic
function $P$ use $\Tay(P)=\Tay(P,0)$ of \eqref{eq:jet}.
Take constants
\begin{equation}\label{eq:bands}
      0<\beta<\gamma_2<\gamma_3<\gamma_0<1,
                     \qquad v<(19/40)\beta ,
\end{equation}
all sufficiently close to one. Here the subscripts
$2,3$ are for a band kept free of the initial
prescriptions. Write
\[
    X_0=n^\beta,\quad
    \Rp=\{p:n^{\gamma_2}<p\le n^{\gamma_3}\},\qquad
    M_p=\lfloor n^{1-\epsilon'}/p\rfloor\quad(p\le X_0)
\]
with $0<\epsilon'<1-\beta$. For an integer $M\ge1$ define
\begin{equation}\label{eq:kernel}
       K_M(t)=\frac{\cos^{2M}(t/2)}
                {\int_{-\pi}^{\pi}\cos^{2M}(x/2)\dd x/(2\pi)},
       \qquad
       k_M(m)=\int_{-\pi}^{\pi}\e^{\ii m t}K_M(t)\frac{\dd t}{2\pi}.
\end{equation}
The convolution factor $k_M(m)$ has modulus at most one.

Choose unit complex numbers $u_p$ for the small primes
and numbers $b_p$ of modulus at most $1/2$ on a set
$\Pp$ of larger primes. The two functions of interest are
\begin{align}
       P_0(w)&=\alpha\sum_{p^m\le X_0}
                    \frac{u_p^m k_{M_p}(m)}{m p^{mw}},
               & P_1(w)&=\alpha\sum_{p\in\Pp} b_p p^{-w}.
                                                         \label{eq:P01}
\end{align}
We impose the size condition, for some fixed $\tau>0$,
\begin{equation}\label{eq:budget}
      \Pp\subset\{p:n^{\gamma_0}\le p\le n^3\},
                      \qquad \sum_{p\in\Pp}|b_p|^2\le n^{1-\tau}.
\end{equation}
It is the \emph{squared size of the biases} that is
limited here. There can be more than $n$ primes
in $\Pp$. This is needed to use both sides of
the maximum of $\Fr$.

\begin{prop}[Realizing the means]\label{prop:transfer}
Use any grids with $N\asymp qY$ and separation $\ge A/q$.
For the parameters in \eqref{eq:bands} sufficiently
close to one, then $A$ sufficiently large, suppose
that for a given array $\veca$ one can arrange
\eqref{eq:P01}--\eqref{eq:budget} with
\begin{equation}\label{eq:means}
        \max_{l,j}|\Tay_{lj}(P_0+P_1)-a_{lj}|\ll n^{-\omega}.
\end{equation}
Then $\veca$ is attained in either translation problem
at the chosen precision \eqref{eq:prec}, almost surely
in the random case. The assertion holds simultaneously
for all grids and arrays, with fixed implicit constants
and parameters, including $\tau$. For each fixed $J$
the required closeness in \eqref{eq:bands} depends
only on $s,v,b$.
The lower bound on $A$ may also depend on $J$ and
the chosen bands.
\end{prop}

In applying the proposition we use
\eqref{eq:short} and \eqref{eq:remainder} with
$B=b+1$ and \eqref{eq:truncchoose}. The translations
attaining the list will all satisfy \eqref{eq:remainder}.
The fact that $C_1$ is fixed before $J$ will matter
for Theorem~\ref{thm:profiles}.

\subsection{Where the precision comes from}

The proof of Proposition~\ref{prop:transfer} uses
three different laws on the phases.
\begin{enumerate}
\item First choose independent phases so that $P_0$
and $P_1$ give the means, up to a small error from
higher powers. In the band $\Rp$ they remain uniform.
A real coordinate of the list has a fluctuation on
the scale $n^{-\omega}$ up to small powers of $n$.
We will control all its projections.
\item We can move the angles in $\Rp$ by a small
amount to correct all the errors. This gives a
lower bound for the probability of simultaneous
accuracy under the first law. A nonnegative polynomial
in the squared error then gives a second law, now
concentrated on small errors, which can be analyzed
using only finitely many moments.
\item Finally replace torus averages by averages
over one interval of translations. For these averages
$z_p$ has just one common parameter $U$. The degree
of the polynomial in the second step and a truncation
using \eqref{eq:budget} permit this substitution.
A bound on high moments of individual coordinates
recovers the precision at every point.
\end{enumerate}
The change from a sum of squares to individual errors
is important. Controlling that sum alone could lose a
factor $\sqrt N$ at a single point. We will estimate
moments by differentiating in directions tangent to the
spheres of constant error.

%% file: moments.tex
\section{Concentrating a polynomial weight}\label{sec:moments}

Suppose that the error we want to reduce is a real
vector $X$ in dimension $d=n^{v+o(1)}$. The probability
that $\|X\|$ is small can itself be very small.
We need a nonnegative polynomial in $\|X\|^2$ that
gives most of its mass to small errors. The following
lemma relates the scale of these errors to the
degree available.

\subsection{Choice of exponents}

Fix $\lambda>0$, $\mu<1$ and then $\epsilon>0$
such that
\begin{equation}\label{eq:loss}
 \begin{gathered}
         v/2<\lambda,\qquad v+2\lambda<\mu<1,\\
      20\epsilon<\min\{1/2-v,(\mu-v)/2-\lambda,\lambda-v/2\}.
 \end{gathered}
\end{equation}
For the proof of Proposition~\ref{prop:transfer}
we choose $\lambda$ with
\begin{equation}\label{eq:gain}
                         \omega+\lambda>b .
\end{equation}
The choices are possible since $\lambda$ can approach
$(1-v)/2$ from below, $b<s-v/2$ and $v<1/2$.
We will measure the original error after multiplication
by $n^\omega$, so reducing $X$ by $n^{-\lambda}$ gives
the gain in \eqref{eq:gain}.

\begin{lem}[A polynomial weight]\label{lem:filter}
Let $X\in\R^d$ be random, with $d=n^{v+o(1)}$ and
$\|X\|$ bounded by a fixed power of $n$. Assume
\begin{equation}\label{eq:subg}
 \begin{split}
   \|\EE X\|&\le\sqrt d\,n^\epsilon,\\
   \PP\{|\langle a,X-\EE X\rangle|\ge x\}
          &\le 2\exp(-x^2 n^{-2\epsilon})
                            \quad(\|a\|=1,\ x\ge0).
 \end{split}
\end{equation}
Suppose also
\begin{equation}\label{eq:ball}
              \PP\{\|X\|\le n^{-4}\}\ge\exp(-n^{v+10\epsilon}).
\end{equation}
Put $D=\lfloor n^\mu\rfloor$, $Q=\|X\|^2$ and $a_0=\sqrt d\,n^{-\lambda}$.
There is a nonnegative polynomial $W_*(Q)$ of degree
at most $2D$ with sum of absolute coefficients $\le\exp(O(D))$
such that
\begin{equation}\label{eq:filtered}
      \EE W_*(Q)\ge\e^{-n^{v+11\epsilon}},\qquad
      \EE[W_*(Q)\one_{\{Q>a_0^2\}}]\le n^{-H_0}\EE W_*(Q)
\end{equation}
for every fixed $H_0>0$ and all sufficiently large $n$.
\end{lem}

\begin{proof}
By a $1/2$-net as in \eqref{eq:randomblock}, for
$x\ge C\sqrt d\,n^\epsilon$ we have
$\PP(\|X\|\ge x)\le\exp(-c x^2 n^{-2\epsilon})$
with fixed $C,c>0$. Integrating the tail, and using
$D\ge d$, gives
\begin{equation}\label{eq:high}
          \big(\EE Q^{2D+2}\big)^{1/(4D+4)}
                            \ll n^\epsilon\sqrt D.
\end{equation}
Indeed the integral after scaling by $n^\epsilon$
is bounded using $(2D+2)!$ times a constant to the
power $2D+2$.

Take $R_*=n^{2\epsilon}\sqrt D$. For the Chebyshev
polynomial $T_D$ of the first kind use
\begin{equation}\label{eq:cheby}
 W_*(Q)=
 \left(\frac{T_D((R_*^2+a_0^2-2Q)/(R_*^2-a_0^2))}
              {T_D((R_*^2+a_0^2)/(R_*^2-a_0^2))}\right)^2 .
\end{equation}
The linear substitution has bounded coefficients,
and the denominator is greater than one. The
recurrence $T_{j+1}(x)=2xT_j(x)-T_{j-1}(x)$ proves
the coefficient bound. We have $0\le W_*\le1$
on $[0,R_*^2]$ and $W_*(0)=1$. On $0\le Q\le n^{-8}$
the weight is at least $1/2$ for large $n$.
For example the derivative on $[0,a_0^2]$ has modulus
$O(D^2/R_*^2)$, since
$T_D'(\cosh t)=D\sinh(Dt)/\sinh t\le D^2\cosh(Dt)$
for $t\ge0$ by continuity and $\tanh(Dt)\le Dt$.
This and \eqref{eq:ball} give the first bound in
\eqref{eq:filtered}.

On $a_0^2\le Q\le R_*^2$ the weight is at most
$4\exp(-4Da_0/R_*)$, since for $0<t<1$
\[
     \operatorname{arcosh}\frac{1+t^2}{1-t^2}
                         =\log\frac{1+t}{1-t}\ge2t .
\]
Here $Da_0/R_*=n^{(\mu+v)/2-\lambda-2\epsilon+o(1)}$
has exponent greater than $v+11\epsilon$.
For $Q>R_*^2$ the weight is bounded by
$(C Q/R_*^2)^{2D}$ with a fixed $C$. By
\eqref{eq:high} this part contributes
$O(\exp(-c_\epsilon D\log n))$ to $\EE[QW_*(Q)]$.
Since $R_*\ge1$, these two estimates imply the second
bound in \eqref{eq:filtered} in view of the first.
\end{proof}

The small probability in \eqref{eq:ball} is needed
as a lower bound for the mass of the polynomial weight.
The next step will give that probability without
requiring independence of the coordinates of $X$.

%% file: small.tex
\section{Moving a set of independent angles}\label{sec:small}

We prove a lower bound for the mass of a small ball
around a prescribed point. It is convenient to include
the negative of that point in a random vector $B$.
There will be many more angles than coordinates.
A displacement estimate summed in absolute value over
the angles would be too expensive. A change of variables
lets us use their squared displacements instead.

\begin{lem}[Adjusting the angles]\label{lem:move}
Take $d=n^{v+o(1)}$ and $20\epsilon<1/2-v$,
$\epsilon>0$. Suppose
\[
                   X=B+\sum_{p\in\Rp} f_p(\theta_p)
                              \quad\text{in }\R^d,
\]
where $\Rp$ is finite, the $\theta_p$ are independent
uniform angles independent of $B$, and the $f_p$
are $2\pi$-periodic, twice continuously differentiable
and of mean zero. Write $b_*=n^{(v-1)/2+\epsilon}$.
Assume
\begin{align}
    \EE\|X\|^2&\le d n^{2\epsilon},
       &\max_{p,\theta}\|f_p^{(j)}(\theta)\|
                   &\le b_* \quad(j=1,2),               \label{eq:column}\\
    \sup_{\|a\|=1}\sum_p\sup_\theta
                 |\langle a,f_p^{(j)}(\theta)\rangle|^2
       &\le n^{2\epsilon} \quad(j=1,2),                 \label{eq:op}\\
    \sum_p\EE\big[f_p'(\theta_p)f_p'(\theta_p)^{\tr}\big]
       &\succeq I_d.                                  \label{eq:lower}
\end{align}
The last inequality is of quadratic forms. Then
\eqref{eq:ball} holds, even with $n^{-4}$ replaced by
$n^{-C_0}$ for any fixed $C_0>0$.
\end{lem}

\subsection{The matrix at the original angles}

Write $D_0$ for the matrix with columns $f_p'(\theta_p)$
and $G_0=D_0D_0^{\tr}$. With probability $1-o(1)$
we have $G_0\succeq I_d/2$. Indeed for a real unit vector
$a$, $\langle G_0a,a\rangle$ is a sum of independent
terms in $[0,b_*^2]$ with total expectation at least one.
The probability of a sum below $3/4$ is at most
$\exp(-c/b_*^2)$ for some absolute $c>0$.
Bound $\exp(-t x/b_*^2)$ on this interval by the chord
between the endpoints, multiply expectations and use
$1-\e^{-t}>3t/4$ for small positive $t$.
Take a net of the sphere with mesh $n^{-3\epsilon}/100$
and logarithmic cardinal $O_\epsilon(d\log n)$.
We have $1-v-2\epsilon>v$, and
$\|G_0\|_{\op}\le n^{2\epsilon}$ by \eqref{eq:op}.
This proves the assertion.

Put $S_*=\sqrt d\,n^{2\epsilon}$. With probability
$1-o(1)$ we have in addition
\begin{equation}\label{eq:typical}
            \|X\|\le S_*,
        \qquad \left\|\sum_p f_p''(\theta_p)\right\|\le S_* .
\end{equation}
For the latter use independence and zero means to
add second moments, then sum \eqref{eq:op} over an
orthonormal basis. For the former use \eqref{eq:column}.

\subsection{A small displacement reaching zero}

Fix any configuration with these three bounds. For
$t\in\R^d$, $\|t\|\le 8S_*$, put
\begin{equation}\label{eq:move}
             \widetilde\theta_p=\theta_p+
                            \langle t,f_p'(\theta_p)\rangle
                             \pmod{2\pi}
\end{equation}
and denote the new sum including $B$ by $X(t)$.
Its derivative at zero is $G_0$. Throughout the ball,
\begin{equation}\label{eq:differ}
      \|DX(t)-G_0\|_{\op}
                   \le n^{2\epsilon} b_*\|t\|=o(1).
\end{equation}
To check this, take a matrix coefficient in two
unit directions. Integrate $f_p''$ in the change of
the column for the first direction, using the bound
$b_*\|t\|$ for each displacement. Use Cauchy--Schwarz
and \eqref{eq:op} for the resulting list of projections
of $f_p''$ and that of $f_p'$ in the other direction.
The exponent in the bound is at most
$v-1/2+5\epsilon+o(1)$.

The map $t\mapsto t-G_0^{-1}X(t)$ takes the closed
ball of radius $4S_*$ into itself and is a contraction
there, since its value at zero has norm $\le2S_*$
and its derivative has norm $o(1)$. Thus $X(t)$ vanishes
somewhere in that ball. As $\|DX(t)\|_{\op}\le 2n^{2\epsilon}$
on the larger ball, the proportion of the larger ball on
which $\|X(t)\|\le n^{-C_0}$ is at least
\begin{equation}\label{eq:vol}
          \left(\frac{n^{-C_0-3\epsilon}}{32 S_*}\right)^d
                      \ge \exp(-O_{C_0,\epsilon}(d\log n)).
\end{equation}
This uses only the existence of a zero, so no measurable
choice of one is required.

\subsection{The cost in probability}

Now fix $t$ in the larger ball. The map
\eqref{eq:move} of the angles is a product of circle
diffeomorphisms. Their derivatives
$1+\langle t,f_p''(\theta_p)\rangle$ are uniformly
$1+o(1)$, even off the chosen event, by \eqref{eq:column}.
On the event, the logarithm of the Jacobian determinant
is at least
\begin{equation}\label{eq:jac}
    -8 S_*^2-O(n^{2\epsilon}S_*^2)\ge-O(d n^{6\epsilon}).
\end{equation}
Use $\log(1+x)\ge x-C x^2$ for $|x|\le1/2$.
The linear terms together are bounded using the
\emph{sum} in \eqref{eq:typical}, the squares by
\eqref{eq:op}.

Average the left side of the proportion estimate
\eqref{eq:vol} over the chosen event. On interchanging
the integrals, change variables for each fixed $t$,
leaving $B$ unchanged. By \eqref{eq:jac} the result
is at most
\[
         \exp(O(d n^{6\epsilon}))\,
                        \PP\{\|X\|\le n^{-C_0}\}.
\]
Comparing with \eqref{eq:vol} proves
Lemma~\ref{lem:move}.

%% file: angular.tex
\section{Controlling a single coordinate}\label{sec:angular}

We show that an individual error has the scale
$a_0/\sqrt d$, up to a constant depending on the
moment. The radial weight in \eqref{eq:cheby} may
be difficult to differentiate relative to its small
mean. We use vector fields along which its derivative
vanishes.

\begin{lem}[Coordinate moments]\label{lem:angular}
Suppose the hypotheses of Lemmas~\ref{lem:filter}
and \ref{lem:move} hold for the same $X$, with
\eqref{eq:loss} and $\#\Rp$ at most a fixed power
of $n$. For $W_*=W_*(Q)$ as in \eqref{eq:cheby},
any coordinate $i$ and any fixed integer $k\ge1$,
\begin{equation}\label{eq:coordinate}
        \EE[W_* |X_i|^{2k}]
                          \ll_k n^{-2k\lambda}\EE W_* .
\end{equation}
\end{lem}

\subsection{Estimates needed on the angles}

Use $D_0,G_0$ from Section~\ref{sec:small}. Write
$d_p=f_p'(\theta_p)$ and $e_p=f_p''(\theta_p)$.
Except on an event of probability at most
$\exp(-n^{v+12\epsilon})$, both
\begin{equation}\label{eq:strongG}
             G_0\succeq I_d/2,\qquad
                     \left\|\sum_p e_p\right\|\le\sqrt d\, n^{8\epsilon}
\end{equation}
hold. For the first inequality, the net proof of
Lemma~\ref{lem:move} bounds the failure probability
by $\exp(O_\epsilon(d\log n)-c/b_*^2)$.
For the second, a projection onto a unit vector is a
sum of independent centred variables with sum of
squared bounds at most $n^{2\epsilon}$ by
\eqref{eq:op}. Its two-sided tail at $x>0$ is at most
$2\exp(-c x^2 n^{-2\epsilon})$. Indeed a centred
variable of modulus at most $a$ has exponential
moment at most $\cosh(at)\le\exp(a^2 t^2/2)$ at real
$t$, by the chord bound. Apply this estimate on a
$1/2$-net at $x=\sqrt d\, n^{8\epsilon}/2$.
The exponent before the cost of the net has size
$n^{v+14\epsilon+o(1)}$.

Since $W_*\le1$ on $Q\le a_0^2$, \eqref{eq:filtered}
allows us to discard the exceptions in
\eqref{eq:strongG} and the event $Q>a_0^2$ when
estimating expectations of $W_*$ times any
polynomially bounded function. The error is
$O_{H_0}(n^{-H_0})\EE W_*$ for every fixed $H_0$.

\subsection{A divergence identity}

Fix $i,k$. For $x\in\R^d$ put
\[
            V(x)=x_i^{2k-1}(\|x\|^2\mathbf e_i-x_i x),
\]
where $\mathbf e_i$ is the coordinate unit vector.
Then $x\cdot V(x)=0$,
$\|V(x)\|\le\|x\|^2 |x_i|^{2k-1}$, and
\begin{equation}\label{eq:div}
       \operatorname{div} V(x)=
          (2k-1)\|x\|^2 x_i^{2k-2}-(d+2k-2)x_i^{2k}.
\end{equation}
For example the derivative of $x_i^{2k-1}\|x\|^2$
in direction $i$ contributes
$(2k-1)\|x\|^2 x_i^{2k-2}+2x_i^{2k}$, while
$\operatorname{div}(x_i^{2k}x)=(d+2k)x_i^{2k}$.

Let $\phi$ be a smooth cutoff applied to the least
eigenvalue of $G_0$, vanishing up to $1/4$ and equal
to one from $1/2$ on, with values in $[0,1]$.
Lift $V$ to the vector field in the angles
\begin{equation}\label{eq:lift}
        U_*=\phi D_0^{\tr}G_0^{-1}V(X),
\end{equation}
set to zero where $\phi=0$.
This field is Lipschitz. Indeed the least eigenvalue
is Lipschitz in operator norm by its variational
formula, and the inverse is used only with a
fixed lower bound. Work first at fixed $B$ in
Lemma~\ref{lem:move}. The derivative of the map
into $X$ is $D_0$, and $D_0 U_*=\phi V(X)$. Thus
the derivative of $W_*$ in direction $U_*$ is zero.

Integrate the divergence of $W_* U_*$ on the torus,
then average in $B$. This integration is valid
coordinate by coordinate for periodic Lipschitz
functions, using almost everywhere derivatives.
In differentiating $V(X)$ the trace is
$\phi\operatorname{div}V(X)$ by
$D_0D_0^{\tr}G_0^{-1}=I_d$ on the support. We obtain
\begin{equation}\label{eq:ibp}
    \EE W_*\left(\phi\operatorname{div} V(X)+
                                  H_*\cdot V(X)\right)=0,\qquad
    H_*=\sum_p\partial_{\theta_p}(\phi G_0^{-1} d_p).
\end{equation}

The vector $H_*$ is polynomially bounded almost
everywhere. In fact
$\partial_{\theta_p}G_0=e_p d_p^{\tr}+d_p e_p^{\tr}$
and $|\partial_{\theta_p}\phi|\ll b_*^2$.
On \eqref{eq:strongG}, differentiation of the inverse
gives
\begin{equation}\label{eq:Hstar}
      \|H_*\|\le 2\left\|\sum_p e_p\right\|
                              +8 b_*\sum_p\|d_p\|^2
                           \ll \sqrt d\, n^{8\epsilon}.
\end{equation}
Indeed $\sum\|d_p\|^2\le d n^{2\epsilon}$ by
\eqref{eq:op}, and $\sqrt d\,b_*=n^{v-1/2+\epsilon+o(1)}$.

\subsection{Taking moments}

Set $t=n^{-\lambda}$ and
$Z^{2k}=\EE[W_*|X_i|^{2k}]/\EE W_*$, $Z\ge0$.
Substitute \eqref{eq:div} into \eqref{eq:ibp},
restrict to \eqref{eq:strongG} and $Q\le dt^2$ as
justified above, and divide by $d\EE W_*$. By
\eqref{eq:Hstar} and H\"older under the normalized
weight,
\[
     Z^{2k}\le (2k-1)t^2 Z^{2k-2}
         +O(\sqrt d\,n^{8\epsilon} t^2 Z^{2k-1})
         +O_{H_0}(n^{-H_0}) .
\]
For $k=1$ the factor $Z^0$ means one. Since
$\sqrt d\,n^{8\epsilon}t=o(1)$ by \eqref{eq:loss},
division by $t^{2k}$ and a choice $H_0>2k\lambda$
give $Z/t\ll_k1$. This proves Lemma~\ref{lem:angular}.

%% file: sampling.tex
\section{Sampling several derivatives on the same grid}\label{sec:sampling}

For a fixed choice of ordinates the list \eqref{eq:jet}
has real dimension
\[
                     d=2N(J+1)=n^{v+o(1)} .
\]
Identify the complex list with its real and imaginary
parts, with the Euclidean norm. A real linear functional
can be written as the real part of a complex linear
combination, with the same norm for its coefficient
vector. To see the projections coming from a prime,
define for complex coefficients $a=(a_{lj})$
\begin{equation}\label{eq:Fa}
       F_a(x)=\sum_{l,j} a_{lj}(-x)^j
                                  \e^{-\ii q t_l x}.
\end{equation}
The contribution of the term $p^{-mw}$ to the complex
combination of normalized derivatives has the factor
$F_a(m\log p/q)$ besides $p^{-ms}$. We need both
an upper bound and a lower bound on the sums of
squares of these factors.

\subsection{Upper bounds on every block}

Take any grid in $[0,Y]$ with separation $\ge A/q$
where $A\ge1$. On any fixed compact interval $I$,
\begin{equation}\label{eq:L2}
    \int_I |F_a|^2\ll\|a\|^2,\qquad
            \int_I |F_a'|^2\ll (qY)^2\|a\|^2.
\end{equation}
Indeed insert a fixed smooth majorant of the indicator.
Two integrations by parts bound the blocks with
indices $l,l'$ in the resulting quadratic form by
$O((1+q|t_l-t_{l'}|)^{-2})$ for the first estimate.
The row sums of these bounds are $O(1)$, since the
block size is fixed. The derivative brings down
$qt_l$ or differentiates the bounded monomial factors,
so the same proof gives the second estimate.
The constants may depend on $I$ and $J$.

For $m\ge1$ the points $m\log p/q$ with $P<p\le2P$,
$p^m\le n^{C_1}$ have spacing $\gg1/(Pq)$
and lie in $[0,C_1]$. Apply \eqref{eq:sob} on disjoint
intervals of length comparable to $1/(q(P+Y))$
about them and use \eqref{eq:L2}. We get
\begin{equation}\label{eq:upperF}
          \sum_{\substack{P<p\le2P\\p^m\le n^{C_1}}}
                  |F_a(m\log p/q)|^2
                     \ll q(P+Y)\|a\|^2.
\end{equation}
The same estimate includes $p=2$ in the first block.

\subsection{A band with a lower bound}

The width needed below follows from classical
inequalities for divided differences. Indeed, repeat
each frequency $qt_l$ exactly $J+1$ times. The
divided differences at a repeated point give the
exponential times successive powers of $x$, up to
fixed nonzero factors. Theorem~3(ii) of Avdonin and
Moran \cite{AvMoran} gives a lower bound for these
functions on any interval of length greater than
$2\pi$ times the upper uniform density. Here is how
it gives uniformity over finite grids. If the lower
constant could tend to zero, translate the successive
finite blocks of frequencies to form one sequence
with gaps at least $A$ between distinct frequencies.
One can extend it to the left with the same gap.
Its upper uniform density is at most $(J+1)/A$.
Each translated block keeps its norm ratio, a
contradiction. See also the work of Baiocchi,
Komornik and Loreti \cite{BaiKL} as described in
\cite[Section~3]{BarKM}.

We give a direct proof for repeated frequencies.
For the use of a function supported in the
frequency gap see the proof of
\cite[Lemma~2.2]{KomFourier} for pure exponentials.

\begin{lem}\label{lem:ingham}
For a fixed interval $I$ of length greater than
$(J+1)d_0$ one has
\begin{equation}\label{eq:gramlower}
                           \int_I|F_a|^2\gg_{I,J,A}\|a\|^2 .
\end{equation}
\end{lem}

\begin{proof}
By translation we can take $I=[-R,R]$. This changes
each polynomial by a fixed invertible change of
coefficients and a unit factor. Put
\[
      h(t)=\begin{cases}
          \cos^{J+1}(\pi t/A),& |t|\le A/2,\\
          0,& |t|>A/2.
           \end{cases}
\]
Use the Fourier transform
$\widehat h(x)=\int h(t)\e^{-\ii xt}\dd t$.
Write $P_l(x)=\sum_j a_{lj}(-x)^j$ and
$g_l=P_l(-\ii\partial_t)h$.
The zero of order $J+1$ at each endpoint ensures
that no boundary mass occurs up to order $J+1$ of
weak differentiation. The translates of the $g_l$
by $qt_l$ have disjoint interiors of their supporting
intervals. By Plancherel,
\begin{align*}
  R^2\|h\|_1^2\int_I |F_a|^2
     &\ge \int_{\R}(R^2-x^2)|\widehat h(x)|^2 |F_a(x)|^2\dd x\\
     &=2\pi\sum_l\left(R^2\|g_l\|_2^2-\|g_l'\|_2^2\right).
\end{align*}
On $[-A/2,A/2]$, the cosine power expands in
$J+2$ orthogonal exponentials with nonzero
coefficients at frequencies
$\nu_j=(2j-J-1)\pi/A$, $0\le j\le J+1$. Thus
\[
        \|g_l'\|_2\le ((J+1)\pi/A)\|g_l\|_2,\qquad
        \|g_l\|_2^2\gg\sum_j |P_l(\nu_j)|^2
                                      \gg\sum_{j=0}^J|a_{lj}|^2 .
\]
For the last inequality the evaluation map is
injective in fixed dimension. Use $R>(J+1)\pi/A$.
\end{proof}

\subsection{Prime counts in a logarithmic interval}

We give both the lower bound for interpolation and
the more precise count for Theorem~\ref{thm:constants}.
Let $a_*>0$ and fix
\begin{equation}\label{eq:cprime}
                   v<c_*<(19/40)a_* .
\end{equation}
In a logarithmic interval of length
$\ell\asymp n^{-c_*}$ starting at $\log X$, with
$n^{a_*}\le X\le n^{C_1}$, we have
\begin{equation}\label{eq:primerule}
             \#\{p:\log X\le\log p<\log X+\ell\}
                            \gg X\ell/\log X.
\end{equation}
Indeed the length in the original variable is
$(1+o(1))X\ell$, exceeding $X^{21/40+\delta_0}$
for some fixed $\delta_0>0$. Baker, Harman and Pintz
\cite[p.~562, first display]{BHP} give the required
lower bound in intervals starting at $x$ of length
$x^{0.525}$. We use the count at the end of their
proof, also recorded in \cite[p.~2, (1.3) and text
below]{ALShort}. Fill the interval successively with
such intervals, losing at most $O(X^{0.525})$ in
length. All left endpoints are comparable to $X$.

When $c_*<(13/30)a_*$ we have the asymptotic
\begin{equation}\label{eq:pnt}
            \#\{p:\log X\le\log p<\log X+\ell\}
                         \sim X\ell/\log X .
\end{equation}
Use Guth and Maynard \cite[Corollary~1.3]{GuthMay}
for lengths between $X^{17/30+\delta_0}$ and
$X^{0.99}$, decreasing $\delta_0$ if necessary.
For longer intervals use successive pieces of
length $X^{0.9}$ and discard one remainder, which
is negligible even by counting integers.
Both conclusions hold uniformly for any fixed
positive fraction of each interval.

For clarity about the use of sieve bounds,
\eqref{eq:primerule} alone suffices for every
occurrence of $19/40$ in the statements. If one
uses the lower bound in \cite[Theorem~2, row
$\theta=0.520$]{LiShort}, the corresponding
conclusions follow with $12/25$ in its place.
Indeed use intervals ending at $x$ of length
$x^{0.52+\epsilon}$ with $\epsilon$ smaller than
the exponent margin, filling from the right. We
keep the published bound of \cite{BHP} in the
statements. The result using \eqref{eq:pnt} has
a different requirement.

\subsection{Every direction on the free band}

For $\Rp$ in Section~\ref{sec:plan}, take $A$
sufficiently large. We claim
\begin{equation}\label{eq:lowerF}
         \sum_{p\in\Rp}p^{-2s}|F_a(\log p/q)|^2
                        \gg n^{-2\omega\gamma_3}\|a\|^2.
\end{equation}
Take a fixed interval $I\subset(\gamma_2,\gamma_3)$
of length $>(J+1)d_0$, using the choice of $A$.
Apply \eqref{eq:gramlower} and choose $c_*$ as
in \eqref{eq:cprime} with $a_*=\beta$.
Partition $I$ into intervals $I'$ of equal length
$\delta\asymp n^{-c_*}/q$. By \eqref{eq:primerule}
each receives at least a constant times $X\delta$
primes in the variable $x=\log p/q$, where $X$
is the exponential of $q$ times its left endpoint.
Their total weight in $p^{-2s}$ is
$\gg n^{-2\omega\gamma_3}\delta$. Integrate from
the point of smallest $|F_a|$ among these primes
to get
\[
      \int_{I'}|F_a|^2
        \le 2\delta\min_{\log p/q\in I'}|F_a(\log p/q)|^2
                           +2\delta^2\int_{I'}|F_a'|^2 .
\]
Summed over $I'$ the last terms cost
$O(n^{2(v-c_*)})\|a\|^2$ by \eqref{eq:L2}.
They can be absorbed in the integral lower bound.
Use the weight estimate on each $I'$ to obtain
\eqref{eq:lowerF}. No loss proportional to the
number of ordinates enters this comparison.

%% file: bias.tex
\section{Choosing a law for the prime phases}\label{sec:bias}

We now put a probability law on the finite torus of
the $z_p$ for $p\le n^{C_1}$. They are independent,
with the indicated densities relative to uniform
angular measure.
\begin{enumerate}
\item For $p\le X_0$, write $z_p=u_p\e^{\ii\theta_p}$
and give $\theta_p$ density $K_{M_p}$ of
\eqref{eq:kernel}.
\item For $p\in\Pp$ the density is
$1+2\Re(\bar b_p z_p)$.
\item For all other primes the law is uniform.
This includes the whole band $\Rp$.
\end{enumerate}
The density of the product law will be denoted by
$W_0$. In this section probabilities and expectations
are under this law. It makes $P_0$ the mean of the
small prime powers through $X_0$ and $P_1$ the mean
from $\Pp$, since $\EE z_p=b_p$ there and all higher
positive powers have mean zero.

The random vector to which we will apply
Lemmas~\ref{lem:filter}, \ref{lem:move} and \ref{lem:angular}
is
\begin{equation}\label{eq:X}
              X=n^\omega(\Tay(P(\cdot\,;z))-\veca)
                                \quad\text{in }\R^d .
\end{equation}
Its norm is bounded by a fixed power of $n$ by the
absolute sum in \eqref{eq:short} and the assumed
approximation \eqref{eq:means}, which bounds the
targets as well. All calculations are uniform in the grid and the
choices realizing \eqref{eq:means}. We choose
\eqref{eq:bands} sufficiently close to one. To be
specific it suffices in this section to take
\begin{equation}\label{eq:betaclose}
                         1-\beta<\epsilon/10
\end{equation}
where $\epsilon$ is from \eqref{eq:loss}.

\subsection{The size of the fluctuations}

The only terms missed in the stated means are from
$p\le X_0$ with $p^m>X_0$, $m\ge2$.
By \eqref{eq:powers} with $s$ in place of $s_0$ they
cost at most $n^{-\beta\omega+o(1)}$ per normalized
derivative, since $m\log p/q\le C_1$ in the finite sum.
Thus
\begin{equation}\label{eq:bias}
              \|\EE X\|\le \sqrt d\,n^{\omega(1-\beta)+o(1)}
\end{equation}
by \eqref{eq:means}.

For a unit projection represented by $a$ in
\eqref{eq:Fa}, the contribution of the prime $p$
before centring has Lipschitz constant in its angle
at most
\begin{equation}\label{eq:lippa}
            L_p=C n^\omega
                \sum_{m:p^m\le n^{C_1}} p^{-ms}
                                      |F_a(m\log p/q)|.
\end{equation}
Its modulus is bounded by the same expression.
For $p\le X_0$ the density on $[-\pi,\pi]$ satisfies
$K_{M_p}(\theta)\ll\sqrt{M_p}\exp(-cM_p\theta^2)$.
Indeed for normalization integrate first on
$|\theta|\le M_p^{-1/2}$, then use
$\cos(\theta/2)\le\exp(-c\theta^2)$.
Consequently the centred real contribution has
exponential moment at real $t$ bounded by
\begin{equation}\label{eq:gen}
   \exp(C t^2 L_p^2/M_p)\quad(p\le X_0),
        \qquad\exp(Ct^2 L_p^2)\quad(p>X_0).
\end{equation}
For clarity, subtract an independent copy in the
exponential moment, which gives an upper bound by
Jensen. The difference is symmetric and its
$2m$-th moment is at most $C^m m!$ times the
$2m$-th power of $L_p/\sqrt{M_p}$ or $L_p$,
by the Lipschitz estimate and the angular tail,
or by boundedness. Expand in powers of $t$ and use
$(2m)!\ge(m!)^2$.

On any block $P_*<p\le 2P_*$ restricted to $p\le X_0$,
\eqref{eq:upperF} gives
\begin{align}
  \sum_p L_p^2/M_p
    &\le n^{2\omega-1+\epsilon'+o(1)}
                        P_*^{1-2s}(P_*+Y)
                     \ll n^{\epsilon'+o(1)} .            \label{eq:subblock}
\end{align}
Here $M_p\gg n^{1-\epsilon'}/P_*$, and summing the
bounds over powers costs at most logarithmic factors.
For the last inequality use $P_*^{2-2s}\le n^{2u}$,
$P_*^{1-2s}\le1$ and $Y<n^{2u}$. On the remaining
blocks the same proof without $M_p$ gives
\begin{equation}\label{eq:subbig}
  \sum_p L_p^2
       \le n^{2\omega+o(1)} P_*^{-2s}(P_*+Y)
       \ll n^{2\omega(1-\beta)+o(1)}
                         \qquad(P_*\ge X_0/2).
\end{equation}
We used $\beta>v$. Summing over the blocks, multiplying
\eqref{eq:gen} and optimizing in $t$ proves the tail
in \eqref{eq:subg}, even with $\epsilon/2$ in place
of $\epsilon$, by \eqref{eq:betaclose}. Together with
\eqref{eq:bias} this proves $\EE\|X\|^2\le d n^{2\epsilon}$
for large $n$ by summing second moments over the
coordinate directions.

\subsection{The reserved angles}

Use as $f_p$ of Lemma~\ref{lem:move} the contribution
of $p\in\Rp$ to \eqref{eq:X}, including all its powers
in \eqref{eq:short}. It depends only on the angle of
$z_p$ and has mean zero. The vector from the remaining
terms is independent. The first two derivatives in
angle each have norm
\[
             \ll \sqrt d\, n^{\omega-\gamma_2s}
                  \le n^{(v-1)/2+\epsilon}
\]
for large $n$, by summing the geometric series
with a possible factor $m$. This verifies
\eqref{eq:column}. For \eqref{eq:op} the sum of
squared maxima of projections is bounded as in
\eqref{eq:subbig} with a possible extra factor
$O(\log n)$ inside \eqref{eq:lippa}, which is harmless.

Finally, for any real unit direction described by $a$,
the expectation of the sum of squares of the projections
of $f_p'$ is at least
\[
               \frac{\alpha^2}{2}n^{2\omega}
                     \sum_{p\in\Rp}p^{-2s}|F_a(\log p/q)|^2.
\]
The distinct positive powers have orthogonal real
projections under a uniform rotation, and we kept
only the first. By \eqref{eq:lowerF} this is
$\gg n^{2\omega(1-\gamma_3)}$, at least one for
large $n$. This proves \eqref{eq:lower} and hence
\eqref{eq:ball}. Since $\#\Rp\le n$, we also have \eqref{eq:coordinate}
under the law with density $W_0$.

%% file: transport.tex
\section{Returning to a single translation}\label{sec:transport}

We need the moment bounds with $z_p$ given by
\eqref{eq:zp}. The number of primes with nonzero
$b_p$ can exceed the number of phases we can
control individually. The reason why
\eqref{eq:budget} suffices is that a bias uses a
nonconstant character with probability of order
its squared size, in a sense made precise below.

\subsection{Truncating an analytic polynomial}

Write $\EE_0$ for expectation on the finite torus
under uniform independent phases, and $W_s$ for
the product of the densities on $p\le X_0$ alone.
Let $c_p$ satisfy $b_p=c_p/(1+|c_p|^2)$,
$|c_p|\le 2|b_p|$, using the smaller solution for
the modulus, possible since $|b_p|\le1/2$.
Then
\begin{equation}\label{eq:prod}
       W_0=W_s |F|^2,\qquad F=\prod_{p\in\Pp}
                       \frac{1+\bar c_p z_p}{\sqrt{1+|c_p|^2}} .
\end{equation}
The squared moduli of the coefficients of $F$ sum
to one. In this probability distribution, the degree
of a monomial is the sum of independent Bernoulli
variables with success probabilities
$|c_p|^2/(1+|c_p|^2)$. Their sum of means is at most
$4n^{1-\tau}$.

Fix $\max(\mu,1-\tau)<\nu_1<1$ and let $F_*$ consist
of the terms of $F$ of total degree at most
$K=\lfloor n^{\nu_1}\rfloor$. By Parseval and the
exponential moment of that sum at parameter one,
\begin{equation}\label{eq:polycut}
 \begin{split}
        \EE_0|F-F_*|^2&\le \exp\big(-K+4(\e-1)n^{1-\tau}\big),\\
        \EE_0\big||F|^2-|F_*|^2\big|&\le 2(\EE_0|F-F_*|^2)^{1/2}.
 \end{split}
\end{equation}
The second estimate is Cauchy--Schwarz.

Use the polynomial weight
\begin{equation}\label{eq:bigW}
       W=W_s |F_*|^2 W_*(Q),\qquad
                   m_*=\EE_0(W_0 W_*(Q)).
\end{equation}
The polynomial in \eqref{eq:cheby} has size at most
$\exp(O(n^\mu\log n))$ on the torus, by the coefficient
bound and the polynomial bound on $Q$. This remains
true after multiplication by any fixed power of any
component $X_i$. As $W_s$ is independent of $F,F_*$
and of mean one, the cost of replacing $F$ by $F_*$
in the weighted expectations of these powers is
$O(\e^{-K/4})$ by \eqref{eq:polycut}. Thus
\eqref{eq:filtered} and \eqref{eq:coordinate} give
\begin{equation}\label{eq:weightedQ}
 \begin{split}
   \EE_0 W&=(1+o(1))m_*,\qquad
                 m_*\ge\exp(-n^{v+11\epsilon}),\\
   \EE_0(WX_i^{2k})&\ll_k n^{-2k\lambda}m_*
                                  \qquad(k\ge1\text{ fixed}).
 \end{split}
\end{equation}
We used $\nu_1>\mu>v+11\epsilon$.

\subsection{The cost of a character}

For a trigonometric polynomial $H$ in the prime angles
let $\|H\|_{\rm W}$ be the sum of the absolute Fourier
coefficients. For a character $\prod_p z_p^{k_p}$
its size here means $\sum_p |k_p|\log p$.
Suppose for some fixed $\delta_1>0$ that
\begin{equation}\label{eq:character}
  \log(2+\|H\|_{\rm W})\le n^{1-\delta_1},
                 \qquad
   \max_{\rm characters}\sum_p |k_p|\log p\le n^{1-\delta_1}.
\end{equation}
Upon substitution of \eqref{eq:zp}, every nonconstant
character has frequency of modulus at least
$\exp(-n^{1-\delta_1})$. Indeed this modulus is
$|\log(a/b)|$ for distinct positive integers $a,b$
each bounded by $\exp(n^{1-\delta_1})$, by unique
factorization. Its average has modulus at most twice
the reciprocal of $L$ times the reciprocal frequency.
The constant character is unchanged. Consequently
\begin{equation}\label{eq:averages}
                         \av{H}=\EE_0 H+O(\e^{-cn})
\end{equation}
for a fixed $c>0$, independently of the $Z_p$.

We verify \eqref{eq:character} for $W$ and $WX_i^{2k}$.
Both costs are subadditive on taking products.
The factors $K_{M_p}$ in $W_s$ have degree $M_p$
and absolute sums of coefficients
$K_{M_p}(0)\ll\sqrt{M_p}$ since their coefficients
before rotation are nonnegative. Thus the contribution
of the small primes to the first bound is
$O(n^\beta\log n)$ and to the second at most
\[
              \sum_{p\le X_0} M_p\log p
                          \ll n^{1-\epsilon'}(\log n)^2.
\]
For $F_*$ there are at most $(1+n^3)^K$ monomials.
By Cauchy--Schwarz the Wiener norm is at most the
square root of this number, as $\EE_0|F_*|^2\le1$.
The maximum character size is at most $3Kq$.

The Wiener norms of $X_i$ and $Q$ are polynomially
bounded by the absolute sums in \eqref{eq:short},
with fixed normalized derivatives and polynomially
bounded data. Characters in either one use at most
two prime powers through $n^{C_1}$ and have size
$O(\log n)$. The coefficient and degree bounds of
Lemma~\ref{lem:filter} therefore give remaining costs
$O_k(n^\mu\log n)$ in both estimates of
\eqref{eq:character}. All the exponents have a fixed
margin below one.

\subsection{All coordinates at once}

Take $0<\epsilon_2<\omega+\lambda-b$ and a fixed
integer $k$ with $2k\epsilon_2>v$.
Equations~\eqref{eq:weightedQ} and \eqref{eq:averages}
and Markov's inequality show that the normalized
$W$-mass where some coordinate exceeds
$n^{-\lambda+\epsilon_2}$ in modulus is
$O_k(d n^{-2k\epsilon_2})m_*=o(m_*)$.
The exceptions in \eqref{eq:remainder} cost at most
$O(\e^{-cn}\|W\|_{\rm W})=o(m_*)$ as well.
The remaining translations have measure at least
$L m_*/(2\|W\|_{\rm W})$, which implies
\eqref{eq:mass} after choosing $\delta>0$ small.
By \eqref{eq:X} and Cauchy's formula for the
remainder with $B=b+1$, each error is
$O(n^{-\omega-\lambda+\epsilon_2}+n^{-b-1})$.
This proves Proposition~\ref{prop:transfer}.
The averaging argument is deterministic for all
the allowed choices of grids, phases, biases and
data, once the conclusion of
Section~\ref{sec:averaging} holds.

%% file: quadrature.tex
\section{Replacing a density by primes}\label{sec:quadrature}

It remains to achieve \eqref{eq:means}. We allow
first a continuous range of logarithmic frequencies
$x$, with $x=\log p$ in the discrete problem.
For an integrable complex density $B$, define
\begin{equation}\label{eq:interp}
          \Lp_{lj}(B)=\int B(x)(-x/q)^j\e^{-\ii t_l x}\dd x .
\end{equation}
Near $\log X$ the total size of prime terms per
unit length is of order $X^u/q$. This determines
the maximum allowed size of $B$. There is also a
cost in squared biases, best estimated by distributing
each integral over the available primes by a rule
of minimum Euclidean norm.

\begin{lem}[Quadrature]\label{lem:quad}
Fix $a_*>0$, $v<(19/40)a_*$, and any
fixed $C_1>a_*$. Let $B$ be supported in
$[a_*q,C_1 q]$ with $\int|B|$ at most a fixed
power of $n$. For any fixed $B_1>0$ one can choose
complex $b_p$ for $n^{a_*}\le p\le n^{C_1}$ giving
\begin{equation}\label{eq:quad}
            \max_{l,j}|\Tay_{lj}(P_1)-\Lp_{lj}(B)|
                                      \ll n^{-B_1}
\end{equation}
for $P_1(w)=\alpha\sum_p b_p p^{-w}$, with
\begin{align}
        \max_p |b_p|&\ll q\sup_x \e^{-u x}|B(x)|,           \label{eq:peak}\\
        \sum_p |b_p|^2&\ll q\int \e^{2\omega x}|B(x)|^2\dd x .
                                                            \label{eq:integral}
\end{align}
Moreover if $v<(13/30)a_*$ one can obtain
\begin{equation}\label{eq:precisecost}
         \sum_p |b_p|^2\le (1+o(1))\alpha^{-2}
                        \int x\,\e^{2\omega x}|B(x)|^2\dd x .
\end{equation}
The estimates hold for all lists with $0\le t_l\le Y$
and all fixed orders $0\le j\le J$, with no
separation required.
\end{lem}

\begin{proof}
Take $c_*$ as in \eqref{eq:cprime}, smaller than
$(13/30)a_*$ when proving \eqref{eq:precisecost}.
Partition the band into intervals $I$ of equal
length $\ell\asymp n^{-c_*}$. For an interval
starting at $x_I=\log X$ put $t=(x-x_I)/\ell$,
$t_p=(\log p-x_I)/\ell$ for each of the $m_I$ primes
in the interval. Use half-open intervals throughout.
Then
\[
                        m_I\asymp X\ell/x_I
\]
by \eqref{eq:primerule} and Brun--Titchmarsh,
since $\log(X\ell)\gg\log X$. The same comparison
holds for every fixed positive fraction of $I$.

For a fixed integer $k$ write
\begin{equation}\label{eq:cell}
 \begin{split}
   V(t)&=(1,t,\ldots,t^{k-1})^{\tr},\qquad
    G_I=m_I^{-1}\sum_{\log p\in I} V(t_p)V(t_p)^{\tr},\\
   M_I&=\int_I B(x)V(t)\dd x,\qquad
    b_p=\frac{p^s}{\alpha m_I} V(t_p)^{\tr}G_I^{-1}M_I .
 \end{split}
\end{equation}
To see that $G_I$ has bounded inverse, use $k$
fixed separated subintervals of $(0,1)$, each of
positive length. A polynomial of degree $<k$ has the
sum of its squared minima in modulus on these intervals
bounded below by a constant times the squared norm of
its coefficients. Indeed choose a minimizing point
in the closure of each interval and invert the
Vandermonde matrix, with gaps bounded below. Each
interval receives $\gg_k m_I$ nodes. This proves
the required lower bound on the quadratic form.

The weights $d_p=\alpha p^{-s} b_p$ integrate all
the monomials in $V$ exactly against $B(x)\dd x$
on $I$, by multiplication in \eqref{eq:cell}.
They satisfy
\[
      |d_p|\ll_k m_I^{-1}\int_I|B|,\qquad
                  \sum_{\log p\in I}|d_p|^2
                       = m_I^{-1} M_I^*G_I^{-1}M_I .
\]
Here $*$ denotes conjugate transpose. These weights
have minimum norm since they lie in the span of the
rows prescribing the moments and are orthogonal to
the kernel of that prescription. The first bound
gives \eqref{eq:peak}. The second and
$M_I^*G_I^{-1}M_I\ll_k\ell\int_I |B|^2$ give
\eqref{eq:integral} on summing, as $2s-1=2\omega$.

The $k$-th derivative of the factor multiplying $B$
in \eqref{eq:interp} is $O_{k,J}(Y^k)$ on $I$.
Remove its Taylor polynomial of degree $k-1$ at
the midpoint. By the bound on $\sum|d_p|$ the total
error is $O_{k,J}(n^{-k(c_*-v)}\int |B|)$.
Choose $k$ sufficiently large. This proves
\eqref{eq:quad}.

Finally in the range of \eqref{eq:pnt} we have
$m_I\sim X\ell/x_I$ and, uniformly in $I$,
\[
             G_I=G_*+o(1),\qquad
             G_*=\int_0^1 V(t)V(t)^{\tr}\dd t .
\]
Indeed approximate each monomial by a step function
on fixed subintervals, apply \eqref{eq:pnt} on each,
then refine the partition. Orthogonal projection
in $L^2[0,1]$ onto the polynomials of degree $<k$
gives $M_I^* G_*^{-1}M_I\le\ell\int_I |B|^2$
by scaling the interval to length one.
The inverse forms are comparable with factor
$1+o(1)$ by positive definiteness of $G_*$.
Consequently
\[
 \sum_{\log p\in I}|b_p|^2
       \le (1+o(1))\frac{X^{2s}}{\alpha^2 m_I}
                      M_I^* G_*^{-1}M_I
       \le (1+o(1))\frac{x_I X^{2\omega}}{\alpha^2}\int_I |B|^2 .
\]
This proves \eqref{eq:precisecost}.
\end{proof}

In applying Proposition~\ref{prop:transfer} it now
suffices to find one density on $[\gamma_0 q,3q]$
with
\begin{equation}\label{eq:cost}
          \sup_x \e^{-u x}|B(x)|\ll n^{-\delta_1},
          \qquad
          \int \e^{2\omega x}|B(x)|^2\dd x\ll n^{1-\delta_1}
\end{equation}
for some fixed $\delta_1>0$, whose list under
\eqref{eq:interp} is the target minus $\Tay(P_0)$
to within $O(n^{-\omega})$. Apply the lemma on this
band with $B_1=2$. The estimates permit addition of
a fixed number of such densities, even if their
supports overlap.

%% file: kernel.tex
\section{Interpolating an arbitrary list in one band}\label{sec:kernel}

We first solve \eqref{eq:interp} for general
separated ordinates. Fix an interval
$I=[r_-,r_+]\subset[\gamma_0,3]$ of length
$>(J+1)d_0$. To realize a list $a=(a_{lj})$, use
\begin{align}
  M_{lj,mk}&=\int_I (-t)^{j+k}\e^{-\ii q(t_l-t_m)t}\dd t,
                   \qquad c=M^{-1}a,                     \label{eq:M}\\
  B(x)&=q^{-1}\one_I(x/q)
            \sum_{m,k}c_{mk}(-x/q)^k\e^{\ii t_m x}.        \label{eq:density}
\end{align}
The least eigenvalue is bounded below by
Lemma~\ref{lem:ingham}, using the conjugate of the
coefficient vector in \eqref{eq:Fa}.
By direct integration and Cauchy--Schwarz,
\begin{equation}\label{eq:gramB}
       \Lp(B)=a,\qquad
       \|B\|_\infty\ll\sqrt N\|a\|_2/q,\qquad
       \int |B|^2=q^{-1}c^*M c\ll q^{-1}\|a\|_2^2 .
\end{equation}

\subsection{Proof of Theorem~\ref{prop:separated}}

Choose the $u_p$ of \eqref{eq:P01} so that for a
small fixed $\epsilon_3>0$,
\begin{equation}\label{eq:u}
                       \|\Tay(P_0)\|_\infty\le n^{\epsilon_3}.
\end{equation}
In fact take them independent and uniform on
the circle. In one coordinate each prime contributes
a centred variable bounded by $O(p^{-s})$, including
its powers, by a geometric series. The moments of
every fixed order are bounded by the chord bound
in Section~\ref{sec:angular}, applied to real and
imaginary parts, since $\sum p^{-2s}<\infty$.
Take a moment of order greater than
$(1+v)/\epsilon_3$ and use a union bound over
coordinates. This proves existence of such a choice.

Apply \eqref{eq:gramB} with
$a=\veca-\Tay(P_0)$. Since $\vartheta\ge0$ this gives
\[
             \|B\|_\infty\ll Y n^{\vartheta+\epsilon_3},
                      \qquad \int|B|^2\ll Y n^{2\vartheta+2\epsilon_3}.
\]
To satisfy \eqref{eq:cost} with $\epsilon_3$ small
enough, we need
\begin{equation}\label{eq:sepinterval}
        r_->(\vartheta+v)/u,\qquad
        r_+<((1-v)/2-\vartheta)/\omega .
\end{equation}
There is room for an interval longer than $(J+1)d_0$
precisely under $\vartheta<\Es$, by \eqref{eq:width}.
We also have room inside $[\gamma_0,3]$ for all
large enough $A$. Indeed at $\vartheta=\Es$ the
two endpoints in \eqref{eq:sepinterval} are within
$O_{s,J}(d_0)$ of $1+v$ and at smaller $\vartheta$
the open interval expands. Fix $\gamma_0$ as needed
by Proposition~\ref{prop:transfer} before taking $A$
large. The quadrature and that proposition now give
the assertion.

\subsection{Lists concentrated on few indices}

Here is a second use of \eqref{eq:gramB}. Suppose
$\vartheta\le u-v/2$, $M_0=n^\vartheta$, and
$\|a\|_2\ll M_0\sqrt{q H_0}$ with $H_0=n^\xi$
for $\xi>0$ sufficiently small.
We can realize $a$ with \eqref{eq:cost} by using
$I=[1+c,1+2c]$ for small fixed $c>0$ and taking
$A$ sufficiently large. Indeed
\begin{equation}\label{eq:residual}
           \|B\|_\infty\ll M_0\sqrt{YH_0},\qquad
                 \int |B|^2\ll M_0^2 H_0 .
\end{equation}
The required inequalities follow from
$\xi/2<u c$ and $\xi+4\omega c<v$.
First take $c$ small and then $\xi$.
This will allow us to smooth lists with jumps,
keeping the errors in a separate band.

%% file: curve.tex
\section{Interpolation at the surviving frequencies}\label{sec:curve}

For the quadratic grid we can improve on the width
requirement in \eqref{eq:sepinterval} when the data
have controlled variation. We use $J+1$ individual
frequencies from \eqref{eq:window}. The idea is to
write a function in terms of $\ell(t)$ from
\eqref{eq:ell}. Its factors $\e^{-2\pi\ii m\ell(t)}$
will have value one at each grid point, and their
Fourier transforms concentrate near $m d_0 q$.

\subsection{The frequencies and the smoothing}

Assume \eqref{eq:theta} and take the $J+1$ largest
values in \eqref{eq:resfreq}, with corresponding
indices $m$ forming a set $\mathcal S$.
Denote the smallest and largest of the $m d_0$
selected by $r_-$ and $r_+$. Each selected frequency
after division by $q$ is $1+\kappa+O_{s,J}(d_0)$,
by \eqref{eq:E} and the slopes $u,-\omega$.
Consequently for large enough $A$ we have
\begin{align}
    \gamma_0&<r_-,\qquad r_++\beta<3,             \label{eq:cover}\\
    \vartheta+(v+\kappa)/2&<u r_-,\qquad
             v+2\vartheta+2\omega r_+<1.           \label{eq:margin}
\end{align}
Only \eqref{eq:cover} requires $A$ large here.
Equation~\eqref{eq:margin} is just membership in
\eqref{eq:window}. In particular the choice of the
lower bound on $A$ does not depend on how small
the two margins are.

Write $M_0=n^\vartheta$, $H_0=n^\xi$ as in
\eqref{eq:residual} with $0<\xi<v$.
Extend each list $a_{lj}$ to a step function of $t$,
constant on the cells around $t_l$ obtained by
bisecting consecutive gaps, with the end cells
terminated at $0,Y$. Extend by zero elsewhere.
Its total variation is $O(M_0)$, including the end
jumps. Convolve with a fixed smooth function of
integral one supported in $[-1,1]$ dilated to
$[-H_0,H_0]$ and divided by $H_0$. The resulting
$h_j(t)$ are supported in the interior of the image
of $[-1,3]$ under \eqref{eq:tgrid}, since the
latter contains $[-Y/3,4Y/3]$ for large $n$.
For every fixed $k\ge0$ we have
\begin{equation}\label{eq:slow}
        \|h_j^{(k)}\|_\infty+\|h_j^{(k+1)}\|_1
                                 \ll_k M_0 H_0^{-k}.
\end{equation}
Use the $L^1$ norm of the $k$-th derivative of the
convolution kernel, and that the derivative of the
step function is a measure of total variation $O(M_0)$.

For the list of errors $a_{lj}-h_j(t_l)$ the
maximum is $O(M_0)$ and the sum of moduli
$O(q H_0 M_0)$, since a jump affects at most
$O(qH_0)$ points. Its Euclidean norm is thus
$O(M_0\sqrt{qH_0})$. As $\vartheta<u-v/2$, this
list is covered by \eqref{eq:residual}.

\subsection{Solving for the derivatives}

To realize $h_j(t_l)$ use
\begin{equation}\label{eq:osc}
                V(t)=\sum_{m\in\mathcal S}
                              C_m(t)\e^{-2\pi\ii m\ell(t)}.
\end{equation}
With $D=(\ii q)^{-1}\partial_t$ we require
$D^j V(t_l)=h_j(t_l)$.
It suffices to solve on the whole interval
\begin{equation}\label{eq:primal}
                \sum_{m\in\mathcal S}(D-m a(t))^j C_m(t)
                                       =h_j(t),\qquad 0\le j\le J .
\end{equation}
The equations now run in the opposite order from
\eqref{eq:dualsys}. Expand the operator of order
$j$ as a polynomial in $m$. The equation for $j$
involves $\sum_m m^j C_m$ with coefficient $(-a(t))^j$
and differential operators applied to the moments
$\sum_m m^i C_m$ with $i<j$. Starting with the sum of
the $C_m$, determine all these moments in succession
and then invert the constant Vandermonde matrix of
the $m\in\mathcal S$. These operations preserve the
bounds \eqref{eq:slow} and the support restriction.
Indeed applying $D$ costs at most $O(1/(qH_0))$,
and multiplication by $a$ or $1/a$ costs a bounded
factor by their derivative bounds on the scale $Y$.
For the $L^1$ bound with all derivatives on such a
factor one uses also that the support has length
$O(Y)$ and $H_0\le Y$.

\subsection{Fourier synthesis}

We use the convention that a density $B(x)$ produces
the function $\int B(x)\e^{-\ii tx}\dd x$. The
density of the $m$-th term in \eqref{eq:osc} is
\begin{equation}\label{eq:wave}
         B_m(x)=\frac{1}{2\pi}\int C_m(t)
                             \e^{\ii t x-2\pi\ii m\ell(t)}\dd t .
\end{equation}
By Fourier inversion and \eqref{eq:primal}, the sum
of these densities gives the required list under
\eqref{eq:interp}. By the second derivative bound
following \eqref{eq:scaledell} and by Plancherel,
\begin{equation}\label{eq:wavebounds}
             \|B_m\|_\infty\ll M_0\sqrt{Y/\Delta},\qquad
                      \int |B_m|^2\ll M_0^2Y.
\end{equation}
For the first bound, if $\chi>0$ discard the region
where the phase derivative is at most
$\sqrt{\Delta/Y}$ in modulus. Its length is
$O(\sqrt{Y/\Delta})$ since $m>0$. On the remainder
integrate by parts as in \eqref{eq:decay}, using
$\|C_m\|_\infty+\|C_m'\|_1\ll M_0$. When $\chi=0$
the trivial bound has the required size.

We can cut off \eqref{eq:wave} smoothly at
$|x-m d_0 q|\le 2C_3$ as for \eqref{eq:Sm},
increasing $C_3$ if needed. In fact, by
\eqref{eq:scaledell},
$2\pi m\ell'(t)=m d_0 q+O(\Delta)$.
For $|x-m d_0 q|\ge C_3$, integration by parts $k$
times gives
\begin{equation}\label{eq:rapid}
                  |B_m(x)|\ll_k M_0Y(H_0|x-m d_0 q|)^{-k}.
\end{equation}
Each derivative of the reciprocal phase derivative
of order $j$ costs $O_j(Y^{-j}/|x-m d_0 q|)$,
and we have \eqref{eq:slow}. Since $H_0$ grows as
a positive power of $n$, the cutoff changes the
list by $O_B(n^{-B})$ for any fixed $B$, even with
the monomials in \eqref{eq:interp}.
We shall understand $B_m$ to include this cutoff
when using it with exponential weights.

Equations~\eqref{eq:wavebounds} and \eqref{eq:margin}
give \eqref{eq:cost} on adding the $J+1$ densities.
This realizes the target. There is still the issue
of paying for the list contributed by $P_0$.

%% file: progression.tex
\section{Cancelling the small primes}\label{sec:progression}

To finish the proof of Theorem~\ref{thm:main}
we must account for $P_0$. In particular we cannot
simply absorb the first few primes in an error
tending to zero. We use one function whose value
is one and whose first $J$ derivatives vanish at
every grid point. Multiplying by that function moves
all the frequencies of $P_0$ into the region of
interpolation.

In \eqref{eq:primal} take $h_0$ to be a smooth
cutoff in $t/Y$, equal to one on $[0,Y]$ in the
$t$ variable and zero outside $[-Y/4,5Y/4]$.
Take all other $h_j=0$. Denote by $B_*$ the resulting
sum of densities after the cutoff in frequency.
Use $M_0=1$ in \eqref{eq:wavebounds}.
Take the following correction density,
\begin{equation}\label{eq:removeP}
      B_{\rm corr}(x)=
         -\alpha \sum_{p^m\le X_0}
             \frac{u_p^m k_{M_p}(m)}{m p^{ms}}
                                   B_*(x-m\log p).
\end{equation}
Before truncation in frequency the corresponding
function of $t$ is $-P_0(s+\ii t)V(t)$ with $V$
from \eqref{eq:osc}. By the product rule, its
normalized derivatives $D^j$ at $t_l$ are the negatives
of those of $P_0(s+\ii t)$. Truncation makes an
error $O_B(n^{-B})$ for any fixed $B$, since the
list from $P_0$ is polynomially bounded. The support
of \eqref{eq:removeP} lies between $r_-q-O(1)$ and
$(r_++\beta)q+O(1)$, inside the required range
by \eqref{eq:cover}.

Choose the $u_p$ independently and uniformly on
the circle. For fixed $x$, the terms grouped by
prime are independent, centred and bounded by
$O(p^{-s}\sqrt{Y/\Delta})$. Thus with probability
tending to one
\begin{equation}\label{eq:Bcorr}
                   \|B_{\rm corr}\|_\infty
                                \ll \sqrt{qY/\Delta}.
\end{equation}
Indeed use the chord bound as for \eqref{eq:strongG}
on real and imaginary parts, summing $\sum p^{-2s}$.
The failure probability can be taken $\ll n^{-C}$
at a point, for any fixed $C$, by increasing the
constant. The derivative is polynomially bounded,
since differentiating \eqref{eq:wave} costs an extra
factor $O(Y)$ in its absolute integral and the smooth
cutoff has bounded derivative. Take a mesh of step
$n^{-C'}$ with $C'$ sufficiently large and then
$C>C'+2$.

For the integral in \eqref{eq:cost}, the distinct
$u_p^m$ are orthogonal, even for the same prime.
The change of variables translating $x$ gives
\begin{align}
 \EE\int \e^{2\omega x}|B_{\rm corr}(x)|^2\dd x
     &\ll \sum_{p^m\le X_0}\frac{p^{-2ms+2m\omega}}{m^2}
                         \int \e^{2\omega x}|B_*(x)|^2\dd x\notag\\
     &\ll q Y n^{2\omega r_+}.                         \label{eq:AvgCorr}
\end{align}
Here $2s-2\omega=1$ and even the harmonic sum
over all integers suffices. By Markov we may assume
this bound with a larger constant simultaneously
with \eqref{eq:Bcorr}. Since $\vartheta\ge0$,
\eqref{eq:margin} implies \eqref{eq:cost} for this
last density.

Adding the densities from \eqref{eq:residual},
\eqref{eq:wave} and \eqref{eq:removeP} and applying
Lemma~\ref{lem:quad} gives \eqref{eq:means}, including
any additional perturbation of size $O(n^{-\omega})$
per entry. The bands in \eqref{eq:bands} were chosen
before $A$. The separation needed for the free band,
the conditions on $A$ for \eqref{eq:residual} and
\eqref{eq:cover} are all independent of the margins
in \eqref{eq:theta}. Proposition~\ref{prop:transfer}
now proves Theorem~\ref{thm:main}.

%% file: edge.tex
\section{The two ends of the interval at equality}\label{sec:edge}

We prove Theorem~\ref{thm:end}. First consider the
variation norm, with $E=\Ea(\kappa)>0$.
There are at most $J$ lattice points in the open
interval since they have $\Fr>E$. Hence
\eqref{eq:halfopen} contains at most $J+1$.

\subsection{Using the left endpoint}

If there are $J+1$ points, take these in
Section~\ref{sec:curve}. They all have $\Fr\ge E$
and therefore lie within $O_{s,J}(d_0)$ of
$1+\kappa$ by \eqref{eq:E}. In particular
\eqref{eq:cover} holds as before. Now
\[
             r_-=\mathcal L_E,\qquad r_+<\mathcal R_E .
\]
Use $M_0=c_* n^E/q$ in the construction of
\eqref{eq:wave}. For the resulting main density $B$
we have from \eqref{eq:wavebounds}
\begin{align}
     q\|\e^{-u x} B\|_\infty &\ll c_*,\qquad
     q\int \e^{2\omega x}|B(x)|^2\dd x
                       \ll c_*^2 n^{v+2E+2\omega r_+}/q .
                                                      \label{eq:edgecost}
\end{align}
The exponent of $n$ on the right is strictly less
than one. The residual list is covered by
\eqref{eq:residual}, valid up to $\vartheta=u-v/2$.
For the correction of the small primes in
\eqref{eq:removeP} we have
$u r_--(v+\kappa)/2=E>0$, so both conditions in
\eqref{eq:cost} hold for it. Apply Lemma~\ref{lem:quad}
to the total density using \eqref{eq:edgecost}
directly in \eqref{eq:peak} and \eqref{eq:integral}.
The bound $|b_p|\le1/2$ follows for small enough
fixed $c_*$. This suffices for
Proposition~\ref{prop:transfer} and proves attainment.

\subsection{Removing the interior points}

For the converse fix any $0<\delta<1$. We use the
polynomial approximation \eqref{eq:remainder} in
both settings. In the test of Section~\ref{sec:ceiling}
we may cancel any set of at most $J$ among the bounded
positive frequencies, using the polynomial
\eqref{eq:kill} for this set and only as many
derivatives as points being cancelled. In particular
$W_0=W+o(1)$ with $\int W=1$.

For every remaining $r_m\ge\mathcal R_E$ the
$2k$-norm in normalized time with
$k=\lfloor n^{1-\delta/2}\rfloor$ is, by
\eqref{eq:timehigh} and \eqref{eq:Ltwo},
\begin{equation}\label{eq:edgemoment}
                \ll n^{(1-v)/2-\omega r_m-\delta/4}/\sqrt q
                     \le n^{E-\delta/4}/\sqrt q .
\end{equation}
Here $r_m\ge\mathcal R_E\ge\mathcal L_E>v$
by \eqref{eq:E} and \eqref{eq:window}.
Twice a bound on the norm suffices pointwise
outside a proportion at most $2^{-2k}$.
All these exceptions together with
\eqref{eq:remainder} have proportion at most
$\exp(-n^{1-\delta})$ for large $n$.
The terms strictly below $\mathcal L_E$ contribute
$O(n^{E-c})$ for some $c>0$ by \eqref{eq:rough}
and the fixed strict gaps. Higher powers cost $O(1)$.

If there are $J+1$ points in \eqref{eq:halfopen},
cancel the $J$ interior points. The remaining one
at $\mathcal L_E$ contributes $O(n^E/q)$ by
\eqref{eq:Lone}, with a constant independent of
$\delta$. Thus for large enough fixed $C_*$
the test cannot have size $(C_*+o(1)) n^E/q$
outside the stated exception. If there are at most
$J$ points, cancel them all. Now the test has size
$O(n^{E-c_\delta})$ for some $c_\delta>0$, excluding
size $(1+o(1))M_n$ for any $M_n=n^{E+o(1)}$.
These are the test sizes required by
\eqref{eq:edgearray} with $h_n=0$ and the errors
in Definition~\ref{def:achieve}. Since we can choose
$\delta$ smaller than any proposed saving in
\eqref{eq:mass}, neither list is attained.
If in the first case $\mathcal R_E$ is off the
lattice, \eqref{eq:randomblock} gives a fixed
power saving for the terms above it, even uniformly
in $|U|\le\e^n$. Then the impossibility at $C_* n^E/q$
holds for every such translation in the random model.

\subsection{Shifting the witness on a progression}

For arbitrary lists on separated grids take
$E=\Es>0$ and $\kappa=v$, $\chi=0$. The length
between the two endpoints at $E$ is $(J+1)d_0$
as in \eqref{eq:width}. At a fixed shift placing
both endpoints on the lattice the left one is
available. Instead take $0\le h_n<d_0$ given by
\begin{equation}\label{eq:edgeperturb}
       \sigma_n=\left(\frac{1+\max(0,\log(n^E/M_n))}{q}\right)^{1/2},
            \qquad h_n\equiv\mathcal L_E-\sigma_n
                          \pmod{d_0}.
\end{equation}
We have $\sigma_n=o(1)$ and $h_n$ stays bounded
away from zero for large $n$, even when
$\mathcal L_E$ is on the original lattice, in which
case $h_n=d_0-\sigma_n$.

In the test with shift $h_n$ cancel the $J$ points
strictly between $\mathcal L_E-\sigma_n$ and
$\mathcal R_E-\sigma_n$ on the shifted lattice.
All estimates used above are uniform for these
shifts. Indeed the cancelled frequencies are bounded
away from zero in \eqref{eq:kill}, and the estimates
for $Yw_j$ in the proof of Lemma~\ref{lem:kill}
use only bounded coefficients and derivatives.
The progression estimate \eqref{eq:decay} holds
at every frequency. The term with $m=-1$ when
$h_n$ approaches $d_0$ has centre $-\sigma_n q$,
so is negligible on positive logarithms by
\eqref{eq:nonstat}, as $\sigma_n q\ge\sqrt q$.
All other negative centres are farther away.
Higher powers are bounded as before.

The total on the left up to and including
$\mathcal L_E-\sigma_n$ is
\[
           \ll n^E\exp(-u q\sigma_n)/q+O(1)=o(M_n)
\]
by \eqref{eq:weightstwo} near the endpoint and
\eqref{eq:rough} with a fixed gap lower down.
Here $\mathcal L_E>v$ and
$q\sigma_n$ tends to infinity faster than
$\max(0,\log(n^E/M_n))$ when the latter grows.
On the right from $\mathcal R_E-\sigma_n$ use
\eqref{eq:edgemoment} with exponent
$E+\omega\sigma_n-\delta/4$. This too gives
$o(M_n)$ with the previous exception. The test
would have to equal $(1+o(1))M_n$ by cancellation of
the modulation in \eqref{eq:edgearray}. Choosing
$\delta$ as above proves the last assertion of
Theorem~\ref{thm:end}.

%% file: disks.tex
\section{From derivatives to disks}\label{sec:disks}

We prove Theorem~\ref{thm:profiles}. Fix $C_1$ as in
\eqref{eq:truncchoose} and take a fixed integer $J\ge k$
so large that $(J+1)a>C_1+b+2$. For every $l$ and
$0\le j\le J$ prescribe
\begin{equation}\label{eq:listprofiles}
        a_{lj}=q^{-j}\left(\xi\,\one_{j=0}
                          +n^{ja-b} F_l^{(j)}(0)\right).
\end{equation}
For the polynomial terms with $ja\le b-\omega$ the
size is $O(n^{-\omega})$ and their variation does not
matter. Each remaining list has variation norm
$O(n^\vartheta)$ with $\vartheta=\max(\iota,ka-b)$,
or just that supremum bound in the separated case.
The constant $\xi$ satisfies the same bounds.
In the variation case the hypotheses give
$0\le\vartheta<E(\kappa)$. Thus
$\vartheta<\Ea(\kappa)$ for all sufficiently large
$A$ by \eqref{eq:E}, now that $J$ is fixed.
For the assertion on arbitrary separated grids,
$\vartheta<u-sv$ gives $\vartheta<\Es$ in the same way.

Use the proof of Theorem~\ref{thm:main} or
Theorem~\ref{prop:separated}, retaining
\eqref{eq:remainder} from Proposition~\ref{prop:transfer}.
On each successful centre the Taylor polynomial
of degree $J$ in the displacement $hz$ differs
from $\xi+n^{-b}F_l(z)$ by $O(n^{-b-c}q^J)$
uniformly for $|z|\le C_0$, by \eqref{eq:attained}
and \eqref{eq:listprofiles}. On the circle about
$w_l$ of radius $1/q$, \eqref{eq:short} and
\eqref{eq:remainder} give $|f|\ll n^{C_1}$ by
the absolute sum. Cauchy's inequalities bound the
Taylor remainder by
\[
                       O\big(n^{C_1}(C_0 q h)^{J+1}\big)
                                               =o(n^{-b}).
\]
This proves \eqref{eq:profile} with an error decaying
as a fixed power of $n$. Finally the functions $F_l$
are uniformly bounded on the disk. Expanding
$\exp(f-\xi)$ there adds an error $O(n^{-b})$
after scaling, proving the last assertion as well.

%% file: route.tex
\section{The terms that a common value must cancel}\label{sec:route}

We return to the two costs in Section~\ref{sec:frequency}.
In the lower bounds for the costs we will test the
prescription by a linear combination of modulated
averages. Its squared norm can be calculated to
leading order. To bound the costs from above we
will construct a density whose weighted squared
norm realizes the same leading order. We work in
units of $f/\alpha$ for the tests, so the target
is $a_n$ of \eqref{eq:cn}.

\subsection{The surviving primes}

Throughout the proof take $C_1$ in \eqref{eq:short}
large enough for $B>b+2$ in \eqref{eq:remainder}
and $C_1>r+3$. All our costs are $n^{\rho+o(1)}$
with $\rho<1$. Thus, in estimating proportions, the
exception in \eqref{eq:remainder} can be included
in the error even on this scale.

Fix a smooth real $W\ge0$ of compact support in
$(0,1)$, with $w_1=\int W>0$. Use $S,S_m$ of
\eqref{eq:S}--\eqref{eq:Sm}. For a shift $y$
consider the average
\begin{align}
  T_y&=\frac1N\sum_l W(l/N)\e^{\ii t_l y}
                      P(s+\ii t_l;z(U))/\alpha             \notag\\
     &=\sum_{p^j\le n^{C_1}}\frac{z_p^j}{j p^{js}}\,
                                     S(j\log p-y).    \label{eq:Ty}
\end{align}
Write $r_m=m d_0$ here. With $\psi$ as in
Section~\ref{sec:resonance}, put
\begin{align}
     H_{m,y}(x)&=\psi(x-r_m q-y) S_m(x-y),               \label{eq:Hmy}\\
     T_y^+&=\sum_{r\le r_m\le C_1+1}
              \sum_{p\le n^{C_1}} z_p p^{-s}H_{m,y}(\log p).
                                                            \label{eq:Tplus}
\end{align}
Only terms of order one from the first usable
frequency $r$ onwards appear in $T_y^+$. The cutoff
constants can be increased at will.

On the event in \eqref{eq:Pre} or \eqref{eq:Pco},
outside the exception above,
\begin{equation}\label{eq:unmod}
                        \Re T_0^+=w_1 a_n+o(a_n).
\end{equation}
Indeed $S(0)=w_1+O_j(N^{-j})$ for every $j\ge2$
by Poisson summation, and the prescription gives
the claim for $T_0$. Higher powers contribute $o(1)$
by absolute convergence and \eqref{eq:lowx}. For a
linear term use \eqref{eq:lowx} up to $c_1 q$ and
then the truncation to the resonances. Each
$0<r_m<\La$ costs $o(n^\vartheta)$ in absolute
value by \eqref{eq:rough}. When $r_m=\La$, use
$\La>v$ and \eqref{eq:Lone} for a bound
$O(n^\vartheta/q)$. This includes the case of
exact alignment with the left endpoint of
\eqref{eq:window}.

\subsection{Modulated tests at small primes}

We need further tests only for $\vartheta=0$.
For a sufficiently small fixed $\delta>0$ take
\begin{equation}\label{eq:Dsmall}
           D=\begin{cases}
               n^\delta,&\Lz\notin d_0\Z,\\
               q^\delta,&\Lz\in d_0\Z .
              \end{cases}
\end{equation}
For a prime power $h=p^j\le D$ write
$y_h=\log h$, $c_h=z_p^j/(j h^s)$. We claim that
uniformly for these $h$,
\begin{equation}\label{eq:remove}
       T_{y_h}=T_{y_h}^++ w_1c_h+o(h^{-s}),\qquad
       T_{-y_h}=T_{-y_h}^++o(h^{-s}).
\end{equation}

To prove this, take $0<c_1<d_0/4$ sufficiently
small for \eqref{eq:lowx} and
$\delta<\min(1,c_1/4,v/2)$. For $y=\pm y_h$
the argument $x=\log(p'^k)-y$ of $S$ has modulus
$\gg 1/D$ unless $y=y_h$ and $p'^k=h$.
The latter term gives the displayed main term.
For the rest with $|x|<c_1 q$ use \eqref{eq:lowx}
to arbitrary order. Else $x\ge c_1 q$, and
$p'^k\ge n^{c_1/2}$. Thus the powers with $k\ge2$
cost $O(q n^{-\omega c_1/2})$ by \eqref{eq:powers}
at $s$, which is $o(D^{-s})$ if $s\delta<\omega c_1/2$.

For linear terms again keep the resonances. If
$0<r_m<\Lz$, put $P=\exp(r_m q+y)$. After
multiplication by $h^s$, the absolute bound
\eqref{eq:rough} is at most a constant times
\[
             D^{2s} n^{-s r_m}
                   +D n^{u r_m-(v+\kappa)/2}=o(1)
\]
for $\delta$ small in terms of the finitely many
strict gaps. If $r_m=\Lz$ then $D=q^\delta$ and
$P\ge Y^{1+\epsilon_0}$ for some fixed $\epsilon_0>0$.
Now \eqref{eq:weightstwo} bounds the corresponding
quantity by $O(D/q)=o(1)$. These estimates prove
\eqref{eq:remove}.

Decrease $\delta$ further so that $\delta s<b$.
For the complex prescription, \eqref{eq:lowx}
makes $a_n S(-y_h)$ negligible, so on the event
of \eqref{eq:Pco}, outside our exception,
\begin{equation}\label{eq:complexmod}
                     T_{y_h}^+=-w_1 c_h+o(h^{-s}).
\end{equation}
For the real prescription the average of twice
the real part with modulation $\e^{\ii t_l y_h}$
is $T_{y_h}+\overline{T_{-y_h}}$. Thus on the
event of \eqref{eq:Pre}, with the same exception,
\begin{equation}\label{eq:realmod}
            T_{y_h}^++\overline{T_{-y_h}^+}
                                  =-w_1 c_h+o(h^{-s}).
\end{equation}
The two summands on the left need not be small
separately. This freedom will determine the
denominator in \eqref{eq:Rs}.

%% file: localization.tex
\section{A local Plancherel calculation}\label{sec:local}

We need two norms, one for a modulated test and
one for a density producing the common value one.
The same calculation will give both, with
reciprocal weights. We keep the notation $r_m=m d_0$,
for a bounded set of positive $m$.

\subsection{A weight in the frequency variable}

Write $\phi(t)=2\pi m\ell(t)$, with $t=t(z)$ as in
\eqref{eq:tgrid}. On $-1\le z\le3$ we have
\begin{equation}\label{eq:slope}
       \phi'(t)=r_m q-r_m\chi z(t)/A^2+O(1/q),\qquad
                             |\phi''(t)|\ll 1/Y .
\end{equation}
Indeed $\phi'=2\pi m N/t'(z)$ and
$2\chi N/(AYq^2)=\chi/(A^2q)+O(1/(Yq^2))$.
The difference $\phi'-r_m q$ has bounded derivatives
of each fixed order in $t/Y$ by \eqref{eq:scaledell}.
We can extend it to the line by a smooth cutoff in
$t/Y$ outside any smaller closed interval, preserving
these bounds, and integrate to extend $\phi$.

Suppose $G$ is smooth, supported in the interior
of this range, with $|G^{(j)}|\ll_j M Y^{-j}$,
and put
\[
         F_y(x)=\int G(t)\e^{\ii\phi(t)+\ii y t-\ii x t}\dd t .
\]
Let $B$ be smooth with support in an interval of
bounded length and with uniformly bounded derivatives
including order zero. For real $y,y'$ we have
\begin{equation}\label{eq:PL}
 \begin{split}
    \int B(x) F_y(x)\overline{F_{y'}(x)}\dd x
       &=2\pi\int |G(t)|^2\e^{\ii(y-y')t}
                           B(\phi'(t)+y)\dd t+O(M^2).
 \end{split}
\end{equation}
The main term is
$O_k(M^2 Y(1+Y|y-y'|)^{-k})$ for each fixed $k$.

For the identity, use $t+h$ in the first integral
and $t$ in its conjugate partner. The integral in
$x$ is $\widehat B(h)=\int B(x)\e^{-\ii h x}\dd x$.
Replace
\[
     G(t+h)\e^{\ii(\phi(t+h)-\phi(t))}
          =G(t)\e^{\ii h\phi'(t)}+O(M(|h|+h^2)/Y).
\]
The integral of $(|h|+h^2)|\widehat B(h)|$ is
bounded by integration by parts, uniformly also in
translations of the support. Since $\int |G|\ll M Y$,
Fourier inversion gives \eqref{eq:PL} with the stated
error. The main term bound follows by integrating by
parts in $t/Y$ against the remaining linear phase.

\subsection{The test and the interpolating density}

Write
\[
               w_m(z)=\exp(-2\omega r_m\chi_\infty z/A^2),
\]
so $w_m=w$ from \eqref{eq:Dn} when $r_m=r$.
With $G(t)=W(z(t))z'(t)$ we have $M=1/Y$ in
the preceding calculation and $F_y(x)=S_m(x-y)$.
Take $\delta<\min(v,r/4,d_0/4)$ and $|y|\le\delta q$,
$r_m\ge r$. Applying \eqref{eq:PL} with the cutoff in
\eqref{eq:Hmy} gives
\begin{equation}\label{eq:PLtest}
 \int \frac{q}{x}\e^{-2\omega x}|H_{m,y}(x)|^2\dd x
   =(1+o(1))\frac{4\pi n^{-2\omega r_m}}{Y}
             \frac{\e^{-2\omega y}}{r_m+y/q}
                         \int_0^1 W(z)^2/w_m(z)\dd z .
\end{equation}
Indeed factor out $n^{-2\omega r_m}\e^{-2\omega y}$.
The remaining weight times $\psi^2$ satisfies the
conditions on $B$, with $q/x=(r_m+y/q)^{-1}+O(1/q)$
on its support. Choose $C_3$ large enough that
$\psi=1$ at all stationary frequencies. Then
\eqref{eq:slope} gives $1/w_m$ in the limit and
$z'(t)=(2+o(1))/Y$ supplies the factor two.
The same formula holds without $q/x$ on the left
and without $1/(r_m+y/q)$ on the right.

For the interpolation, fix $0<\epsilon<1/2$ and
a real smooth function $C$ between zero and one,
equal to one on $[0,1]$ and supported on
$[-\epsilon,1+\epsilon]$. Use
\begin{equation}\label{eq:Ur}
       \mathcal U_{r_m}(x)=\frac{\psi(x-r_m q)}{2\pi}
                   \int C(z(t))\e^{\ii t x-\ii\phi(t)}\dd t .
\end{equation}
The calculation with $G(t)=C(z(t))$, $M=1$ and
the opposite sign of the exponent in the weight
gives
\begin{equation}\label{eq:PLcost}
        \int \e^{2\omega x}|\mathcal U_{r_m}(x)|^2\dd x
               =(1+o(1))\frac{Y n^{2\omega r_m}}{4\pi}
                                           \int C(z)^2 w_m(z)\dd z .
\end{equation}
Here $t'(z)=(1+o(1))Y/2$, and the Fourier factors
give $2\pi/(2\pi)^2$. For $\mathcal U_{r_m}(x-y)$
the integral acquires the factor $\e^{2\omega y}$
exactly. Inserting also the factor $x$ multiplies
this last answer by $r_m q+y+O(1)$, by support.
These computations only use exponential weights
on the truncated functions.

%% file: trace.tex
\section{Sampling the test at primes}\label{sec:trace}

The number of tests used together will grow with $n$.
An asymptotic for each pair of shifts separately
could leave an error larger than the diagonal. We
pass to primes only after forming the square of
the whole sum.

\begin{lem}\label{lem:trace}
Use $r_m\ge r$ as in \eqref{eq:Tplus} and the shifts
$y=0,\pm\log h$ with integers $2\le h\le n^\delta$,
for $\delta$ sufficiently small. Write
\[
      H_m=\sum_y b_y H_{m,y},\qquad
                 Z^2=\sum_y |b_y|^2\e^{-2\omega y}.
\]
For arbitrary complex coefficients, uniformly,
\begin{equation}\label{eq:sampleT}
        \sum_p p^{-2s}|H_m(\log p)|^2
                    \ll \frac{n^{-2\omega r_m}}{qY} Z^2 .
\end{equation}
If $v<(13/30)r$, one can take $\delta$ small enough
to have also
\begin{align}
      \sum_p p^{-2s}|H_m(\log p)|^2
           &=(1+o(1))\frac{4\pi n^{-2\omega r_m}}{qY}
               \int_0^1\frac{W(z)^2}{w_m(z)}\dd z
                  \sum_y |b_y|^2\frac{\e^{-2\omega y}}{r_m+y/q}.
                                                      \label{eq:sharpT}
\end{align}
\end{lem}

\begin{proof}
For $y\ne y'$ with intersecting supports,
$|y-y'|\gg n^{-\delta}$ and $|y-y'|\ll1$.
Apply \eqref{eq:PL} with both cutoffs in the
weight, as in \eqref{eq:PLtest}. The term involving
$H_{m,y}\overline{H_{m,y'}}$ in the integral,
before multiplication by $b_y\bar b_{y'}$, is
\[
              O(n^{-2\omega r_m}\e^{-\omega(y+y')}Y^{-2}).
\]
Indeed $Y|y-y'|\gg n^{v-\delta}$, so we may take
$k$ large in the main term bound of \eqref{eq:PL}.
The estimate holds also with $q/x$ removed.
By Cauchy--Schwarz the off-diagonal costs
$O(n^\delta/Y)$ times the diagonal, uniformly.
Consequently, with integrals over the positive
frequencies, we have
\begin{align}
     \int \frac{\e^{-2\omega x}}x |H_m(x)|^2\dd x
          &=(1+o(1))\frac{4\pi n^{-2\omega r_m}}{qY}
                   \int_0^1 W^2/w_m
                     \sum_y |b_y|^2\frac{\e^{-2\omega y}}{r_m+y/q},
                                                     \label{eq:ctsT}\\
     \int \e^{-2\omega x}|H'_m(x)|^2\dd x
          &\ll n^{-2\omega r_m}n^\delta Y Z^2 .     \label{eq:derT}
\end{align}
For the derivative use Cauchy--Schwarz over the
shifts and Plancherel on each transform. The
factor $t$ from differentiation costs $O(Y)$
in the norm, and the derivative of the cutoff
costs $O(1)$.

Since $r>\La>v$, we may choose $c_*$ and $\delta>0$
with
\[
             v+2\delta<c_*<r-2\delta .
\]
For \eqref{eq:sharpT} take
$c_*<(13/30)(r-2\delta)$ as well. In
$[(r-2\delta)q,(C_1+2)q]$ take a partition into
cells $I$ of equal length $\ell_*\asymp n^{-c_*}$.
These cells cover the support. With
$F(x)=\e^{-2\omega x}|H_m(x)|^2/x$, we have
\begin{equation}\label{eq:oscT}
      \sum_I \ell_* \osc_I F
            \le \ell_*\int |F'|
            \ll n^{-c_*+\delta/2}\frac{n^{-2\omega r_m}}q Z^2
              =o\left(\frac{n^{-2\omega r_m}}{qY}Z^2\right).
\end{equation}
Use \eqref{eq:ctsT}, \eqref{eq:derT} and
Cauchy--Schwarz, with $x\asymp q$. The oscillation
here is the difference between supremum and infimum.

By Brun--Titchmarsh the sum of $(\log p)/p$ on
a cell in $\log p$ is $O(\ell_*)$, since at $X$
the length $X\ell_*$ exceeds a fixed power of $X$.
For \eqref{eq:sharpT} the sum is $(1+o(1))\ell_*$
uniformly by \eqref{eq:pnt}. Multiplying by $F(\log p)$
gives the summand in the lemma exactly. Use the cell
suprema for the upper bound, and also the infima
in the asymptotic. The difference is controlled
by \eqref{eq:oscT}. This proves both conclusions.
\end{proof}

%% file: dual.tex
\section{Lower bounds for both costs}\label{sec:dual}

We now combine the projections into a single sum over
primes. Its coefficients will use the small prime
phases themselves. We will freeze just those parameters
on a finite net before taking moments in $U$.

\subsection{Three choices of a linear combination}

In all cases write $T=\sum_y b_y T_y^+$, and let
$S_n$ be as specified below. On success outside the
exception of \eqref{eq:remainder} we shall have
\begin{equation}\label{eq:targetS}
                        \Re T=(w_1+o(1))S_n.
\end{equation}

If $\vartheta>0$, take $T=a_n T_0^+$ and
$S_n=a_n^2$ in both problems. This uses just
\eqref{eq:unmod}. If $\vartheta=0$ in the complex
problem, take $D$ as in \eqref{eq:Dsmall}, with
$\delta$ small enough for Lemma~\ref{lem:trace}, and put
\begin{equation}\label{eq:CT}
         T=a_n T_0^+-\sum_{p\le D}p^{-u}\bar z_p T_{\log p}^+,
                   \qquad S_n=a_n^2+\sum_{p\le D}1/p .
\end{equation}
Now \eqref{eq:targetS} follows from \eqref{eq:unmod}
and \eqref{eq:complexmod}, as $s+u=1$. Also
\begin{equation}\label{eq:recip}
            \sum_{p\le x}1/p=\log\log x+O(1)
                   \qquad(x\ge3),\qquad
               S_n=a_n^2+\Lambda_n+O(1).
\end{equation}
For the lower bound in the first estimate take the
logarithm of the finite Euler product that dominates
$\sum_{j\le x}1/j$. For the upper bound compare with
$\sum_p p^{-1-1/\log x}\le\log\zeta(1+1/\log x)$.
The difference on $p\le x$ is at most
$(\log x)^{-1}\sum_{p\le x}(\log p)/p=O(1)$ by the
prime count $O(t/\log t)$ and partial summation.

If $\vartheta=0$ in the real problem, fix $H_*>1$.
For $h=p^j\le H_*$ use $c_h,y_h$ of
\eqref{eq:remove} and
$\xi_h=(h^{2\omega}+h^{-2\omega})^{-1}$. Put
\begin{align}
      T&=a_n T_0^+-\sum_{p^j\le H_*}\xi_h
                 \left(\bar c_h T_{y_h}^++c_h T_{-y_h}^+\right),
                                                    \label{eq:RT}\\
      S_n&=a_n^2+\sum_{p^j\le H_*}\xi_h |c_h|^2.     \label{eq:RS}
\end{align}
The real part in each pair uses exactly the sum in
\eqref{eq:realmod}. Hence \eqref{eq:targetS} holds
also in this case.

In the coefficients $b_y$ of these tests, replace
each $z_p$ by a nearest point of a fixed net of mesh
$1/q$ on the circle. In \eqref{eq:CT} the change
on success costs $O(S_n/q)$ using
\eqref{eq:complexmod}. In \eqref{eq:RT}, changing
the two conjugate coefficients together costs
$O_{H_*}(1/q)$ in the real part by
\eqref{eq:realmod}. Thus \eqref{eq:targetS} still
holds. The number of choices is at most
$\exp(O_{H_*}((1+n^\delta)\log q))$.
The phases inside the sums $T_y^+$ are unchanged.

\subsection{The norm and the choice of moment}

For each fixed choice write $T=\sum_p d_p p^{-\ii U}$
using \eqref{eq:zp}, and $V^2=\sum_p|d_p|^2$.
For the coefficients of the projections we have
\begin{equation}\label{eq:ZSn}
        \sum_y |b_y|^2\e^{-2\omega y}=S_n,\qquad
        \sum_y |b_y|^2\frac{\e^{-2\omega y}}{r+y/q}
                                     =(1+o(1))S_n/r.
\end{equation}
In \eqref{eq:CT} the first identity uses
$2u+2\omega=1$, and the replacement of $r+y/q$
by $r$ costs $O(q^{-1}\sum_{p\le D}(\log p)/p)=O(1)$,
negligible since $S_n\to\infty$ there.
In \eqref{eq:RT} use
$\xi_h^2(h^{2\omega}+h^{-2\omega})=\xi_h$ and
$H_*$ fixed.

By \eqref{eq:sampleT} in Lemma~\ref{lem:trace},
\begin{equation}\label{eq:varT}
          V^2\ll\frac{S_n}{qY n^{2\omega r}}.
\end{equation}
The supports for distinct $m$ are disjoint since
$2\delta<d_0$. Terms with $r_m>r$ gain at least
$n^{-2\omega d_0}$ in this bound. At $r_m=r$ the
support lies fully below $C_1 q$. When $v<(13/30)r$,
we obtain from \eqref{eq:sharpT} and \eqref{eq:ZSn}
\begin{equation}\label{eq:asvarT}
         V^2=(1+o(1))\frac{4\pi w_2 S_n}{r qY n^{2\omega r}},
                       \qquad w_2=\int_0^1 W^2/w .
\end{equation}

Choose $0<\epsilon<1$. Write $V_0^2$ for the
right side of \eqref{eq:varT} with a sufficiently
large constant, or for the leading expression in
\eqref{eq:asvarT} when applicable. Take
\begin{equation}\label{eq:kopt}
           k=\left\lfloor\frac{((1-\epsilon)w_1 S_n)^2}
                                             {V_0^2}\right\rfloor .
\end{equation}
Thus $k=n^{\rho+o(1)}$ and $k C_1 q=o(n)$.
By Markov, \eqref{eq:timehigh} and Stirling, for
each choice of the net points the proportion on
which $|T|\ge(1-\epsilon)w_1 S_n$ is
\[
          \ll\frac{k! V^{2k}}{((1-\epsilon)w_1 S_n)^{2k}}
                        \le \exp(-k+o(k)).
\]
As $\delta<v<\rho$, taking the union and adding back
the exceptional translations preserve this bound.
This proves the lower bounds for both costs in
Theorem~\ref{thm:cost} without \eqref{eq:weakrange}.

With \eqref{eq:asvarT} the lower bound for either
cost, divided by $qY n^{2\omega r}S_n$, has lower
limit at least
\[
                   (1-\epsilon)^2\frac{r w_1^2}{4\pi w_2}.
\]
Let $\epsilon$ tend to zero. Take $W$ tending to
$w$ on $(0,1)$ by smooth cutoffs so that
$w_1^2/w_2\to I_r$. In \eqref{eq:RS} let $H_*$
tend to infinity last. The omitted tail tends to
zero uniformly relative to $S_n$ since $a_n$ is
bounded below. For $\vartheta>0$ both $R_s$ and
$\Lambda_n$ are $o(a_n^2)$. These are the lower
bounds with the leading constants in
Theorem~\ref{thm:constants}.

%% file: measure.tex
\section{Paying for a prescribed mean}\label{sec:measure}

To prove the other direction, we need a proportion
of the right size, down to a factor $1+o(1)$ in
its negative logarithm for Theorem~\ref{thm:constants}.
We first give a way of preserving the leading
coefficient of the sum of squared biases on passing
from an independent model to translations. The
precision now permits direct control of the
fluctuations about the mean.

\begin{lem}\label{lem:pay}
Fix $\beta,\gamma$ with
\begin{equation}\label{eq:cutpay}
                 b/\omega<\beta<\gamma<\rho .
\end{equation}
Use \eqref{eq:P01} with $X_0=n^\beta$,
$M_p=\lfloor n^\gamma/p\rfloor$ on $p\le X_0$,
and $\Pp=\{p:X_0<p\le n^{C_1}\}$. Suppose for
some $K=n^{\rho+o(1)}$ that
\begin{equation}\label{eq:EK}
             \max_{p\in\Pp}|b_p|=o(1),\qquad
             E=\sum_{p\in\Pp}|b_p|^2=O(K).
\end{equation}
For one of $\mathbb K=\R,\C$ suppose $P_0+P_1$
at the points $s+\ii t_l$ satisfies the corresponding
prescription \eqref{eq:Pre} or \eqref{eq:Pco} with
error $O(n^{-B_1})$, $B_1>b$. Then
\begin{equation}\label{eq:pay}
                           -\log\Ps_{\mathbb K}\le E+o(K)
\end{equation}
in either setting, almost surely in the random one.
\end{lem}

\begin{proof}
Retain the small prime density $W_s$ as in
Section~\ref{sec:transport}, with the new $M_p$.
To describe the larger primes fix an integer $M\ge1$,
independent of $n$. On $\Pp$ take the analytic
polynomial and normalization factors
\begin{equation}\label{eq:Fpay}
      F(z)=\prod_{p\in\Pp}(1+\bar c_p z_p),\qquad
               Z_j=\EE_0|F|^{2j}\quad(1\le j\le M+1),
\end{equation}
again writing $\EE_0$ for uniform averaging on the
torus. Choose $c_p$ so that under $|F|^{2M}/Z_M$
the expectation of $z_p$ is $b_p$. Indeed the
one-variable expectation for parameter $c$ is
$M c+O_M(|c|^3)$ by expansion and is real analytic
in the two real coordinates near zero. Apply the
inverse function theorem, obtaining
$c_p=b_p/M+O_M(|b_p|^3)$. Independence gives
\begin{equation}\label{eq:Zj}
             \log Z_j=\sum_{p\in\Pp}
                      \log(1+j^2 |c_p|^2+O_M(|c_p|^4))
                     =\frac{j^2}{M^2}E+o_M(K)
\end{equation}
by \eqref{eq:EK}.

Under the product density $W_s |F|^{2M}/Z_M$, the
mean of $P$ in \eqref{eq:short} differs from $P_0+P_1$
by $O(q n^{-\beta\omega})$ on the grid. This
bounds all higher powers with $p^j>X_0$ by
\eqref{eq:powers}, whether or not their means
vanish. Each real coordinate at a fixed point
has prime contributions bounded in modulus and in
Lipschitz constant by $O(p^{-s})$. Thus
\eqref{eq:gen} gives for its centred exponential
moment at real $t$ the bound $\exp(Ct^2 V_1^2)$ with
\begin{equation}\label{eq:fluct}
           V_1^2=n^{-\gamma}\sum_{p\le X_0}p^{1-2s}
                            +\sum_{p>X_0}p^{-2s}
                           \ll n^{-2\beta\omega}.
\end{equation}
The first term is $O(n^{-\gamma+2u\beta})$.
Choose $b<b'<\min(B_1,\beta\omega)$. By integrating
the resulting Gaussian tail and including the mean
error, every prescribed real coordinate has error
with $2k$-th moment $O_k(n^{-2kb'})$ for fixed $k$.
This uses only the real coordinate in the case
$\mathbb K=\R$.

Let $F_*$ be the truncation of $F$ at total degree
$D_*=\lceil C_M K\rceil$ for a sufficiently large
fixed $C_M$. We claim
\begin{equation}\label{eq:Fstar}
       \EE_0\big||F|^{2M}-|F_*|^{2M}\big|\le \e^{-K},
              \qquad \EE_0|F_*|^{2M+2}\le Z_{M+1}.
\end{equation}
Rotate each variable so that all coefficients
are nonnegative. In degree at most $D_*$ the
coefficients of $F_*^M$ agree with those of $F^M$,
and above it they are bounded by them. Thus by
Parseval
\[
     \EE_0 |F^M-F_*^M|^2
         \le \e^{-D_*}\EE_0|F(\e^{1/2}z)|^{2M}
         \le \exp(-D_*+O_M(K)).
\]
The last estimate uses the product as in
\eqref{eq:Zj}. By the same coefficient comparison
$\EE_0|F_*|^{2j}\le Z_j$ for $j=M,M+1$.
Cauchy--Schwarz on the difference of squared moduli
proves \eqref{eq:Fstar}.

Use the density
\[
                           W_* = W_s |F_*|^{2M}/Z_M .
\]
Since $Z_M\ge1$, $\EE_0 W_s=1$ and all fixed powers
of errors are polynomially bounded on the torus,
\eqref{eq:Fstar} preserves the coordinate moment
bounds and gives $\EE_0 W_*=1+o(1)$. For $W_*$,
its products with these error powers, and
$|F_*|^{2M+2}$, both costs of \eqref{eq:character}
are
\[
                 O_{M,k}(n^\gamma q^2+Kq)=n^{\rho+o(1)}.
\]
Indeed use Section~\ref{sec:transport} with
$\sum_{p\le X_0} M_p\log p\ll n^\gamma q^2$,
and at most $(1+n^{C_1})^{D_*}$ monomials of
coefficient modulus at most one in $F_*$. Thus
\eqref{eq:averages} applies.

Take $2k(b'-b)>v$. By Markov and a union bound,
the $W_*$-mass in normalized time where any
prescribed coordinate of $P$ has error exceeding
$n^{-b}/4$ is $O_k(N n^{-2k(b'-b)})=o(1)$.
The exception in \eqref{eq:remainder} also has
mass $o(1)$, since $\|W_*\|_\infty\le\exp(o(n))$
by the same cost bound. Thus the event for
$\Ps_{\mathbb K}$ has $W_*$-mass $1+o(1)$.

To estimate its unweighted proportion, note that
$\|W_s\|_\infty\le\exp(O(n^\beta q))=\exp(o(K))$.
Only the polynomial $|F_*|^{2M+2}$ needs to be
averaged in the next step. By \eqref{eq:Fstar},
\[
          \av{W_*^{1+1/M}}\le \exp(o_M(K))
                                 Z_{M+1} Z_M^{-1-1/M}.
\]
H\"older's inequality on the event and \eqref{eq:Zj}
now give
\begin{align*}
            -\log\Ps_{\mathbb K}
              &\le M\log Z_{M+1}-(M+1)\log Z_M+o_M(K)\\
              &=(1+1/M)E+o_M(K).
\end{align*}
Divide by $K$ after subtracting $E$, take a limit
superior in $n$, then let $M$ tend to infinity.
This proves \eqref{eq:pay}.
\end{proof}

%% file: optimal.tex
\section{Implementing shifts and controlling their cost}\label{sec:optimal}

We construct the two means needed in Lemma~\ref{lem:pay}.
For a given cost, let $a$ be $a_{\mathbb K}$ from
Theorem~\ref{thm:cost}, or $a'_{\mathbb K}$ from
Theorem~\ref{thm:constants} for a leading constant.
Take
\begin{equation}\label{eq:choosea}
     b/\omega<\beta<\min(\rho,a),\quad
     \beta<\gamma<\rho,\quad
     \beta<a_*<a,\quad v<(19/40)a_* .
\end{equation}
We can take $\beta$ arbitrarily close to $b/\omega$
and then $a_*$ slightly below $a$. In particular
when $a=a'_{\R}$ and $\vartheta=0$ take
$a_*<r-\min(d_0/2,\beta)$. All these choices are
possible by the strict inequalities in the hypotheses.

\subsection{Two ways to cancel a term}

Use $\mathcal U_t$ in \eqref{eq:Ur} with subscript
$t$ denoting a positive lattice point, either $r$
or $r-d_0$ when positive. The variable of integration
in that formula is local to the formula. By
\eqref{eq:wave}--\eqref{eq:rapid} with $H_0$ of
order $Y$, we have for any fixed $B_1>0$
\begin{align}
       \int \mathcal U_t(x-y)\e^{-\ii t_l x}\dd x
                          &=\e^{-\ii t_l y}+O_{B_1}(n^{-B_1}),
                                                        \label{eq:shift}\\
          |\mathcal U_t(x)|
                    &\ll n^{(v+\kappa)/2}
                      (1+|x-t q|/\Delta)^{-1}.         \label{eq:profileU}
\end{align}
Indeed $\ell(t_l)=l$, so the phase of the uncut
inverse transform at the grid points is a multiple
of $2\pi$. For \eqref{eq:profileU} use
\eqref{eq:wavebounds} within $O(\Delta)$ of $t q$.
Farther than a sufficiently large multiple of
$\Delta$, the phase derivative has monotone
reciprocal of size $O(1/|x-t q|)$.
Integrating once by parts gives this latter bound,
which suffices as $n^{(v+\kappa)/2}\Delta\ge1$.

For $p^j=h\le n^\beta$ let
\[
             d_h=\frac{u_p^j k_{M_p}(j)}{j h^s}.
\]
In $P_0/\alpha$ the term is $d_h\e^{-\ii t_l\log h}$.
Start our density $B$ in \eqref{eq:interp} with
$c_n\mathcal U_r$. To cancel the term from $h$,
use one of the following contributions to $B$,
or a convex combination in the real problem.
\begin{align}
          &-\alpha d_h \mathcal U_t(x-\log h),
                      &&\text{positive shift},          \label{eq:pos}\\
          &-\alpha\bar d_h \mathcal U_t(x+\log h),
                      &&\text{negative shift}.          \label{eq:neg}
\end{align}
The first cancels the complex term and the second
its real part, by \eqref{eq:shift}. The coefficients
in the combination will be deterministic. We always
choose $B_1$ large enough in \eqref{eq:shift} that
the sum of all errors is $O(n^{-b-1})$. Each density
has polynomially bounded integral of its modulus,
by \eqref{eq:profileU} and the fixed frequency cutoff.
We will ensure that the total is supported on
$[a_*q,C_1q]$. The upper endpoint follows at once
from $C_1>r+3$ and $\beta<1$.

\subsection{Uniform control of the biases}

Choose the $u_p$ independently and uniformly on the
unit circle for now. Divide the $h$ into blocks
$B_0\le h<2B_0$ with dyadic $B_0$, allowing cuts at
the endpoints of any of the fixed number of groups
we use. In one block, for a fixed $t$ and sign,
write $B_{\rm block}$ for the corresponding density.
With probability $1-o(1)$, simultaneously in all
blocks and groups,
\begin{align}
      \|\e^{-ux} B_{\rm block}(x)\|_\infty
        \ll \sqrt q\,n^{-u t}
             \left(n^{(v+\kappa)/2}B_0^{-s\mp u}
                      +n^{v/2}B_0^{-\omega\mp u}\right).
                                                        \label{eq:supblock}
\end{align}
The upper sign is for \eqref{eq:pos}. To see this,
at fixed $x$ the sum has independent centred
terms since there is at most one power of each
prime in this half-open block. The $\log h$ have
spacing at least $1/(2B_0)$, so
\[
      \sum_h (1+|x-t q\mp\log h|/\Delta)^{-2}
                                       \ll 1+B_0\Delta .
\]
Group by distances in multiples of $\Delta$.
Thus \eqref{eq:profileU} bounds the sum of squares
of the individual bounds by a constant times
\[
     n^{-2u t} B_0^{-2s\mp 2u} n^{v+\kappa}(1+B_0\Delta).
\]
We used $\e^{-u x}\asymp n^{-u t}B_0^{\mp u}$
on the support. Apply the bounded-variable estimate
of \eqref{eq:gen} to real and imaginary parts on a
mesh of step $n^{-C_2}$. The factor $\sqrt q$
times a sufficiently large constant in terms of
$C_2$ suffices for the union bound, including the
$O(q)$ blocks. All derivatives of order one are
polynomially bounded by \eqref{eq:Ur}, and the
right side of \eqref{eq:supblock} is bounded below
by a fixed inverse power of $n$. This proves
\eqref{eq:supblock} on taking $C_2$ large enough.
For the target itself we have
\begin{equation}\label{eq:supaim}
     \|\e^{-u x}c_n\mathcal U_r(x)\|_\infty
                          \ll n^{-u(r-\La)+o(1)}.
\end{equation}

\subsection{The expected quadratic cost}

For the order of magnitude use
Lemma~\ref{lem:quad} with \eqref{eq:integral}.
For the leading constant choose $a_2$ with
\[
             a_*<a_2<r,\qquad v<(13/30)a_2 .
\]
Use the same lemma on the two adjacent bands,
with \eqref{eq:precisecost} above $a_2q$. We may
take disjoint prime sets by the half-open convention.
For either rule the maximum bias is
$O(q\|\e^{-u x}B\|_\infty)$. In the leading constant
case, the sum of squared biases is at most
\begin{equation}\label{eq:costsplit}
    (1+o(1))\alpha^{-2}\int x\,\e^{2\omega x}|B(x)|^2\dd x
       + C_* q\int_{x<a_2q}\e^{2\omega x}|B(x)|^2\dd x
\end{equation}
with a fixed $C_*$, by enlarging the first integral.

In expectation the costs on the right add for all
the terms forming $B$. Indeed the random factors are
distinct nonconstant characters $u_p^{\pm j}$,
orthogonal also to the constant term. Put
\begin{equation}\label{eq:Dprime}
     D'_n=\frac{r}{4\pi}\,qY n^{2\omega r}\int C(z)^2 w(z)\dd z .
\end{equation}
In the first integral including $\alpha^{-2}$ the
target costs $(1+o(1))D'_n a_n^2$ by
\eqref{eq:PLcost}. For a fraction $\lambda$ of a
term \eqref{eq:pos} or \eqref{eq:neg} with $t=r$,
the corresponding cost is at most
\begin{equation}\label{eq:partcost}
         (1+o(1)) D'_n
         \frac{\lambda^2 h^{-2s\pm2\omega}}{j^2}
             \left(1\pm\frac{\log h}{rq}+O(1/q)\right).
\end{equation}
The estimate follows from the same calculation,
using $|k_{M_p}(j)|\le1$. The error is uniform over
the terms. For $q\int \e^{2\omega x}|B|^2$, the
bounds are the same up to constant factors, dropping
the last parenthesis. For $t=r-d_0>0$ they gain the
additional factor $n^{-2\omega d_0}$, with constants
depending on the lattice points. Here and below
the gain refers to the cost for the same shift.

Once $q\|\e^{-u x}B\|_\infty=o(1)$ with probability
$1-o(1)$, choose orientations in this event for
which the nonnegative cost bound is at most its
expectation divided by the probability of the event.
The loss is a factor $1+o(1)$. Apply the quadrature
with precision $n^{-b-1}$, followed by
Lemma~\ref{lem:pay}. It remains to specify the
shifts and check the costs.

%% file: opposite.tex
\section{Choosing the shifts}\label{sec:opposite}

We now prove the upper bounds for the two costs.
We use the same $\beta$ for all terms in any one
construction. In \eqref{eq:pay} take $K$ equal to
the proposed order in \eqref{eq:orderreal} or
\eqref{eq:ordercomp}, as appropriate. Both have
size $n^{\rho+o(1)}$.

\subsection{Positive shifts}

A positive shift of the density at $r$ satisfies
both support and maximum requirements. Indeed its
support starts above $r q-O(1)$, and the right side
of \eqref{eq:supblock} is
\begin{equation}\label{eq:positivebound}
      \ll\sqrt q\left(n^{-u(r-\Lz)}B_0^{-1}
                              +n^{v/2-ur} B_0^{-1/2}\right).
\end{equation}
Both powers of $n$ have a fixed saving as $r>\La$.
For the target use \eqref{eq:supaim}. Thus even
summing over the blocks gives the $o(1/q)$ needed
before \eqref{eq:peak}.

Use \eqref{eq:pos} at $r$ for every $h$ if
$\vartheta>0$, for either prescription. The same
choice works for the complex problem with
$\vartheta=0$ and $\Lz\notin d_0\Z$.
The positive exponent of $h$ from shifting the
weight gives $h^{-2s+2\omega}=h^{-1}$ after inclusion
of the coefficient. By \eqref{eq:partcost} the
total expected correction in the first term of
\eqref{eq:costsplit} is bounded by
\begin{align}
   (1+o(1))D'_n\sum_{p^j\le n^\beta}
         \frac{1+\log(p^j)/(r q)+O(1/q)}{j^2 p^j}
                    &\le (1+o(1))D'_n(\log q+O(1)).
                                                        \label{eq:poscost}
\end{align}
Use \eqref{eq:recip}, the bound on
$\sum_{p\le x}(\log p)/p$ there and convergence
for $j\ge2$. The second integral in \eqref{eq:costsplit}
vanishes. The bound is $o(D'_n a_n^2)$ when
$\vartheta>0$. For the order of magnitude use the
corresponding estimate from \eqref{eq:integral},
requiring only \eqref{eq:weakrange}.

For the complex problem when $\vartheta=0$ and
$\Lz\in d_0\Z$, take positive shifts at $r$ for
$h\le q^8$ and at $r-d_0=\Lz$ for $h>q^8$. All
supports lie above $\Lz q-O(1)$. For the latter
group \eqref{eq:positivebound} with $\Lz$ in
place of $r$ is at most
$O(\sqrt q(B_0^{-1}+B_0^{-1/2}))$. Summing
geometrically from $B_0\gg q^8$ gives $o(1/q)$.
The first group in \eqref{eq:poscost} now costs
at most
\[
                (1+o(1))D'_n(\log\log q+O(1)).
\]
The second costs $O(D'_n n^{-2\omega d_0}\log q)
=o(D'_n)$, even counting the lower band in
\eqref{eq:costsplit}. Thus the endpoint $\Lz$,
which alone cannot produce the common value, can
cancel the terms with sufficiently large $h$.

\subsection{A choice for the real part at the level of order}

It remains to consider $\vartheta=0$ in the real
problem. For \eqref{eq:weakrange} choose a small
$\xi>0$ with $\xi<\min(\beta,r-a_*,r-\Lz)$.
For $h\le n^\xi$ take negative shifts at $r$.
The support lies above $(r-\xi)q-O(1)$ and
\eqref{eq:supblock} is at most
$O(\sqrt q\,n^{-u(r-\Lz-\xi)})$ there. The cost
is $O(D'_n)$ by convergence of
$\sum_{p,j}p^{-j(2s+2\omega)}/j^2$. For $h>n^\xi$
take positive shifts at $r$. The bound
\eqref{eq:positivebound} applies, and the cost
is again $O(D'_n)$ because
$\sum_{n^\xi<p\le n^\beta}1/p=O_{\xi,\beta}(1)$
by \eqref{eq:recip}. With the target cost and
$a_n\gg1$ this gives the required $O(K)$ bound.
Together with Section~\ref{sec:dual} this proves
Theorem~\ref{thm:cost}.

\subsection{Sharing the correction between opposite shifts}

For the leading constant take the following fractions
of the two shifts at $r$ for $h\le n^{d_0/2}$,
always with $h\le n^\beta$.
\begin{equation}\label{eq:shares}
        \lambda_h=\frac{h^{-2\omega}}{h^{2\omega}+h^{-2\omega}}
                  \quad\text{on the positive shift},\qquad
        1-\lambda_h\quad\text{on the negative shift}.
\end{equation}
These minimize the cost in the identity
\begin{equation}\label{eq:minshare}
        \min_{\lambda\in\R}
          \big(\lambda^2h^{2\omega}+(1-\lambda)^2h^{-2\omega}\big)
                   =\xi_h=(h^{2\omega}+h^{-2\omega})^{-1}.
\end{equation}
Complete the square. If $n^{d_0/2}<h\le n^\beta$,
use just the positive shift at $r-d_0$. This
group is empty if $r=d_0$, since the choices in
\eqref{eq:choosea} then force $\beta<r/2$.
The cut at the half-step makes the two lower
support bounds agree when both groups occur.
All supports start above
\[
                    (r-\min(d_0/2,\beta))q-O(1)>a_* q .
\]

To check the maximum, positive shifts at $r$ are
already covered. For negative shifts
\eqref{eq:supblock}, divided by $\sqrt q$, gives
\[
              \ll n^{-u(r-\Lz)}B_0^{u-s}
                         +n^{v/2-ur}B_0^{u-\omega}.
\]
The first term saves a fixed power since $u<s$.
The second does so if $u\le1/4$. If $u>1/4$, use
$B_0\le n^{d_0/2}$ to bound it by
$n^{v/2-u(r-d_0)-d_0/4}$. For the positive shifts
at $r-d_0$, the bound after division by $\sqrt q$
is
\[
           \ll n^{u(\Lz-r+d_0)}B_0^{-1}
                            +n^{v/2-u(r-d_0)}B_0^{-1/2}.
\]
Now $B_0\gg n^{d_0/2}$. The first term saves a
fixed power by $u<1/2$ and $r>\Lz$, and the second
has the same bound up to a constant as before. In
both cases we use
\begin{equation}\label{eq:gapmid}
                         v/2<u(r-d_0)+d_0/4 .
\end{equation}
For $u\le1/4$ the right side is at least $ur>v/2$.
For $u>1/4$ it is at least $r/4>v/2$ by
\eqref{eq:strongrange}. Thus the total meets the
maximum requirement.

For the first integral of \eqref{eq:costsplit} use
\eqref{eq:partcost} with \eqref{eq:minshare}.
For each fixed $h$ the two factors
$1\pm\log h/(rq)+O(1/q)$ tend to one. They are
bounded throughout. By domination by a constant
times the summable series in \eqref{eq:Rs}, the
expected contribution of the shared corrections
is at most
\[
                            D'_n(R_s+o(1)).
\]
The second integral for these terms is $o(D'_n)$
after multiplication by $C_* q$. Indeed it vanishes
for each fixed $h$ for all sufficiently large $n$,
and the same domination applies. As before the
positive shifts at $r-d_0$ cost in all
$O(D'_n n^{-2\omega d_0}\log q)=o(D'_n)$.

This gives the upper bound for the real cost with
$D'_n$ in place of $D_n$, and the positive shifts
already gave the corresponding bounds for the other
cases. These estimates use Lemma~\ref{lem:pay} as
explained at the end of Section~\ref{sec:optimal}.
Finally let $\epsilon$ in the support of $C$ tend
to zero after taking the upper limit in $n$.
Then $\int C^2 w\to I_r$. Together with the lower
bounds of Section~\ref{sec:dual}, this proves
Theorem~\ref{thm:constants}.

%% file: questions.tex
\section{How many points can be missed?}\label{sec:questions}

The example of the value two gives a quantitative
restriction even if some errors on the progression
are allowed to be large. Suppose on the grid
\eqref{eq:grid}--\eqref{eq:curv} that
\[
               E_{A,0}(\kappa)\le\vartheta<u-v/2,\qquad
                                      \vartheta\ge0 .
\]
Fix $C>0$. Almost surely, for all large $n$, at
every $|U|\le\e^n$ the number $m$ of indices with
$\Re g(s+\ii U+\ii t_l)< C n^\vartheta$ satisfies
\begin{equation}\label{eq:miss}
                  m\gg N n^{2\vartheta-2u+v}q^{2s}.
\end{equation}
Indeed the weighted mean of the real parts with a
nonnegative smooth weight of integral one is
$o(n^\vartheta)$ by \eqref{eq:upper}. Thus the
mean of the deficits from $C n^\vartheta$ with the
same weight is $(C+o(1))n^\vartheta$. Retain just
the positive deficits and use Cauchy--Schwarz
with \eqref{eq:energy} to obtain
\[
             n^\vartheta\ll\sqrt{m/N}
                       \left(n^\vartheta+n^{u-v/2}q^{-s}\right).
\]
This proves \eqref{eq:miss}. For the exact
progression in Section~\ref{sec:open}, at least
a constant times $n^{3/10}q^{5/2}$ of the points
must have modulus less than $3/2$, taking
$C=\log(3/2)$. Can a vanishing fraction of the
points account for the whole obstruction there?

For a single translation, the question at
$E=E_{A,0}(\kappa)>0$ is still open in some cases.
For instance suppose that only the right endpoint
of \eqref{eq:halfopen} is a lattice point.
Theorem~\ref{thm:end} excludes attainment in the
sense of Definition~\ref{def:achieve} at size
$n^{E+o(1)}$. At one time the upper bound for the
random model from Section~\ref{sec:ceiling} is
$O(n^E/\sqrt q)$. How close can the whole grid
get to this size for some $|U|\le \e^n$?

There is also a question about the cost of
prescribing $\exp f$ itself. For a fixed positive
value the two problems in Section~\ref{sec:frequency}
give bounds in opposite directions, allowing
constant factors in the tolerances. Can the freedom
to change a logarithm by $2\pi\ii$ from point to
point change the order of the cost?

Finally, for zeta, the exceptional translations in
\eqref{eq:remainder} have negligible measure for our
frequency estimates. A uniform obstruction would
have to handle these translations too. The example
of the value two on the progression remains open in
this respect.

%% file: credit.tex
\section*{AI assistance and verification}

OpenAI Codex (GPT-6) developed the results, searched
the literature, wrote and reviewed the manuscript,
and prepared the files. No part has been verified
and understood by a human reader.

Lean 4.36.0 with Mathlib checked algebraic steps in
the frequency criterion \eqref{eq:window}, the width
and endpoint calculations for separated grids, the
example \eqref{eq:exampletest}, and the relation
between the first available point and $\rho<1$.
Further checks cover tangency, differentiation and
the divergence formula \eqref{eq:div}, the trace
identity under a right inverse, cancellation of a
radial term, and a scalar implication for moments.
For the quadrature the formal checks include moment
matching and minimum norm given the finite linear
relations, with real nodes and complex weights.
They also cover the quadratic minimization
\eqref{eq:minshare} and the algebra of the last
H\"older factor in Lemma~\ref{lem:pay}. Further
checks include the exponents in \eqref{eq:gapmid}
and the support bounds for the two groups of shifts,
including the case $r=d_0$. The analytic
estimates and main theorems have not been formalized.

Auxiliary calculations used exact rational examples
for the threshold and symbolic differentiation
through order three for the two systems of weights.
Exact finite examples also tested the two endpoint
conventions, the effect of degree truncation on the
norms in \eqref{eq:Fstar}, and the coefficients of
the inverse and logarithmic derivative used for
\eqref{eq:finiteX}. Numerical Fourier transforms in double precision
tested the local integral formulas on finite grids
for a progression and two choices of curvature.
These calculations are checks on the derivations.
No numerical approximation enters the proofs.

%% file: grids.bbl
\begin{thebibliography}{99}
\small
\bibitem{ALShort} R. Alweiss and S. Luo,
\emph{Bounded gaps between primes in short intervals},
Res. Number Theory \textbf{4} (2018), article 15.
\doi{10.1007/s40993-018-0109-y}. Locators refer to \arxiv{1707.05437v1}.

\bibitem{AnderssonShort} J. Andersson, R. Garunk\v{s}tis,
R. Ka\v{c}inskait\.e, K. Nakai, \L. Pa\'nkowski, A. Sourmelidis,
R. Steuding, J. Steuding and S. Wananiyakul, \emph{Notes on
universality in short intervals and exponential shifts},
Lith. Math. J. \textbf{64} (2024), 125--137.
\doi{10.1007/s10986-024-09631-5}. Locators refer to \arxiv{2312.04255v2}.

\bibitem{AvMoran} S. Avdonin and W. Moran,
\emph{Ingham-type inequalities and Riesz bases of divided differences},
Int. J. Appl. Math. Comput. Sci. \textbf{11} (2001), 803--820.
\href{https://eudml.org/doc/207532}{EuDML 207532}.

\bibitem{BaiKL} C. Baiocchi, V. Komornik and P. Loreti,
\emph{Ingham--Beurling type theorems with weakened gap conditions},
Acta Math. Hungar. \textbf{97} (2002), 55--95.
\doi{10.1023/A:1020806811956}.

\bibitem{BHP} R. C. Baker, G. Harman and J. Pintz,
\emph{The difference between consecutive primes, II},
Proc. London Math. Soc. (3) \textbf{83} (2001), 532--562.
\doi{10.1112/plms/83.3.532}.

\bibitem{BarKM} A. Barhoumi, V. Komornik and M. Mehrenberger,
\emph{A vectorial Ingham--Beurling theorem},
\arxiv{0903.3361v1}.

\bibitem{BouWatt} J. Bourgain and N. Watt,
\emph{Decoupling for perturbed cones and the mean square of
$|\zeta(\frac12+\mathrm it)|$}, Int. Math. Res. Not. IMRN
(2018), 5219--5296. \doi{10.1093/imrn/rnx009}.
Locators refer to \arxiv{1505.04161v1}.

\bibitem{ChakKL} K. Chakraborty, S. Kanemitsu and A. Laurin\v{c}ikas,
\emph{On joint discrete universality of the Riemann zeta-function
in short intervals}, Math. Model. Anal. \textbf{28} (2023), 596--610.
\doi{10.3846/mma.2023.18884}.

\bibitem{GarLMS} R. Garunk\v{s}tis, A. Laurin\v{c}ikas,
K. Matsumoto, J. Steuding and R. Steuding,
\emph{Effective uniform approximation by the Riemann zeta-function},
Publ. Mat. \textbf{54} (2010), 209--219.
\doi{10.5565/publmat_54110_12}.

\bibitem{GuthMay} L. Guth and J. Maynard,
\emph{New large value estimates for Dirichlet polynomials},
Ann. of Math. (2) \textbf{203} (2026), 623--675.
\doi{10.4007/annals.2026.203.2.6}. Locators refer to \arxiv{2405.20552v2}.

\bibitem{KomFourier} V. Komornik,
\emph{Explicit multidimensional Ingham--Beurling type estimates},
\arxiv{0808.2255v2}.

\bibitem{Lam} Y. Lamzouri,
\emph{On the distribution of extreme values of zeta and \(L\)-functions in the strip
\(1/2<\sigma<1\)}, Int. Math. Res. Not. IMRN (2011), 5449--5503.
\doi{10.1093/imrn/rnq293}. Locators refer to \arxiv{1005.4640v2}.

\bibitem{LamEff} Y. Lamzouri, S. Lester and M. Radziwi\l\l,
\emph{An effective universality theorem for the Riemann zeta function},
Comment. Math. Helv. \textbf{93} (2018), 709--736.
\doi{10.4171/CMH/448}. Locators refer to \arxiv{1611.10325v2}.

\bibitem{LamLR} Y. Lamzouri, S. Lester and M. Radziwi\l\l,
\emph{Discrepancy bounds for the distribution of the Riemann
zeta-function and applications}, J. Anal. Math.
\textbf{139} (2019), 453--494.
\doi{10.1007/s11854-019-0063-1}. Locators refer to \arxiv{1402.6682v1}.

\bibitem{LeeSSS} J. Lee, A. Sourmelidis, J. Steuding and A. I. Suriajaya,
\emph{The values of the Riemann zeta-function on discrete sets},
Adv. Stud. Pure Math. \textbf{84} (2020), 315--334.
\doi{10.2969/aspm/08410315}. Locators refer to \arxiv{1710.11367v2}.

\bibitem{LeePan} Y. Lee and \L. Pa\'nkowski,
\emph{Universality of the zeta function in short intervals},
Ramanujan J. \textbf{68} (2025), article 5.
\doi{10.1007/s11139-025-01144-0}. Locators refer to \arxiv{2502.15364v1}.

\bibitem{LiShort} R. Li, \emph{The number of primes in short
intervals and numerical calculations for Harman's sieve},
\arxiv{2308.04458v8}.

\bibitem{LiRad} X. Li and M. Radziwi\l\l,
\emph{The Riemann zeta function on vertical arithmetic progressions},
Int. Math. Res. Not. IMRN (2015), 325--354.
\doi{10.1093/imrn/rnt197}. Locators refer to \arxiv{1208.2684v1}.

\bibitem{MV} H. L. Montgomery and R. C. Vaughan, \emph{The large sieve},
Mathematika \textbf{20} (1973), 119--134.
\doi{10.1112/S0025579300004708}.

\bibitem{Nagoshi} H. Nagoshi, \emph{Simultaneous universality
and simple $a$-points of the Riemann zeta-function and its derivatives},
Axioms \textbf{15} (2026), article 712.
\doi{10.3390/axioms15100712}.

\bibitem{NakaiEff} K. Nakai,
\emph{Effective hybrid joint universality for Dirichlet $L$-functions
and its application}, \arxiv{2512.02428v2}.

\bibitem{OSProg} S. S. \"Ozbek and J. Steuding,
\emph{The values of the Riemann zeta-function on arithmetic progressions},
in \emph{Analytic and Probabilistic Methods in Number Theory},
A. Dubickas et al. (eds.), Vilnius University Publishing House,
2017, 149--163. \href{https://zbmath.org/1439.11210}{Zbl 1439.11210}.

\bibitem{PanJoint} \L. Pa\'nkowski,
\emph{Joint universality of the Riemann zeta-function with
arbitrary real shift parameters}, \arxiv{2610.41600v2}.

\bibitem{PoulyExtreme} B. Pouly,
\emph{Clustering of zeta $a$-points at extreme values},
Zenodo (2026). \doi{10.5281/zenodo.25248771}.

\bibitem{PoulyPoints} B. Pouly,
\emph{Derivatives and close neighbours of zeta $a$-points},
Zenodo (2026). \doi{10.5281/zenodo.25241744}.

\bibitem{PoulyBranch} B. Pouly,
\emph{Large and small zeta values at zeros of higher derivatives},
Zenodo (2026). \doi{10.5281/zenodo.25254314}.

\bibitem{PoulyCommon} B. Pouly,
\emph{Simultaneous large values of random Fourier sums},
Zenodo (2026). \doi{10.5281/zenodo.25267439}.

\bibitem{PoulyMax} B. Pouly,
\emph{Zeros and prescribed values of zeta sums in vertical intervals},
Zenodo (2026). \doi{10.5281/zenodo.25236867}.

\bibitem{RSW} N. Rungtanapirom, J. Steuding and S. Wananiyakul,
\emph{Effective weak universality in short intervals},
Publ. Math. Debrecen \textbf{107} (2025), 215--236.
\doi{10.5486/pmd.2025.10171}. Locators refer to \arxiv{2403.01787v2}.

\bibitem{Voronin} S. M. Voronin,
\emph{Theorem on the \textquotedblleft universality\textquotedblright{}
of the Riemann zeta-function},
Math. USSR-Izv. \textbf{9} (1975), 443--453.
\doi{10.1070/IM1975v009n03ABEH001485}.

\bibitem{Yam} T. Yamada,
\emph{Explicit improvements of the Brun--Titchmarsh theorem for arbitrary intervals},
\arxiv{2312.16090v1}.
\end{thebibliography}
